\documentclass[11pt,reqno]{amsart}
\usepackage[paper=a4paper,textwidth=154mm,textheight=235mm,centering,headsep=16pt]{geometry}
\usepackage[nomath]{lmodern}
\usepackage[T1]{fontenc}
\usepackage{amssymb,mathtools,microtype,enumitem,xcolor,tikz,booktabs,array}
\DeclareUnicodeCharacter{1EC5}{{\font\viet=t5-lmr9\viet\char185}} 
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usetikzlibrary{arrows.meta,positioning,calc}

\definecolor{ink}{HTML}{173E54}
\definecolor{teal}{HTML}{00615A}
\definecolor{rust}{HTML}{984524}
\definecolor{soft}{HTML}{E3F0EF}

\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=teal,urlcolor=ink,
    bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{
  pdftitle={Explicit complexity, connectivity, and sparsity for matroid contraction*-depth},
  pdfauthor={Lucas Wolff},
  pdflang={en},
  pdfsubject={Matroid depth parameters, explicit complexity, connectivity, and row sparsity}
}

\setlist[enumerate]{leftmargin=*,label={\textup{(\roman*)}},itemsep=3pt,topsep=4pt,parsep=0pt}
\setlist[itemize]{leftmargin=*,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\dep}{\operatorname{depth}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\setm}{\smallsetminus}
\newcommand{\res}{\mathbin{|}}
\newcommand{\dd}{\mathcal{D}}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\ax}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}

\makeatletter
\def\ps@manuscript{%
 \def\@evenhead{\normalfont\small\thepage\hfil\scshape
   Explicit complexity, connectivity, and sparsity\hfil\hphantom{\thepage}}%
 \def\@oddhead{\normalfont\small\hphantom{\thepage}\hfil
   \scshape\runhead\hfil\normalfont\thepage}%
 \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\newmarks\manuscriptmarks
\newcommand{\runhead}{\firstmarks\manuscriptmarks}
\newcommand{\head}[1]{\marks\manuscriptmarks{#1}\nobreak}

\title[Explicit complexity, connectivity, and sparsity]{Explicit complexity, connectivity, and sparsity\\for matroid contraction$^*$-depth}
\author{Lucas Wolff}
\date{}

\begin{document}
\raggedbottom
\begin{abstract}
Arrange the rows of a nonzero matrix over a field in a rooted forest so that the nonzeros of each column lie on a single root-to-leaf path. If we allow invertible row operations, the minimum height in vertices is the contraction$^*$-depth $d$ of the column matroid. When the matroid has a representation with at most two nonzeros per row, we compute $d$ in polynomial time using only independence queries.

Given a simple planar graph of maximum degree at most three and a Hamiltonian cycle of length $2^t$, deciding whether its cycle matroid has $d=t$ is NP-complete. The reduction yields $d\in\{t,t+1\}$, pathwidth at most four and a supplied cut tree of raw width at most two. The resulting matroids admit two separate totally unimodular representations over every field, both with at most three nonzeros per row. One is in standard form and the other has at most two nonzeros per column.

Consider deterministic time $2^{2^{cd+o(d)}}$ up to polynomial factors. On this graph class, $c=1$ suffices to compute $d$. The Satisfiability Hypothesis (SH) rules out every smaller $c$.

Fix an integer $q\ge2$. For $(q+1)$-connected matroids on $n\ge2q$ elements admitting a representation with bounded row support, we achieve $c=1/q$ unconditionally. Only $q$ and an independence oracle are needed, even for an optimal depth-decomposition.

Under SH, signed $\{0,\pm1\}$ matrices over every fixed field show that $1/q$ is sharp for suitable constant row bounds, while a column bound alone can leave $c=1$ optimal. With unrestricted entries, $1/q$ is sharp under SH at row and column bounds $3q$ and $2q$ over fixed fields of size at least $2q-1$, provided independence is testable in polynomial bit time.
\end{abstract}
\maketitle
\pagestyle{manuscript}

\section{Introduction}\label{sec:intro}
\head{Introduction}

How quickly can we minimize the dual tree-depth of a matrix by invertible row operations, or compute the contraction$^*$-depth of a finite matroid?
Given a nonzero matrix $A$ over a field $\F$, arrange its rows in a rooted forest so that the nonzero entries of every column lie on a single root-to-node path; the minimum height of such a forest, counting vertices on a longest path, is the \emph{dual tree-depth} of $A$.
Chan, Cooper, Kouteck{\'y}, Kr{\'a}{\v{l}}, and Pek{\'a}rkov{\'a}~\cite[Theorem~1]{CCKKP2022} (see also~\cite[Theorem~1]{BKKPS2024} for the nonzero hypothesis) proved that the minimum dual tree-depth over all invertible row transformations $DA$ equals the \emph{contraction$^*$-depth} $\delta(M)$ of the column matroid $M=M(A)$.

For a finite matroid $M$ on ground set $E$ with rank function $r=r_M$, a \emph{depth-decomposition} is a rooted tree $T$ with $r(E)$ edges together with a label map $f\colon E\to V(T)$ such that for every subset $Y\subseteq E$, the union $P(Y)$ of the edge sets on the root paths to $f(Y)$ satisfies
\begin{equation}\label{eq:cover}
 r(Y)\le |P(Y)|\qquad (Y\subseteq E).
\end{equation}
The \emph{contraction$^*$-depth} $\delta(M)$ is the least height of such a tree, counting edges on a longest root path. At rank zero a single vertex gives depth zero.
Figure~\ref{fig:intro-example} illustrates the row change on a four-circuit from~\cite[Section~1]{WolffOracle}. A circuit of size $k$ has depth $\lceil\log_2 k\rceil$ (Lemma~\ref{lem:circuit}), so circuits can be as long as $2^d$ at depth $d$. The basic unrestricted algorithm of~\cite[Theorem~5.7]{WolffOracle} runs in $2^{O(2^d)}(n+1)^{O(1)}$ time for $n=|E|$ (Theorem~\ref{thm:basic}, proved here in Appendix~\ref{app:basic}).

\begin{figure}[htbp]
\centering
\[
 \begin{pmatrix}
  1&0&0&1\\
  0&1&0&1\\
  0&0&1&1
 \end{pmatrix}
 \xrightarrow{\ (R_2,\,R_1-R_2,\,R_3)\ }
 \begin{pmatrix}
  0& 1&0&1\\
  1&-1&0&0\\
  0& 0&1&1
 \end{pmatrix}
 \qquad
 \begin{tikzpicture}[baseline=-.95cm, x=1cm, y=.85cm,
      dot/.style={circle,fill=ink,inner sep=1.55pt},
      font=\small]
 \draw[ink,line width=.85pt] (0,0)--(0,-1)--(-1,-2) (0,-1)--(1,-2);
 \foreach \v in {(0,0),(0,-1),(-1,-2),(1,-2)} \node[dot] at \v {};
 \node[right] at (0,-.45) {row 1};
 \node[left] at (-.52,-1.43) {row 2};
 \node[right] at (.52,-1.43) {row 3};
 \node[below] at (-1,-2) {$1,2$};
 \node[below] at (1,-2) {$3,4$};
 \end{tikzpicture}
\]
\caption{Row operations reducing dual tree-depth from three to two over any field, as in~\cite{WolffOracle}. The last original column uses all rows. In the new row forest (delete the root) each column is supported on a path. Pairwise independence of four columns of rank three rules out height one.}
\label{fig:intro-example}
\end{figure}

\newpage
We ask how much structure changes this scale.
\begin{quote}\itshape
Is the doubly exponential scale $2^{2^{cd+o(d)}}$ inherent on explicit graphs and matrices, and exactly how do matroid connectivity and row or column sparsity govern the leading exponent $c$ and the subleading factor multiplying $2^{cd}$?
\end{quote}
Our parameters are Tutte $(q+1)$-connectivity and bounds $s,p$ on the numbers of nonzeros per row in \emph{some} representations of $M,M^*$, respectively. A \emph{standard} representation has form $[\,I\mid B\,]$ after permuting columns, with a full identity block on a basis. Column support at most $c$ in this form gives dual row support at most $c+1$ in $[\,-B^{\mathsf T}\mid I\,]$. Neither an arbitrary column cap in place of the standard one nor the converse from an existential dual row bound is valid (Section~\ref{sec:cone-collapse}).

\subsection{Time bounds and the Satisfiability Hypothesis}
The oracle algorithms, size and width bounds, and NP-hardness and membership proofs are unconditional. The time exclusions assume SH. Each equivalence proves both directions without assuming SH. In the power-index framework of Stearns and Hunt~\cite{SH1990}, SH asserts that general CNF satisfiability has power index one in the input bit length~\cite[Section~1]{LongSH2026}. We use the equivalent clause formulation.
\begin{quote}
\textbf{Satisfiability Hypothesis (SH).} \emph{There is no pair consisting of a fixed $0<\alpha<1$ and a deterministic algorithm deciding all \textnormal{\textsc{3-Sat}} instances with $m$ clauses in $2^{O(m^{1-\alpha})}L^{O(1)}$ bit operations, where $L$ is the original input bit length.}
\end{quote}
Clauses may have at most three literal positions. After polynomial-time parsing discard unused names and renumber the at most $3m$ occurring variables, giving $O((m+1)\log_2(m+2))$ bits. Conversely, split a general CNF into width-three clauses by chains of fresh variables, with linear cost in clauses and literal positions after parsing (handle an empty clause directly). This gives the same fixed-power hypothesis for normalized CNF length, since polylogarithms are absorbed by decreasing the saving. See~\cite[Lemma~2.1]{LongSH2026}. The comparison with Weak ETH in the \emph{number of variables} uses a separate sparsification argument~\cite[Corollary~2.3 and Theorem~2.4]{LongSH2026} and is unnecessary for the reductions here.

SH excludes a narrower range of running times than ETH~\cite{IP2001}. It makes no exclusion of randomized algorithms or of subexponential time in general. No result here assumes ETH or a recent SAT upper bound. If $2^{cd}$ is on the scale of $m$, saving $\alpha$ in the power of $m$ gives coefficient $c(1-\alpha)$, a decrease of $c\alpha$. This leaves room for divisors polynomial in $d$ in the exponent, as in Theorem~\ref{thm:boundedroles}. Failure of SH supplies just one fixed saving and one solver, sufficient for our converses.

Let $d$ always denote the true optimum, also on negative instances. For a quantity $x$, a \emph{fixed power saving in $x$} means deterministic bit time $2^{O(x^{1-\varepsilon})}L^{O(1)}$ for some fixed $0<\varepsilon<1$. Explicit inputs list the labels and allow independence tests in polynomial bit time. Signed matrices over any fixed field use the prime subfield, with rational arithmetic in characteristic zero and arithmetic modulo the fixed characteristic otherwise. We require a solver on a promise class to work only on that class.

For a fixed class of explicit inputs of bit length $L_{\mathrm{in}}$, the \emph{leading coefficient} under SH is $\theta\ge0$ if both conditions below hold.
\begin{itemize}
\item Unconditionally, for every fixed $\varepsilon>0$ a deterministic algorithm computes $d$ and an optimal depth-decomposition in bit time $2^{O(2^{(\theta+\varepsilon)d})}L_{\mathrm{in}}^{O(1)}$. Our unconditional matroid optimizers use only independence access, with the indicated parameters.
\item Under SH, for every fixed $0<\varepsilon<\theta$, no deterministic algorithm computes even the value $d$ in bit time $2^{O(2^{(\theta-\varepsilon)d})}L_{\mathrm{in}}^{O(1)}$.
\end{itemize}
Polynomial many-one reductions give NP-hardness. We assert NP-completeness where we also prove membership. The size of a reduction controls the time exclusion it yields. In the second regime of Theorem~\ref{thm:rateq}, the reduction for coefficients above $1/q$ uses quasipolynomial padding. The converses to time exclusions use explicit inputs.

\subsection{Overview of main results}
We work throughout with Tutte's connectivity convention~\cite{Tutte1966}: for $q\ge 2$, a matroid $M$ on $n\ge 2q$ elements is \emph{$(q+1)$-connected} if every bipartition $E=A\mathbin{\dot\cup}B$ satisfies
\[
 \lambda_M(A,B):=r_M(A)+r_M(B)-r_M(E)\ge \min\{q,|A|,|B|\}.
\]
In particular, both $M$ and its dual $M^*$ have every set of at most $q$ elements independent.
A branch-decomposition is a subcubic tree with leaves bijectively labelled by $E$. Its \emph{raw width} is the maximum cut value $\lambda_M(A,B)$ over its edges. For $n\ge2$ the conventional branch-width here is one plus the minimum raw width over such trees.
Logarithms are binary. Thresholds are nonnegative integers, capped at rank for depth tests. In oracle bounds an answer costs one unit, and we allow polynomial time to form queries. No representation need be supplied for an existential support promise.

Table~\ref{tab:regimes} summarizes the six regimes below.

\begin{enumerate}
\item \textbf{Optimal leading coefficient $1$ on planar subcubic Hamiltonian graphs (Sections~\ref{sec:planar}--\ref{sec:graphsh}).}
For a simple planar subcubic graph with a supplied Hamiltonian cycle of length $2^t$, deciding whether its cycle matroid has depth~$t$ is NP-complete (Theorem~\ref{thm:fulltime}). The hard outputs simultaneously have $d\in\{t,t+1\}$, pathwidth at most four and a supplied cut tree of raw width at most two. These outputs admit two \emph{separate} totally unimodular (TU) representations with row support at most three over every field. Reduced signed incidence has column support at most two, and the other representation has a full identity block. The formats cannot coincide on these triangle-free outputs.
Under SH there is no fixed power saving in $n$ or $2^d$ for this test, the value, an optimal tree, or an optimal rational row multiplier on either matrix (Remark~\ref{rem:rowmult}).
With graph input the exclusions in $n$ for threshold, value and tree are equivalent to SH on all graphic matroids and separately on all cographic matroids. For cycle matroids on the entire Hamiltonian class above the equivalences also hold in $2^d$ (Proposition~\ref{prop:graphSH}).

\item \textbf{Row sparsity without higher connectivity (Section~\ref{sec:rowsparse}).}
By Theorem~\ref{thm:fulltime}, bounding row support at $s=3$ without higher connectivity cannot lower the leading coefficient below~$1$ under SH.
For every fixed integer $s\ge 3$, one deterministic independence-oracle algorithm optimizes on matroids admitting row cap $s$ in time
\[
 2^{O_s\left(2^d/(d+1)^{1+1/\log_2 s}\right)}(n+1)^{O(1)}
\]
and $2^{O_s((d+1)^2)}(n+1)+O(2^d(n+1)\log_2(n+2))$ independence queries. At threshold $t$ replace $d$ by $t$. Theorem~\ref{thm:boundedroles} uses a known cap in both tasks. Corollary~\ref{cor:unknowncap} dispenses with it by growing connected restrictions and counting only trees actually admitted. For $s\le2$ polynomial time suffices.
The proof uses a prefix branching inequality on first-division forests (Lemma~\ref{lem:branch}) and relies on an exact primal-restriction identity $F=M_0\res J$ at boundary connectivity~$1$ to avoid assuming that contraction preserves row sparsity.
Example~\ref{ex:prefixes} gives a binary triangulated circuit where the pointwise analogue of the prefix bound fails.

\item \textbf{Higher connectivity plus row sparsity: exact coefficient $1/q$ vs.\ column-only coefficient~$1$ (Sections~\ref{sec:conn-ub}--\ref{sec:lifts}).}
For $(q+1)$-connected matroids ($q\ge 2$, $n\ge 2q$) admitting a representation of row support at most $s$, we bound the number of elements by $n\le C_q(C_q s)^{d/q}$ with $C_q=128q^4$ (Proposition~\ref{prop:sizeq}). Deterministic independence-oracle optimization runs in time
\[
 2^{O(q\,2^{d/q}+s(d+1)\log_2(d+2))}(n+1)^{O(1)}
\]
using $2^{O((d+1)(1+d/q)\log_2(s+1))}$ queries. Only $q$ is needed for optimization. Supply $s$ as well for the threshold bound (Theorem~\ref{thm:rowtime}).
The group count in Lemma~\ref{lem:rare} uses $A_p(p\ell+i)=2^\ell(1+i/p)$ for integers $\ell\ge0$, $0\le i<p$. It also yields $|E(N)|\le r(N) A_p(\delta(N^*))$ for girth greater than $p$, tight on $U_{p,2^\ell(p+i)}$ (Proposition~\ref{prop:girth-density}).
For fixed $q\ge2$, signed $\{0,1,-1\}$ lifts give NP-hardness and SH coefficient $1/q$ over every fixed field at row, column and raw width caps $(19680q,42q,41q)$, reduced to $(7128q,34q,33q)$ in Remark~\ref{rem:smallcaps}. With only column and width caps $33q+1,33q$ at this connectivity the coefficient is one (Corollary~\ref{cor:roundhard} and the same remark). At $q=2$ both caps can be three (Corollary~\ref{cor:triangle}).
With unrestricted entries over $\Q$ or a fixed field of size at least $2q-1$, subdivision and interpolation give coefficient $1/q$ already at $(3q,2q,2q)$ (Proposition~\ref{prop:interpolation}).

\item \textbf{Growing row support and width (Section~\ref{sec:transitions}).}
For fixed $q\ge2$, on $(q+1)$-connected matroids with $n\ge2q$, the SH coefficients over any fixed field are as follows (Theorem~\ref{thm:rateq}).
\[
 s\le C\,2^{\rho d}\ \longmapsto\ \min\{1,\max\{1/q,\rho\}\},\qquad
 s\le C\,2^{\rho\sqrt{\log_2 n}}\ \longmapsto\ \min\{1,\max\{1/q,\rho^2/q\}\}.
\]
Take fixed $\rho\ge0$ and $C>0$, with $C\ge7128q$ for $\rho=0$, or, at $q=2$, $\rho=0$, with $C\ge6$ for column cap four or $C\ge3$ without a column cap. The unconditional oracle optimizer needs only $q$. Both classes are NP-hard already via constant row caps. The first exclusion uses polynomial reductions. In the second regime above $1/q$, tree inflation (Lemma~\ref{lem:inflate}) uses quasipolynomial padding.
The growing round blocks used above $1/q$ preclude bounded raw width in these constructions. A round restriction of rank $R>1$ forces raw width at least $\lceil R/2\rceil$, sharp over every field (Proposition~\ref{prop:roundcut}).

\item \textbf{Minimum row support~$3$ in standard form and dual bounds (Section~\ref{sec:cone-collapse}).}
In a $(q+1)$-connected matroid on $n\ge2q$ elements each nonzero representing row gives a dependence in a compatible dual and has support at least $q+1$.
At $q=2$ the minimum three gives NP-completeness and SH coefficient $1/2$ over every field for $[\,I\mid B^{\mathsf T}\,]$ with $B$ the signed incidence of a simple $2$-connected planar graph $H$. This represents the cographic matroid of the \emph{cone} $H+o$. On the hard outputs $H$ has pathwidth at most five, the supplied cut tree has raw width at most three and the optima are $2t+3,2t+4$ (Theorem~\ref{thm:cone}). Standard column support is unbounded on these outputs.
Without any connectivity assumption, row cap $p$ for $M^*$ gives two independence-oracle times
\[
 2^{O(pd)}(n+1)^{O(d+1)}
 \qquad\text{and}\qquad
 2^{O((d+1)^2(p^2+\log_2(d+2)))}(n+1)^{O(p)}.
\]
The second protects short witnesses across cuts while compressing a tree (Theorem~\ref{thm:protected}). Neither uses $p$, even at threshold. If $M$ also has row cap $s$, possibly over a different field, Theorem~\ref{thm:dualrows} gives $2^{O(pd+(d+1)^2\log_2(s+1))}(n+1)^{O(1)}$ time with queries omitting the $pd$ term. This uses $s$ only at threshold.

\item \textbf{Modular converse for dense matrices (Appendix~\ref{app:dense-sh}).}
Theorem~\ref{thm:matrixsat} converts testing at $0\le t\le n$ on $n\ge1$ columns to \textsc{3-Sat} with $n((t+1)(\log_2(n+2)+\log_2(L+2)+b))^{O(1)}$ clauses in $(n+1)^{O(t+1)}L^{O(1)}$ bit time. Here $b$ is the bit length of the input field order (use one for $\Q$ or a fixed finite field).
For SH equivalences take any fixed finite field, rational entries of at most $2^{\log^{O(1)}(n+2)}$ bits, or valid input finite fields given by a prime and a dense irreducible polynomial with $b=\log^{O(1)}(n+2)$. In $n$ use $t\le\lceil\log_2(n+2)\rceil$ for decision or $d\le\lceil\log_2(n+2)\rceil+1$ for optimization, or larger fixed polylogarithmic bounds. Bounded raw width suffices on classes containing a hard family (Corollary~\ref{cor:shn}). In $2^{d/q}$, our equivalence for value and tree construction assumes $n\le2^{d/q}\log_2^2(n+2)$ for fixed $q\ge1$ (Corollary~\ref{cor:shd}).
\end{enumerate}

\subsection{Summary of bounds}
At threshold the oracle algorithms in Table~\ref{tab:regimes} return an optimum on success and a negative decision on failure, with an excluded minor in Theorem~\ref{thm:basic}. Replace $d$ by $t$ only in stated threshold time and query bounds. Cap triples give row, column and supplied raw width bounds. Reductions are polynomial unless noted.

\begin{table}[p]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{2.93cm}
  >{\raggedright\arraybackslash}p{3.57cm}
  >{\raggedright\arraybackslash}p{4.02cm}
  >{\raggedright\arraybackslash}p{4.18cm}@{}}
\toprule
\textbf{Class and result} & \textbf{Model and parameters} & \textbf{Unconditional bound} & \textbf{Hardness or converse} \\
\midrule
General matroids\newline Thm.~\ref{thm:basic}, App.~\ref{app:basic} &
Oracle, no parameters. Excluded minor on failure. &
$2^{O(2^d)}$ & Faster bound in~\cite[Thm.~1.1]{WolffOracle}.\\
\addlinespace
Planar subcubic Hamiltonian\newline Thm.~\ref{thm:fulltime} &
Simple graph, supplied cycle on $2^t$ vertices. Cycle matroid. &
Row-cap algorithm at $s=3$ by incidence. Hard outputs have pathwidth $\le4$, raw width $\le2$. &
NP-complete to test $d=t$. SH coefficient $1$. Hard gap $t,t+1$. Separate TU forms on hard outputs, both row $\le3$, one standard, one column $\le2$.\\
\addlinespace
Graphic and cographic\newline Prop.~\ref{prop:graphSH} &
Graph supplied, $n$ edges. Threshold, value or tree. &
SAT encoding with $n\log^{O(1)}(n+2)$ clauses for $n\ge1$. &
SH equivalences in $n$. Also in $2^d$ for cycle matroids on the entire preceding class.\\
\addlinespace
Row cap $s$, no connectivity\newline Thm.~\ref{thm:boundedroles}, Cor.~\ref{cor:unknowncap} &
Oracle, fixed $s\ge3$, with or without $s$ supplied for either task. &
$2^{O_s(2^d/(d+1)^{1+1/\log_2 s})}$.\newline Polynomial at $s\le2$. &
SH coefficient $1$ already for signed inputs with $s=3$.\\
\midrule
Connected as below, column cap only\newline Cors.~\ref{cor:triangle}, \ref{cor:roundhard}, Rem.~\ref{rem:smallcaps} &
Signed, column $\le33q+1$, supplied raw width $\le33q$. At $q=2$ both limits can be three. &
$2^{O(2^d)}$. Every row basis of a hard output contains a dense row. &
Threshold NP-hard. NP-complete at $q=2$ with column and width caps three. SH coefficient $1$.\\
\addlinespace
Connected,\newline row cap $s$\newline Prop.~\ref{prop:sizeq}, Thm.~\ref{thm:rowtime}, Rem.~\ref{rem:smallcaps}, Prop.~\ref{prop:interpolation} &
Oracle, $q$ for optimization, $q,s$ at threshold. $C_q=128q^4$. &
$n\le C_q(C_qs)^{d/q}$.\newline $2^{O(q2^{d/q}+s(d+1)\log(d+2))}$. &
Threshold NP-hard, SH coefficient $1/q$ at $(7128q,34q,33q)$ signed, $(3q,2q,2q)$ unrestricted over fixed $\F$ with $|\F|\ge2q-1$.\\
\addlinespace
Connected, growing row cap\newline Thm.~\ref{thm:rateq}, Prop.~\ref{prop:roundcut} &
Oracle optimization needs only $q$. Caps $C2^{\rho d}$ and $C2^{\rho\sqrt{\log n}}$, respectively. &
Upper coefficients\newline $\min\{1,\max\{1/q,\rho\}\}$,\newline $\min\{1,\max\{1/q,\rho^2/q\}\}$. &
Threshold NP-hard in both. Matching SH coefficients on signed inputs. Second exclusion above $1/q$ uses quasipolynomial padding.\\
\addlinespace
$3$-connected, row three\newline Thm.~\ref{thm:cone} &
TU standard form for $M^*(H+o)$, $H$ simple $2$-connected planar. &
$2^{O(2^{d/2})}$. On hard outputs $H$ has pathwidth $\le5$, raw matroid width $\le3$. &
Threshold NP-complete. SH coefficient $1/2$. Hard gap $2t+3,2t+4$. No column cap.\\
\midrule
Dual row cap $p$, no connectivity\newline Thms.~\ref{thm:dualrows}, \ref{thm:protected} &
Oracle, $p$ unknown. With primal cap $s$ also, supply $s$ only for the two-sided threshold bound. &
For fixed $p$ alone,\newline $2^{O_p((d+1)^2\log(d+2))}$\newline times $(n+1)^{O(p)}$.\newline With both caps,\newline $2^{O(pd+(d+1)^2\log(s+1))}$. &
Fields may differ. Bounded row and column supports in one standard matrix suffice for the two-sided bound.\\
\addlinespace
Dense matrices\newline Thm.~\ref{thm:matrixsat}, Cors.~\ref{cor:shn}--\ref{cor:shd} &
Explicit, in the three formats of item~(vi). &
SAT preprocessing in $(n+1)^{O(t+1)}L^{O(1)}$ time. See item~(vi) for clause count. &
SH equivalences in $n$ as in~(vi), and in $2^{d/q}$ for value or tree under the size promise there.\\
\bottomrule
\end{tabular}
\caption{In promises, size bounds and SH coefficients, $d$ is the true optimum even when $d>t$. Oracle times omit factors $(n+1)^{O(1)}$ and oracle row caps are existential. Explicit inputs allow independence tests in polynomial bit time. Signed reductions work over every fixed field. The three rows marked connected assume $(q+1)$-connectivity, fixed $q\ge2$, $n\ge2q$. For growing caps use the parameters in~(iv). Supplied width includes a cut tree. An equivalence in $x$ equates SH to absence of a fixed power saving in $x$, separately for each indicated task.}
\label{tab:regimes}
\end{table}

\subsection{Comparison with earlier work}
Earlier parameterized algorithms cover bounded finite fields and matrices of bounded entry complexity~\cite{CCKKP2022,BKKPS2024}. Kardo\v{s} et al.~\cite{KKLM2017} achieve height at most $4^d$ in polynomial oracle time. Their notion of branch-depth, also used in~\cite{CCKKP2022}, differs from connectivity-function branch-depth~\cite{DKO2020}. See~\cite{BHJP2026} for terminology, \cite{GPP2025} for finite-field obstruction bounds and deletion$^*$-depth, and Section~\ref{sec:prelim} for splits.

The author's companion paper~\cite[Theorems~1.1 and~1.3]{WolffOracle} applies unrestricted oracle optimization to optimal row operations. Its oracle time is
\[
 2^{O(2^u/((u+1)2^{\log^*(u+2)}))}(n+1)^{O(1)}
\]
for $u=d$ or $t$, with $\log^*$ counting iterations down to at most one. This improves on the basic Theorem~\ref{thm:basic}. Sections~2--6 of~\cite{WolffOracle} contain the local tree tests, pivot and exchange arguments, search and compression used in Section~\ref{sec:prelim} and Appendix~\ref{app:basic}. Its Appendix~A groups labels using four bases and shortens groups for the forest method. We keep groups intact, prove a general interpolated count and use row sparsity on forest prefixes. For fixed $s\ge3$, the additional divisor $(u+1)^{1/\log_2 s}$ in Theorem~\ref{thm:boundedroles} grows faster than $2^{\log^*(u+2)}$.

Bria{\'n}ski et al.~\cite[Lemma~3 and Theorem~12]{BKKPS2024} prove NP-completeness over each fixed field in the effective input model, using graphic TU matrices from a cone over a graph with cliques on both sides of a bipartition $(X,Y)$ (Lemma~16 and Theorem~17 in the cited preprint). The signed instances need only prime-subfield arithmetic. Their threshold $|X|+|Y|-k$ is linear in the number of vertices for $k\le\min(|X|,|Y|)$ and does not give our double-exponential exclusions.
At bounded branch-width over a fixed finite field, Hlin{\v{e}}n{\'y}'s polynomial-time test for fixed minor-closed classes~\cite[Section~7]{H2006} covers $\delta\le t$ for fixed $t$. Theorem~\ref{thm:fulltime} allows $t$ to vary at raw width at most two.
K{\"u}hn~\cite[Theorem~1]{Kuehn2026} proved \emph{graph} treedepth NP-hard on planar subcubic graphs under polynomial-time Turing reductions. Theorem~\ref{thm:fulltime} concerns the distinct parameter $\delta(M(G))$ of the cycle matroid and uses a many-one reduction with a supplied Hamiltonian cycle of length $2^t$ and logarithmic threshold $t$.

\newpage\subsection{Proof map and paper organization}
We use standard elementary facts of matroid theory, linear algebra and graph theory, and NP-completeness of \textsc{3-Sat}. The arguments needed for the depth bounds and reductions are included here. Figure~\ref{fig:dag} shows selected dependencies.
Section~\ref{sec:prelim} develops tree inequalities, splits, local search, the four-basis decomposition and the general-$p$ group and rank-girth bounds.
Section~\ref{sec:planar} proves Theorem~\ref{thm:fulltime} (planar subcubic Hamiltonian hardness at coefficient~$1$), and Section~\ref{sec:graphsh} establishes the graphic and cographic SH equivalence (Proposition~\ref{prop:graphSH}).
Section~\ref{sec:rowsparse} proves the row-sparse saving without connectivity, with or without a supplied cap (Theorem~\ref{thm:boundedroles} and Corollary~\ref{cor:unknowncap}).
Section~\ref{sec:conn-ub} proves the uniform size bound (Proposition~\ref{prop:sizeq}) and the $(q+1)$-connected row-sparse upper bound (Theorem~\ref{thm:rowtime}).
Section~\ref{sec:lifts} constructs the signed and interpolation lifts (Corollaries~\ref{cor:triangle} and~\ref{cor:roundhard}, Proposition~\ref{prop:interpolation}).
Section~\ref{sec:transitions} proves the growing row-support transitions (Theorem~\ref{thm:rateq}) and the sharp raw width bound for round restrictions (Proposition~\ref{prop:roundcut}).
Section~\ref{sec:cone-collapse} proves hardness at minimum row support~$3$ in TU standard form (Theorem~\ref{thm:cone}) and the two-sided collapse (Theorem~\ref{thm:dualrows}), states the dual bound of degree $O(p)$ in $n$ and poses open questions.
Appendix~\ref{app:basic} proves the unrestricted baseline (Theorem~\ref{thm:basic}) from Section~\ref{sec:prelim}, then combines compression with the first algorithm of Theorem~\ref{thm:dualrows} to prove Theorem~\ref{thm:protected}. Appendix~\ref{app:dense-sh} proves the dense-matrix SH equivalences. No earlier result uses that appendix.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={draw=ink,rounded corners=2.5pt,fill=soft!65,font=\footnotesize,align=center,inner sep=4.5pt,minimum width=2.8cm},
  app/.style={draw=teal,dashed,rounded corners=2.5pt,fill=white,font=\footnotesize,align=center,inner sep=4.5pt,minimum width=2.9cm},
  arr/.style={-{Stealth[length=2.2mm]},thick,ink},
  darr/.style={-{Stealth[length=2.2mm]},thick,teal,dashed}
]
\node[box,minimum width=5.6cm] (s2) at (-.8,0) {\textbf{\S\ref{sec:prelim} Foundations}\\{\scriptsize Trees, splits, groups, Prop.~\ref{prop:girth-density}}};
\node[app] (aA) at (4.8,0) {\textbf{App.~\ref{app:basic} Compression}\\{\scriptsize Proofs of Thms.~\ref{thm:basic}, \ref{thm:protected}}};
\node[box] (s3) at (-4.1,-1.6) {\textbf{\S\ref{sec:planar} Planar hardness}\\{\scriptsize Thm.~\ref{thm:fulltime}}};
\node[box] (s5) at (1.45,-1.6) {\textbf{\S\ref{sec:rowsparse} Row sparsity}\\{\scriptsize Thm.~\ref{thm:boundedroles}, Cor.~\ref{cor:unknowncap}}};
\node[box] (s4) at (-5.15,-3.25) {\textbf{\S\ref{sec:graphsh} Graph SH}\\{\scriptsize Prop.~\ref{prop:graphSH}}};
\node[box] (s7) at (-1.35,-3.25) {\textbf{\S\ref{sec:lifts} Lifts}\\{\scriptsize Cor.~\ref{cor:roundhard}, Prop.~\ref{prop:interpolation}}};
\node[box] (s6) at (3.45,-3.25) {\textbf{\S\ref{sec:conn-ub} Connectivity and rows}\\{\scriptsize Prop.~\ref{prop:sizeq}, Thm.~\ref{thm:rowtime}}};
\node[box] (s9) at (3,-4.95) {\textbf{\S\ref{sec:cone-collapse} Row three and dual bounds}\\{\scriptsize Thms.~\ref{thm:cone}, \ref{thm:dualrows}, \ref{thm:protected}}};
\node[app] (aB) at (-4.95,-6.65) {\textbf{App.~\ref{app:dense-sh} Matrix SH}\\{\scriptsize Thm.~\ref{thm:matrixsat}, Cors.~\ref{cor:shn}--\ref{cor:shd}}};
\node[box] (s8) at (1.15,-6.65) {\textbf{\S\ref{sec:transitions} Transitions and raw width}\\{\scriptsize Thm.~\ref{thm:rateq}, Prop.~\ref{prop:roundcut}}};
\draw[arr] (s2) -- (s3);
\draw[arr] (s2) -- (s5);
\draw[darr] (s2) -- (aA);
\draw[arr] (s3) -- (s4);
\draw[arr] (s3) -- (s7);
\draw[arr] (s5) -- (s6);
\draw[arr] (s6) -- (s7);
\draw[arr] (s6) -- (s9);
\draw[arr] (s7) -- (s8);
\draw[arr] (s7) -- (s9);
\draw[arr] (s9) -- (s8);
\draw[darr] (s4) -- (aB);
\draw[darr] (s7) -- (aB);
\draw[darr] (s8) -- (aB);
\end{tikzpicture}
\caption{Selected dependencies. The arrow from Section~\ref{sec:cone-collapse} to Section~\ref{sec:transitions} supplies the row-three exception. Section~\ref{sec:cone-collapse} also supplies the search in Appendix~\ref{app:protected}. Appendix~\ref{app:dense-sh} also uses the hard families in Sections~\ref{sec:planar} and~\ref{sec:cone-collapse}.}
\label{fig:dag}
\end{figure}

\section*{Methodology}
\head{Introduction and methodology}
This work grew out of a computational complexity project the author began
with GPT-6~Astra in September 2026 and continued with GPT-6.2~Astra in
November and GPT-6.3~Astra in December. The author contributed early
ideas, helped redirect the research, coordinated independent AI reviews
and helped revise the paper for clarity and coherence.

GPT-6.3~Astra and Gemini~4~Neon were used extensively to draft, revise and
check the arguments and compare them with prior work. The
\href{https://github.com/LucBefpon/matroid-depth-classification/tree/v1.0.0}{GitHub supplement}
reproduces earlier Lean proofs of minor monotonicity, circuit depth and
the binary split recurrence in Section~2. It also includes finite tests
of matching in the row-sparse algorithm and the preservation of cut
witnesses under tree compression. The classification theorems are proved
in the text and have not been formalized in Lean.
\newpage

\section{Preliminaries: trees, splits, free groups, and rank-girth bounds}\label{sec:prelim}
\head{Preliminaries}

We give the proofs needed here. The tree and search tools through Theorem~\ref{thm:basic} also appear in Wolff~\cite[Sections~2, 5 and~6]{WolffOracle}, with the compression argument in Sections~3--4 there.
The free groups and two special counts below correspond to~\cite[Appendix~A]{WolffOracle}. We give the general $p$ bound and its sharp rank-girth consequence for use here.

\subsection{Rank, duality, local tree tests, and splits}
Let $M$ be a finite matroid on a finite ground set $E$ of \emph{labels}, with $n=|E|$ and rank function $r=r_M$, writing $r(M)=r_M(E)$.
The rank axioms state that $r$ is integer-valued, nondecreasing, $0\le r(X)\le |X|$, and submodular: $r(U)+r(V)\ge r(U\cup V)+r(U\cap V)$, equivalently diminishing returns: for $Y\subseteq Z$,
\begin{equation}\label{eq:diminish}
 r(Y\cup X)-r(Y)\ge r(Z\cup X)-r(Z).
\end{equation}
The \emph{closure} $\cl_M(Y)=\{e\in E : r(Y\cup\{e\})=r(Y)\}$ defines flats ($F=\cl_M(F)$).
Restriction $M\res B$ keeps ranks on $B$, deletion is $M\setm B=M\res(E\setm B)$, and contraction $M/B$ on $E\setm B$ has rank $r_{M/B}(X)=r(B\cup X)-r(B)$.
Deletions and contractions commute on disjoint sets, producing \emph{minors}.
By~\eqref{eq:diminish}, the rank lost on a set $X$ upon contracting $B$, namely $r(X)-r_{M/B}(X)$, is nondecreasing in $X$; thus zero loss on $X$ passes to every subset of $X$.

A \emph{direct sum} has ranks adding over its parts; equality on $E$ implies equality on all subsets by~\eqref{eq:diminish}.
The \emph{components} of $M$ are its nonempty indecomposable summands (each loop $r(\{e\})=0$ and each coloop forms a singleton component); $M$ is \emph{connected} if it has one component (or is empty).
For a basis $D$ of $M$ and $e\notin D$, there is a unique circuit $C(e,D)\subseteq D\cup\{e\}$, the \emph{fundamental circuit} of $e$; its \emph{support} $S_e=C(e,D)\setm\{e\}$ consists of all $x\in D$ for which $(D\setm\{x\})\cup\{e\}$ is a basis.
The connected components of the \emph{fundamental graph} joining each $e\notin D$ to $S_e$ coincide with the matroid components.
With an independence oracle (answering one bit per subset), greedy extension computes any rank in at most $n$ queries, and combining all contractions reduces any minor rank to at most two original ranks.

The \emph{dual} $M^*$ has rank $r^*(X)=|X|-r(E)+r(E\setm X)$; bases complement, deletion and contraction swap, and if $[\,I\mid B\,]$ represents $M$ over a field $\F$, then $[\,-B^{\mathsf T}\mid I\,]$ represents $M^*$ over $\F$.
The \emph{local connectivity}
\[
 \lambda_M(A,B)=r_M(A)+r_M(B)-r_M(A\cup B)
\]
is nondecreasing in each argument by~\eqref{eq:diminish}, equals $\dim(\spn(A)\cap\spn(B))$ for columns, and for any bipartition $E=A\mathbin{\dot\cup}B$ satisfies $\lambda_{M^*}(A,B)=\lambda_M(A,B)$.
Hence duality preserves components, and cut costs do not increase on passing to a minor and restricting both sides (by monotonicity of $\lambda$ for deletion and duality for contraction).

For a rooted tree $T$ with $r(E)$ edges and label map $f\colon E\to V(T)$, write $X_v$ for the labels placed at or below a nonroot vertex $v$, $m_v$ for the number of edges in the branch at $v$ including the edge entering $v$, and $\dep_T(v)$ for the length of the root-to-$v$ path.
Define the \emph{capacity} $\nu_M(X)=r(E)-r(E\setm X)$, which is nondecreasing and superadditive on disjoint sets by submodularity.

For the necessary branch inequality with leaf labels, compare~\cite[Section~4]{BKL2025}. We use both directions for arbitrary label positions.
\begin{lemma}[Local edge tests]\label{lem:local}
A rooted tree $T$ with $r(E)$ edges and label map $f\colon E\to V(T)$ satisfies~\eqref{eq:cover} if and only if
\begin{equation}\label{eq:local}
 m_v\le \nu_M(X_v)\qquad (v\ne\mathrm{root}).
\end{equation}
\end{lemma}
\begin{proof}
For necessity, the paths of $E\setm X_v$ miss all $m_v$ edges of the branch at $v$, so $r(E\setm X_v)\le r(E)-m_v$.
Conversely, for any $Y\subseteq E$, the edges missed by $P(Y)$ partition into maximal missed branches whose label sets $X_{v_i}$ are pairwise disjoint subsets of $E\setm Y$.
By~\eqref{eq:local} and superadditivity, the number of missed edges is at most $\sum_i \nu_M(X_{v_i})\le \nu_M(E\setm Y)=r(E)-r(Y)$.
\end{proof}

Notice that~\eqref{eq:local} forces $X_v\ne\varnothing$ for every nonroot vertex $v$, and moving any label down to a leaf can only enlarge each $P(Y)$~\cite[Lemma~3.2]{KKLM2017}.
We also recall constructive minor monotonicity~\cite[Proposition~3.3]{KKLM2017}: deleting a noncoloop or contracting a loop merely erases its label; contracting a nonloop $e$ contracts the tree edge entering $f(e)$ (which exists since $r(\{e\})=1$) and erases $e$---any $Y$ whose paths lose that edge previously covered the entire path to $f(e)$, so $r_{M/e}(Y)=r(Y\cup\{e\})-1\le |P(Y)|-1$, while other sets satisfy $r_{M/e}(Y)\le r(Y)$.
Deleting a coloop agrees with contracting it (retesting coloop status after each deletion).
Conversely, given a depth-decomposition for $M/e$ with $e$ a nonloop, prepending one edge above the root and placing $e$ at the old root yields a depth-decomposition for $M$, giving
\begin{equation}\label{eq:step}
 \delta(M/e)\le \delta(M)\le 1+\delta(M/e),
\end{equation}
which holds trivially for loops as well.
The depth of a direct sum equals the maximum depth of its summands (by restriction and by identifying roots).

The lower bound in the next lemma is due to Kardo{\v{s}} et al.~\cite[Proposition~3.4]{KKLM2017}.
\begin{lemma}[Circuit depth]\label{lem:circuit}
A circuit on $k\ge 1$ elements has contraction$^*$-depth $\lceil\log_2 k\rceil$.
Every circuit of a matroid of depth $d$ has size at most $2^d$.
\end{lemma}
\begin{proof}
A singleton loop has depth $0$.
For a circuit $C$ of size $k\ge 2$ in a depth-decomposition of height $d$, move all labels to leaves.
Every nonroot vertex satisfies $X_v\ne\varnothing$, so $\nu(X_v)=|X_v|-1$ and $b_v:=|X_v|-m_v\ge 1$.
At the children of the root, $\sum b_v = k-(k-1)=1$.
At the children of any nonroot internal vertex $v$, $\sum b_w = |X_v|-(m_v-1)=b_v+1\le 2b_v$, and at a leaf $|X_v|=b_v+1\le 2b_v$.
Bottom-up induction gives $|X_v|\le 2^{d-\dep_T(v)+1}b_v$, and summing over the children of the root yields $k\le 2^d$.
Conversely, for $k=2^j$ ($j\ge 1$), one root edge followed by a complete binary tree of height $j-1$ with two labels per leaf has $2^j-1$ edges and $b_v=1$ everywhere; contractions give all $k\le 2^j$.
Minor monotonicity gives the second assertion.
\end{proof}

\begin{lemma}[Postorder pivots]\label{lem:pivot}
Given a depth-decomposition of $M$, process the nonroot vertices in postorder (children before parents).
At each $v$ one can choose a pivot $e_v\in X_v$ outside $\cl_M\bigl((E\setm X_v)\cup\{\text{previous pivots}\}\bigr)$.
For every $v$, the $m_v$ pivots in its branch are independent in $M/(E\setm X_v)$.
\end{lemma}
\begin{proof}
Among earlier pivots, only the $m_v-1$ from proper descendants of $v$ lie outside $E\setm X_v$.
By~\eqref{eq:local}, $r\bigl((E\setm X_v)\cup\{\text{previous pivots}\}\bigr)\le r(E\setm X_v)+m_v-1\le r(E)-1$, so $e_v\in X_v$ exists.
Since $E\setm X_v$ is contained in the exterior of every vertex in the branch at $v$, each of the $m_v$ pivots adds rank~$1$ modulo $E\setm X_v$.
\end{proof}

For a bipartition $E=A\mathbin{\dot\cup}B$ into nonempty parts, call $k=\lambda_M(A,B)$ its \emph{cost} and write $D_{A,B}=(M/B)\oplus(M/A)$ for its \emph{residual matroid} on $A\cup B$.

For the split argument compare~\cite[Lemma~5.3]{BHJP2026}. The recursion in~\cite[Definitions~2.1 and~2.4]{BHJP2026b} also allows deletion and has a different singleton convention.
\begin{lemma}[Binary split recurrence]\label{lem:binary}
If $|E|\ge 2$, then
\begin{equation}\label{eq:binary}
 \delta(M)=\min_{A\mathbin{\dot\cup}B=E}\bigl(\lambda_M(A,B)+\delta(D_{A,B})\bigr),
\end{equation}
over nonempty $A,B$.
An optimal split and optimal trees for $M/B$ and $M/A$ yield an optimal tree for $M$.
Conversely, from any depth-decomposition of $M$ of height at most $h$, one can construct in polynomial time with rank access a nonempty split $(A,B)$ of cost $k=\lambda_M(A,B)$ and depth-decompositions of $M/B$ and $M/A$ of height at most $h-k$.
\end{lemma}
\begin{proof}
The ranks of $M/B$ and $M/A$ are $\nu_M(A)$ and $\nu_M(B)$, summing to $r(E)-k$, and their capacities on subsets of $A$ and $B$ agree with $\nu_M$.
Identifying the roots of trees for $M/B$ and $M/A$ and prepending $k$ common edges yields $r(E)$ edges satisfying~\eqref{eq:local} everywhere, including along the common prefix.

Conversely, in a tree of height at most $h$ for $M$, let $\ell$ be the length of the maximal root path common to all label paths, ending at $v^*$.
By~\eqref{eq:local} no branch leaves the prefix strictly above $v^*$, and by maximality of $\ell$ and $|E|\ge 2$, the branches below $v^*$ together with any labels placed at $v^*$ partition into two nonempty sets $A,B$.
The numbers of edges $e_A,e_B$ below $v^*$ on the two sides satisfy $e_A\le \nu_M(A)$ and $e_B\le \nu_M(B)$ by~\eqref{eq:local} and superadditivity, with $e_A+e_B=r(E)-\ell$.
Thus the nonnegative deficits $\nu_M(A)-e_A$ and $\nu_M(B)-e_B$ sum to $\ell-k$.
Prepending each side's deficit as a common path above its branches gives depth-decompositions of $M/B$ and $M/A$ of height at most $h-\ell+(\ell-k)=h-k$.
\end{proof}

Dualizing Lemma~\ref{lem:binary} turns contractions into restrictions.
For any matroid $N$, define $\dd(X)=\delta\bigl((N\res X)^*\bigr)$ for $X\subseteq E(N)$.
Then $\dd(\varnothing)=0$, $\dd(\{e\})=1$ if $e$ is a loop of $N$ and $0$ otherwise, $\dd$ is nondecreasing by minor monotonicity, and for $|X|\ge 2$,
\begin{equation}\label{eq:split}
 \dd(X)=\min_{A\mathbin{\dot\cup}B=X}\bigl(r_N(A)+r_N(B)-r_N(X)+\max\{\dd(A),\dd(B)\}\bigr)
\end{equation}
over nonempty $A,B$.

For represented $N\res X$, $\dd(X)$ is its \emph{deletion$^*$-depth} in the sense of Gajarsk{\'y}, Pek{\'a}rkov{\'a} and Pilipczuk~\cite[Theorem~2]{GPP2025}. The dual parameters in~\cite[Theorem~4.13 and Observation~5.6]{BHJP2026} assign depth one to every singleton.

In a fixed ambient matroid $M$ on $E$, write $M_X=M/(E\setm X)$ and $\beta(X)=\lambda_M(X,E\setm X)=r_M(X)-\nu_M(X)$ for $X\subseteq E$.
If $Y,Z$ split $X$ at cost $k$ in $M_X$, then
\begin{equation}\label{eq:boundary-cost}
 k=\nu_M(X)-\nu_M(Y)-\nu_M(Z),\qquad \max\{\beta(Y),\beta(Z)\}\le \beta(X)+k.
\end{equation}
The identity rewrites ranks in $M_X$ as capacities, and the inequality follows from $r_M(X)\ge r_M(Y)+\nu_M(Z)$ (by~\eqref{eq:diminish} since $Y\subseteq E\setm Z$) and its symmetric counterpart.
In particular, every component $C$ of $M_X$ satisfies $\beta(C)\le \beta(X)$ and $M_X\res C=M_C$.

For matrix realization compare~\cite[Theorems~1 and~20]{CCKKP2022}. We keep the given tree and prescribe the column basis as in~\cite[Proposition~6.1]{WolffOracle}.

\begin{proposition}[Row-basis realization]\label{prop:matrix}
Let $A$ be a matrix over a field $\F$ representing $M$.
For any depth-decomposition $(T,f)$ of $M$ and any prescribed column basis $F$, there is a row basis of $A$ with one row per nonroot vertex $v$ of $T$, zero outside $X_v$, whose entries are the $e_v$-coordinates in a column basis $B_v$ (possibly depending on $v$) containing a pivot $e_v\in F\cap X_v$ (so its $e_v$-entry is~$1$), and whose pivots exhaust $F$.
Choosing $e_v,B_v$ uses polynomially many independence queries, and evaluating the rows uses $A$.
\end{proposition}
\begin{proof}
At each step of Lemma~\ref{lem:pivot}, extend $(E\setm X_v)\cup\{\text{previous pivots}\}$ to a hyperplane $H_v$ of rank $r(E)-1$.
Since $F$ spans $M$, choose $e_v\in F\setm H_v$; the $r(E)$ independent pivots exhaust $F$.
Take $B_v$ to be a basis of $H_v$ together with $e_v$.
The $e_v$-coordinate functional in basis $B_v$ gives a row in the row space of $A$, vanishing outside $X_v$.
In postorder on both rows and pivot columns, the submatrix on $F$ is upper triangular with diagonal ones, so the rows form a row basis of $A$.
\end{proof}

Deleting the root of $T$ gives a row forest of height $\operatorname{height}(T)$ for a row basis of $A$.
Conversely, given any row forest for $A$, retain a spanning independent set of rows (reattaching each to its nearest surviving ancestor), add a common root, and assign each nonzero column to its deepest supporting row (and zero columns to the root); the path unions then satisfy~\eqref{eq:cover}.
For an $m\times n$ matrix $A$, choose coefficient rows giving these basis rows as combinations of the original rows. They are independent modulo the left kernel, so adjoining a basis of that kernel completes an invertible $m\times m$ multiplier $D$. The extra zero rows are isolated and do not raise any positive height.
(When $A=0$ and $m>0$, the dual tree-depth is~$1$ while $\delta(M(A))=0$, which is why the equality requires $A\ne 0$.)

\subsection{Split completion, exchange tables, and local search}
For nonempty disjoint sets $P,Q\subseteq E$ with $S=P\cup Q$, we consider bipartitions $(A,B)$ extending $(P,Q)$ at the same partial cost:
\begin{equation}\label{eq:tight}
 P\subseteq A,\quad Q\subseteq B,\quad \lambda_M(P,Q)=\lambda_M(A,B)=k.
\end{equation}

\begin{lemma}[Split completion]\label{lem:complete}
All completions $(A,B)$ satisfying~\eqref{eq:tight} are obtained by assigning the components $C$ of $M/S$ independently: $C$ may join $P$ precisely when
\begin{equation}\label{eq:assign}
 r_{M/P}(C)=r_{M/S}(C),
\end{equation}
and symmetrically for $Q$.
Every such completion yields the same residual rank function on $Y\subseteq E$:
\begin{equation}\label{eq:res}
 r_{D_{A,B}}(Y)=\lambda_M(P\cup Y,Q\cup Y)-k.
\end{equation}
\end{lemma}
\begin{proof}
Putting $A'=A\setm P$ and $B'=B\setm Q$, we have
\[
 r_{M/P}(A')+r_{M/Q}(B')\ge r_{M/S}(A')+r_{M/S}(B')\ge r_{M/S}(E\setm S),
\]
with equality throughout equivalent to~\eqref{eq:tight}.
The second equality means every component of $M/S$ stays intact; the first equality is equivalent to~\eqref{eq:assign} on every component assigned to $P$ (by monotonicity of contraction rank loss and subadditivity) and symmetrically for $Q$.
Moreover $\lambda_{M/P}(A',B)=\lambda_M(A,B)-\lambda_M(P,B)=k-k=0$, so $M/P$ splits as a direct sum on $A'$ and $B$, matching $M/S$ on $A'$ and $M/A$ on $B$.
Treating contracted labels as loops, $r_{M/P}(Y)=r_{M/S}(Y\cap A)+r_{M/A}(Y\cap B)$.
Adding the symmetric identity for $M/Q$ and subtracting $r_{M/S}(Y)=r_{M/S}(Y\cap A)+r_{M/S}(Y\cap B)$ gives $r_{D_{A,B}}(Y)=r_{M/P}(Y)+r_{M/Q}(Y)-r_{M/S}(Y)=\lambda_M(P\cup Y,Q\cup Y)-k$.
\end{proof}

\begin{lemma}[Seed of a feasible split]\label{lem:seed}
Fix a basis $D$ of $M$ and a split $(A,B)$ of cost $k>0$ satisfying $k+\delta(D_{A,B})\le h$.
There exist $k$ elements of $E\setm D$ whose fundamental-circuit union $S$ satisfies: $P=S\cap A$ and $Q=S\cap B$ are nonempty independent sets, \eqref{eq:tight} holds, and $|P|,|Q|\le k\,2^{h-k}$.
\end{lemma}
\begin{proof}
Extend $D\cap A$ and $D\cap B$ to bases of $A$ and $B$, adding exactly $r(A)+r(B)-|D|=k$ elements of $E\setm D$, and let $S$ be the union of their fundamental circuits.
Then $P,Q$ are independent, $D\cap S$ is a basis of $S$, and $\lambda_M(P,Q)=|S|-|D\cap S|=k$, forcing $P,Q\ne\varnothing$.
The restriction $(M/B)\res P$ has nullity $\lambda_M(P,B)=k$ and no coloops (every $e\in P$ lies in a chosen circuit contained in $P\cup B$).
A coloop-free matroid of nullity $k$ is covered by the $k$ fundamental circuits of any basis; since $\delta((M/B)\res P)\le h-k$, Lemma~\ref{lem:circuit} bounds each circuit by $2^{h-k}$, giving $|P|\le k\,2^{h-k}$ and symmetrically $|Q|\le k\,2^{h-k}$.
\end{proof}

\begin{lemma}[Exchange table]\label{lem:exchanges}
Fix a basis $D_0$ of a matroid $M_0$ on $E_0$.
The \emph{radius-$t$ exchange table} records all independence answers on sets
\begin{equation}\label{eq:exchanges}
 (D_0\setm U)\cup P,\qquad U\subseteq D_0,\ P\subseteq E_0\setm D_0,\ |U|=|P|\le t.
\end{equation}
For any $Z\subseteq E_0$, it determines $\min\bigl(t,\,r_{M_0}(Z)-|D_0\cap Z|\bigr)$.
For $M=M_0/(E_0\setm X)$, define the excess $\eta_X=|D_0\cap X|-r_M(X)=r_{M_0}(E_0\setm X)-|D_0\setm X|\ge 0$.
Then $\eta_{E_0}=0$, a split $(A,B)$ of $M$ of cost $k$ satisfies $\eta_A+\eta_B=\eta_X+k$, component steps sum excesses, and whenever $\eta_X\le t-h$ the table gives the exact rank in $M$ of every $Y\subseteq X$ with $|Y\setm D_0|\le h$.
\end{lemma}
\begin{proof}
For $0\le j\le t$, $r_{M_0}(Z)-|D_0\cap Z|\ge j$ iff some positive table entry with $|P|=j$ has $P\subseteq Z$ and $U\cap Z=\varnothing$ (for necessity, extend $D_0\cap Z$ to a basis of $Z$, pick $j$ added labels as $P$, and complete to a basis of $M_0$ using $D_0$).
The identities for $\eta_X$ follow from $r_M(X)=|D_0|-r_{M_0}(E_0\setm X)$ and additivity.
If $|Y\setm D_0|\le h$ then $h\ge 0$ and both $E_0\setm X$ and $(E_0\setm X)\cup Y$ have excess at most $\eta_X+h\le t$, so even a lookup returning $t$ is exact.
\end{proof}

\begin{proposition}[Local search]\label{prop:local}
On $m$ elements and any integer threshold $t\ge 0$, one can deterministically find an optimal depth-decomposition up to threshold $t$, or certify $\delta(M)>t$, in time $2^{O(2^t)}(m+1)^{O(t+1)}$ using $(m+1)^{O(t+1)}$ independence queries.
\end{proposition}
\begin{proof}
Cap $t$ at $r(M)$, build the radius-$t$ exchange table at a basis $D_0$ of $M_0$ in $(m+1)^{O(t+1)}$ queries, and recurse on contracted subproblems $M=M_0/(E_0\setm X)$ at budget $h$ with $\eta_X\le t-h$.
Accept $r(M)=0$, reject $r(M)>0$ at $h=0$, handle $|X|\le 1$ directly, and solve components separately when disconnected (each component $C$ satisfies $M\res C=M_0/(E_0\setm C)$ with $\eta_C\le\eta_X$).
On connected $M$ with $|X|\ge 2$, choose a basis $D\subseteq D_0\cap X$ greedily, retain a path candidate if $r(M)=h$, and for each $1\le k<h$ enumerate all $k$-sets in $X\setm D$ whose fundamental-circuit union $S$ has $|S|\le 2k\,2^{h-k}$, try every division $S=P\mathbin{\dot\cup}Q$ into nonempty independent sets of size $\le k\,2^{h-k}$, construct one completion via Lemma~\ref{lem:complete}, recurse on both children at budget $h-k$, and return the best valid split via Lemma~\ref{lem:binary}.

Soundness and completeness follow from Lemmas~\ref{lem:complete} and~\ref{lem:seed} (noting a cost-$h$ split can succeed only when $r(M)=h$, covered by the path candidate).
Here $D_0\cap X$ spans $M$ since the exterior is contracted. As $D\cap S$ is a basis of $S$, $D\setm S$ is a basis of $M/S$. Fundamental circuits and components in both matroids are read by testing $(D\setm\{x\})\cup\{e\}$ with at most one label outside $D_0$.
For each component $C$ of $M/S$, $D\cap C$ is already independent in $M/P$ of size $r_{M/S}(C)$ (as $P\subseteq S$), so~\eqref{eq:assign} holds iff $r_M\bigl(P\cup(D\cap C)\cup\{e\}\bigr)=r_M(P)+|D\cap C|$ for every $e\in C\setm D$; since $|P\setm D_0|\le |S\setm D|=k$, every rank lookup uses at most $k+1\le h$ labels outside $D_0$ and is answered exactly by the single radius-$t$ table (Lemma~\ref{lem:exchanges}).
The $k\,2^{h-k}\le 2^h-2^{h-k}$ inequality ($k+1\le 2^k$) makes the division bits telescope along each path. The total number of seed labels guessed off the basis is at most $t$, counting also a final failed guess. Component steps cannot be consecutive. Thus the guesses and child choices use $O(2^t+(t+1)\log_2(m+1))$ bits, also for rejected branches. Scanning the table for each rank lookup costs $(m+1)^{O(t+1)}$, within the stated time.
\end{proof}

\begin{lemma}[Tree determination]\label{lem:table}
Given a basis $D_0$, the radius-$t$ exchange table determines all valid depth-decompositions of height at most $t$.
\end{lemma}
\begin{proof}
For each nonroot vertex $v$ of a proposed tree with $|D_0|$ edges, \eqref{eq:local} and~\eqref{eq:cover} require $0\le s_v:=|D_0\cap X_v|-m_v\le \dep_T(v)-1$.
Indeed the exterior contains $D_0\setm X_v$, and the independent set $D_0\cap X_v$ covers at most the branch edges and the $\dep_T(v)-1$ edges above them.
Within this range, \eqref{eq:local} is equivalent to $r(E_0\setm X_v)-|D_0\setm X_v|\le s_v$, and since $s_v+1\le \dep_T(v)\le t$, the radius-$t$ table detects every violation.
\end{proof}

We record the unrestricted baseline of~\cite[Theorem~5.7]{WolffOracle}, proved here in Appendix~\ref{app:basic}.

\begin{theorem}[Unrestricted optimization]\label{thm:basic}
For every finite matroid $M$ on $n$ elements, a deterministic independence-oracle algorithm computes $d=\delta(M)$ and an optimal depth-decomposition in time $2^{O(2^d)}(n+1)^{O(1)}$.
At a given threshold $t$, it returns an optimum if $d\le t$ and an excluded minor for depth at most $t$ otherwise, in time $2^{O(2^t)}(n+1)^{O(1)}$.
\end{theorem}

\subsection{Four-basis decomposition into free groups}
Fix a connected subproblem $M=M_0/(E_0\setm X)$ with $|X|\ge2$, budget $h$, $\eta_X\le t-h$, cost $1\le k<h$, basis $D\subseteq D_0\cap X$, and seed $S$ of $k$ fundamental circuits as in Proposition~\ref{prop:local}.
Write $N=M^*$, $T=X\setm S$, and $R=N/T=(M\res S)^*$, so $r(R)=k$ and $R$ is loopless.
A division $S=P\mathbin{\dot\cup}Q$ has independent parts in $M$ precisely when both $P$ and $Q$ span $R$.
Guess disjoint bases $B_1,B_2$ of $R$, assigned to sides $1$ and $2$.
Let $\mathcal{C}$ be the components of $N\res T$, and for $C\in\mathcal{C}$ and $i\in\{1,2\}$ put
\[
 U_{Ci}=\{e\in S : e\notin \cl_N(B_i\cup(T\setm C))\}.
\]
A full bipartition respecting $B_1,B_2$ has cost $k$ precisely when every $C\in\mathcal{C}$ stays intact and
\begin{equation}\label{eq:forces}
 e\in U_{Ci}\text{ assigned to side }i \quad\Longrightarrow\quad C\text{ assigned to side }i.
\end{equation}
Indeed, if side $i$ receives $T_i\subseteq T$, its rank in $N$ is at least $k+r_N(T_i)$, summing to at least $2k+r_N(T)=r_N(X)+k$; equality holds iff $N\res T$ splits as a direct sum on $T_1,T_2$ and $B_i\cup T_i$ spans side $i$, which via fundamental circuits over $B_i$ plus component bases of $N\res T$ is equivalent to~\eqref{eq:forces}.

\begin{lemma}[Free-group decomposition]\label{lem:free}
For fixed $B_1,B_2$, the seed divisions admitting a cost-$k$ completion partition into at most $|S|^{2k}$ cases, with polynomial work per guess given the rank tests below.
In each case there are fixed sides $L_1\supseteq B_1$, $L_2\supseteq B_2$ and disjoint groups $J_1,\ldots,J_b$ covering the remainder, each meeting $S$, such that:
\begin{enumerate}
\item assigning $J_1,\ldots,J_b$ arbitrarily between the two sides yields one representative cost-$k$ completion per seed division in the case;
\item for each $i\in\{1,2\}$, the components of $(N/L_i)\res\bigl(\bigcup_{j=1}^b J_j\bigr)$ are precisely $J_1,\ldots,J_b$.
\end{enumerate}
All rank tests needed to construct $R$, $\mathcal{C}$, and $U_{Ci}$ are answered exactly by the radius-$t$ exchange table at $D_0$.
\end{lemma}
\begin{proof}
Form the directed graph on $S$ with arcs $e\to f$ whenever $e\in U_{C1}$ and $f\in U_{C2}$ for some $C\in\mathcal{C}$; placing $e$ on side~$1$ forces $f$ to side~$1$, and placing $f$ on side~$2$ forces $e$ to side~$2$.
Order the strongly connected components topologically (and labels within them arbitrarily), so any backward arc stays inside one strongly connected component.

Guess the greedy basis of $R$ on side~$1$ in this order and on side~$2$ in reverse order (at most $|S|^{2k}$ choices).
Check that both guesses are bases in the indicated orders. Mark each guessed element and $B_1,B_2$ with their sides. In each pass, mark for the opposite side every label outside the guessed basis that is independent over its earlier members (characterizing the two greedy bases).
Propagate side-$1$ marks forward along arcs and side-$2$ marks backward, rejecting conflicts; whenever a marked label requires $C\in\mathcal{C}$ by~\eqref{eq:forces}, fix $C$ to that side.

We claim that for every unfixed $C\in\mathcal{C}$, the unmarked labels of $U_{C1}$ and $U_{C2}$ coincide.
Let $e\in U_{C1}$ be unmarked.
Then $e$ is spanned in $R$ by earlier members of the first greedy basis.
None of those earlier members lies in $U_{C1}$ (else $C$ would be fixed) or in $U_{C2}$ (else the backward arc from $e$ to that earlier member would stay in one strongly connected component and mark $e$).
In $N'=N/(T\setm C)$, those earlier members are thus spanned by both $B_1$ and $B_2$.
If $e\notin U_{C2}$, then $B_2$ also spans $e$ in $N'$; since contracting $C$ preserves $r_{N'}(B_2)$, it preserves all ranks on $\cl_{N'}(B_2)$, so the earlier members already span $e$ in $N'$, hence $B_1$ spans $e$ in $N'$, contradicting $e\in U_{C1}$.
The reverse inclusion follows symmetrically from the reverse greedy order.

No unmarked label can require a fixed component on the opposite side of its fixing mark, since propagation would then mark that label too.
Join each unfixed $C$ to the unmarked seed labels in the common set $U_C$. Assign unfixed components with $U_C=\varnothing$ to side~$1$ (entering $L_1$, leaving the residual matroid unchanged by Lemma~\ref{lem:complete}).
The connected components of this bipartite join, together with isolated unmarked seed labels, form $J_1,\ldots,J_b$ and satisfy~(i); cases for fixed $B_1,B_2$ are disjoint because the seed division determines both greedy bases.

For~(ii), connectedness of $N$ on $|X|\ge 2$ rules out loops in $N\res T$.
Put $T_j'=J_j\cap T$ and $t_j=r_N(T_j')$.
By equality in the rank lower bounds, $r_N(L_i\cup\bigcup_{j\in I}J_j)=r_N(L_i)+\sum_{j\in I}t_j$, so component bases of $T_j'$ form a basis of $(N/L_i)\res\bigl(\bigcup_j J_j\bigr)$.
Contracting a basis of $L_i$ built from $B_i$ and bases of its assigned components leaves internal fundamental circuits on $T_j'$ unchanged. The fundamental support of each remaining seed label meets precisely its joined components in $T_j'$. Thus the fundamental graph gives exactly the claimed groups, including isolated seed labels, which become loops in the indicated restriction of $N/L_i$.

Finally, for radius-$t$ access at $D_0$: $X\setm D$ is a dual basis containing a basis $F_T=T\setm D$ of $N\res T$, and $|S\setm D|=k<h$.
Ranks in $R=(M\res S)^*$ query subsets of $S$, using at most $k<h$ labels outside $D_0$.
Components of $N\res T=(M/S)^*$ are read via the equivalent primal basis exchanges $(D\setm\{x\})\cup\{y\}$ in $M$ (using $1$ label outside $D$, or directly via dual exchanges on $T$ whose complements in $X$ use at most $k+1\le h$ labels outside $D$).
Testing $e\in U_{Ci}$ (only needed for $e\in S\setm B_i$) via dual exchange $\bigl((B_i\cup F_T)\setm\{y\}\bigr)\cup\{e\}$ ($y\in F_T\cap C$) has complement $W=(D\cap T)\cup\{y\}\cup(S\setm(B_i\cup\{e\}))$ in $X$; since $D\subseteq D_0$, we have $|W\setm D_0|\le |W\setm D|\le k+1\le h$, so $\eta_X+|W\setm D_0|\le (t-h)+h=t$.
Lemma~\ref{lem:exchanges} applies throughout.
\end{proof}

For $I\subseteq\{1,\ldots,b\}$, put $J_I=\bigcup_{j\in I}J_j$, $t_j=r_N(J_j\cap T)$, and $s(I)=r_R(S\cap J_I)$, calling $s_j=s(\{j\})\ge 1$ the \emph{seed rank} of $J_j$.
We claim
\begin{equation}\label{eq:groupgain}
 r_N(J_I)=s(I)+\sum_{j\in I} t_j.
\end{equation}
Indeed, write $J=J_I$ and $T_i=L_i\cap T$.
Placing $J$ on side~$i$ and all other groups opposite gives seed gain $k$ over $T_i\cup(J\cap T)$, unchanged upon contracting the rest of $T$, hence unchanged on the subset $J\cap S$; thus $r_N(J\cup T_i)=s(I)+\sum_{j\in I}t_j+r_N(T_i)$ for $i=1,2$.
Meanwhile $r_N(J\cup T_1\cup T_2)\ge s(I)+\sum_{j\in I}t_j+r_N(T_1)+r_N(T_2)$ by contracting $T$.
Submodularity on $J\cup T_1$ and $J\cup T_2$ gives the upper bound in~\eqref{eq:groupgain}, and contracting $T$ gives the lower bound.

Fixing either side $L_i$, put $\bar r(Y)=r_{N/L_i}(Y)$ and $\sigma(Y)=r_N(Y)-\bar r(Y)$ for $Y\subseteq J_{\{1,\ldots,b\}}$.
Then $\sigma$ is nondecreasing, $\sigma(J_I)=s(I)\le k$, and if $(A,B)$ splits $J_I$ at cost $q$ in $N$ while dividing $u$ groups, Lemma~\ref{lem:free}(ii) implies each divided group adds at least~$1$ to $\lambda_{N/L_i}(A,B)$, yielding
\begin{equation}\label{eq:integral}
 u+\sigma(A)+\sigma(B)\le q+s(I).
\end{equation}

\subsection{General-\texorpdfstring{$p$}{p} group counts and the sharp rank-girth bound}
For an integer $p\ge 1$ and real $h\ge0$, define the piecewise-linear function
\begin{equation}\label{eq:density}
 A_p(h)=2^\ell\bigl(1+i/p\bigr)\qquad
 (\ell=\lfloor h/p\rfloor,\quad i=h-p\ell).
\end{equation}
Note that $A_p$ is strictly increasing, $A_p(0)=1$, $A_p(h+p)=2A_p(h)$, every unit step gains at least $1/p$, and $2^{h/p}\le A_p(h)\le 2\cdot 2^{h/p}$.

\begin{lemma}[Group counts]\label{lem:rare}
In a case of Lemma~\ref{lem:free}, suppose $\dd(J_I)\le h$ for an integer $h$ and put $s=s(I)$.
\begin{enumerate}
\item Fix an integer $p\ge 1$. If every subcollection of $I$ of seed rank strictly below $p$ contains at most as many groups as its seed rank, then $|I|\le s\,A_p(h)$.
\item In particular (taking $p=2$), the number of groups in $I$ with $s_j\ge 2$ plus the number of distinct parallel classes of $R$ represented by groups in $I$ with $s_j=1$ is at most $s\,A_2(h)\le 2s\,2^{h/2}$.
\item For every integer $a\ge 0$, at most $2s\,2^{h-a}$ groups in $I$ with $s_j=1$ satisfy $\dd(J_j)>a$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(i), induct on $|J_I|$, discarding groups as needed by minor monotonicity.
If $s<p$ or $|I|\le 1$, the bound holds directly since $A_p(h)\ge 1$.
Otherwise, take a feasible split $(A,B)$ of $J_I$ at cost $q$ by~\eqref{eq:split}, put $a=A_p(h-q)$, let $u$ count divided groups, and let $x,y$ be the seed ranks of the intact groups in $A$ and $B$.
By~\eqref{eq:integral}, $x,y\le s$ and $u+x+y\le s+q$.
\begin{itemize}
\item If $y<p$, induction on the $A$-groups and the rank hypothesis on the $B$-groups give at most $xa+y+u=x(a-1)+(x+y+u)\le sa+q\le s\,A_p(h)$, since $s\ge p$ and each of the $q$ steps of $A_p$ gains at least $1/p$. The case $x<p$ is symmetric.
\item If $q\ge p$, using $x+y\le 2s$ on the $(a-1)$-term gives $(x+y)a+u\le 2sa+q-s\le 2sa+q-p\le s\,A_p(h)$, since $A_p(h-q+p)=2a$ and the remaining $q-p$ steps each gain at least $1/p$.
\item If $x,y\ge p$ and $0\le q<p$, then $s\ge 2p-q$. Over any $q$ consecutive steps, $A_p(h)/A_p(h-q)$ equals $(p+i)/(p+i-q)$ for $i\ge q$ and $2(p+i)/(2p+i-q)$ for $0\le i<q$ (with $h=p\ell+i$); both are at least $2p/(2p-q)$ (attained at $i=0$). Hence $(x+y)a+u\le (s+q)a\le s\frac{2p}{2p-q}a\le s\,A_p(h)$.
\end{itemize}
For~(ii), keep all groups with $s_j\ge 2$ and one representative per parallel class among those with $s_j=1$, and apply~(i) at $p=2$ (using $A_2(h)\le \frac{3}{2\sqrt 2}2^{h/2}<2\cdot 2^{h/2}$).

For~(iii), restrict to the counted groups and put $v=h-a$.
If $v\le 0$, no such group exists; if $|I|\le 1$, the bound holds.
Split feasibly at cost $q$.
If $q<v$, induction gives at most $u+2(x+y)2^{v-q}\le 2(s+q)2^{v-q}\le 2s\,2^v$ groups.
If $q\ge v$, then $h-q\le a$, so every counted group divides.
In each divided group $J_j$, both sides fit $h-q$, so the induced cost in $N$ is at least $a+1-(h-q)=q-v+1$.
Since $\sigma(J_j)=1$, the private cost in $N/L_i$ is at least $\max(1,q-v)$.
Summing as in~\eqref{eq:integral} yields $|I|\le (q+s)/\max(1,q-v)\le v+1+s\le 2s\,2^v$.
\end{proof}

Applying the exact same induction to individual elements of a matroid gives a sharp rank-girth bound.

\begin{proposition}[Sharp rank-girth bound]\label{prop:girth-density}
Let $p\ge 1$ be an integer. If a matroid $N$ of rank $r$ has no circuit of size at most $p$, then
\begin{equation}\label{eq:girth-density}
 |E(N)|\le r\,A_p\bigl(\delta(N^*)\bigr).
\end{equation}
For every such $p$ and integer height $h=p\ell+i\ge 0$ ($0\le i<p$), equality holds at $r=p$ on the uniform matroid $U_{p,\,2^\ell(p+i)}$, and hence at every positive multiple of $p$ by direct sums.
\end{proposition}
\begin{proof}
Repeat the induction of Lemma~\ref{lem:rare}(i) with individual labels as groups and ordinary rank $r_N$ in place of $s(I)$: here $u=0$, $x+y=r+q$, and every subset of rank below $p$ is independent since girth exceeds $p$.
For sharpness on $N=U_{p,\,2^\ell(p+i)}$, every circuit has size $p+1>p$ and $|E(N)|=p\,A_p(h)$.
Bisecting $\ell$ times at cost $p$ in~\eqref{eq:split} leaves subsets of size $p+i$ whose duals have rank $i$ (hence depth at most $i$), showing $\delta(N^*)\le h$; strict monotonicity of $A_p$ together with~\eqref{eq:girth-density} forces $\delta(N^*)=h$.
\end{proof}

\section{Optimal coefficient one on planar subcubic Hamiltonian graphs}\label{sec:planar}
\head{Planar subcubic hardness at coefficient one}

A Hamiltonian cycle on $2^t$ vertices forms a spanning circuit of size $2^t$ and therefore forces contraction$^*$-depth at least~$t$ by Lemma~\ref{lem:circuit}.
We show that deciding whether equality holds is already NP-complete and captures the full doubly exponential leading coefficient~$1$ under SH, even on simple planar subcubic graphs of bounded pathwidth and branch-decomposition cut connectivity at most~$2$.

\subsection{Linear reduction from 3-SAT to tripartite exact cover}
For the complexity of satisfiability variants see~\cite{Schaefer1978}. For parsimonious reductions involving exact-one satisfiability, exact cover and three-dimensional matching see~\cite[Theorem~3.8]{HMRS1998} and~\cite[Sections~4.2.1--4.2.2]{TWLR2026}.
We give the explicit linear construction needed for our size, incidence, and power-of-two bounds.

Parse the input, remove unused variable names and renumber the occurring variables. For $m=0$ clauses use a fixed yes-instance, for example the output below for $(v\vee v\vee v)$.
Assume $m\ge 1$, and let $p_0$ be the least power of two with $p_0\ge m$, so $m\le p_0<2m$.
If the formula contains an empty clause, form $u=4p_0$ unsatisfiable exact-one constraints $[x,x,x]$ on a single fresh variable $x$.
Otherwise, repeat a literal within any clause of fewer than three literals so each clause has three positions, and append $p_0-m$ padding clauses $(v_i\vee v_i\vee v_i)$ on fresh variables (each forced true, extending every satisfying assignment uniquely).
For each resulting clause $a\vee b\vee c$, write $[u_1,u_2,u_3]$ for the constraint that exactly one of $u_1,u_2,u_3$ is~$1$, introduce five fresh variables $x,y,z,w,s$, and impose the four constraints
\[
 [a,x,z],\qquad [b,y,z],\qquad [x,y,w],\qquad [z,\neg c,s].
\]
The first three uniquely determine $x,y,z,w$ with $z=\neg(a\vee b)$ (since $z=1$ forces $a=b=0$, while $a=b=z=0$ forces $x=y=1$, contradicting $[x,y,w]$), and the fourth admits a unique $s$ if and only if $a\vee b\vee c=1$.
This produces $u=4p_0$ exact-one constraints whose solutions biject with the satisfying assignments of the original formula (counting only occurring variables).

Now introduce four distinct elements $a_i,b_i,T_i,F_i$ for each literal occurrence $i$ among the $3u$ constraint positions (giving repeated literals their own elements).
Order the occurrences of each variable cyclically, writing $i'$ for the successor of $i$ (so $i'=i$ when a variable occurs once).
Allow two triples per occurrence: one on $\{a_i,b_i\}$ together with the token in $\{T_i,F_i\}$ that leaves available the literal's truth-value token when the variable is true, and one on $\{b_i,a_{i'}\}$ with the opposite token (for a positive occurrence, $\{a_i,b_i,F_i\}$ and $\{b_i,a_{i'},T_i\}$).
Covering each $b_i$ and $a_{i'}$ exactly once forces consistent choices around every variable cycle (including cycles of length~$1$, where the two triples differ in $\{T_i,F_i\}$) and leaves precisely each occurrence's literal-value token available.

For each of the $u$ constraints, add three disjoint pairs of new elements whose third elements must be drawn from the menus
\[
 \{T_1,T_2,T_3\},\qquad \{F_1,F_2\},\qquad \{F_2,F_3\}
\]
(numbered locally $1,2,3$).
These three pairs can be completed to triples if and only if exactly one literal is true, and then the two available false tokens match the last two pairs uniquely.
Partition the ground set into three classes: $X$ (all $a_i$ and first pair elements), $Y$ (all $b_i$ and second pair elements), and $Z$ (all $T_i,F_i$).
Each class has $6u=24p_0$ vertices, there are $(6+3+2+2)u=13u=52p_0$ triples, and every vertex has degree $2$ or $3$.
Finally, adjoin $12p_0$ disjoint forced triples on $12p_0$ fresh vertices per class.
This yields a tripartite exact-cover instance with
\[
 g=64p_0
\]
triples (a power of two, $g\ge 64$), $36p_0\le g$ vertices per class, no isolated vertices, and a bijection between satisfying assignments and perfect tripartite matchings.

\subsection{The cycle test, blocks, guards, and word equality}
Let $C$ be a spanning circuit of size $2^t$ in a represented matroid $M$ over a field $\F$, scaled so that $\sum_{c\in C}v_c=0$ is its unique relation up to scalar multiple.
For a cycle $C$ of $2^t$ edges oriented cyclically in a graph, each chord column is up to sign the sum of the columns on either arc $A\subseteq C$, called its \emph{interval}.
A \emph{hierarchy} of height $t$ is a perfect binary tree of height $t$ whose $2^t$ leaves are bijectively labelled by $C$.
Its \emph{clusters} are the leaf sets of its subtrees (including $C$ and singletons).
Call a cluster $S$ \emph{mixed} for a subset $A\subseteq C$ if $S$ meets both $A$ and $C\setm A$; say that the \emph{test} $A$ \emph{passes} if its mixed clusters form a chain under inclusion.

\begin{lemma}[Spanning-circuit test]\label{lem:cycletest}
Suppose $M$ is represented over a field $\F$ with a spanning circuit $C$ of size $2^t$ whose columns sum to zero, and every nonzero column outside $C$ is a nonzero multiple of $\sum_{c\in A}v_c$ for some $A\subseteq C$.
Then $\delta(M)=t$ if and only if there is a height-$t$ hierarchy on $C$ in which every test $A$ passes.
\end{lemma}
\begin{proof}
At $t=0$, a singleton spanning circuit forces $r(M)=0$ and no nonzero extra columns; the one-vertex tree works.
Assume $t\ge 1$.
Given a depth-decomposition $T$ of height $t$, first move all labels of $M$ to leaves (preserving~\eqref{eq:cover} for $M$), then restrict to $C$ without losing any edges since $r(C)=r(M)$.
In the proof of Lemma~\ref{lem:circuit}, equality $k=2^t$ forces every $b_v=1$ (as $b_v+1<2b_v$ for $b_v\ge 2$), so $T$ has one root edge, binary branching at every internal nonroot vertex, and two labels of $C$ at every depth-$t$ leaf.
Splitting each leaf pair into sibling leaves (with the bottom of the root edge as root) produces a height-$t$ hierarchy on $C$.

For each cluster $S$ of size at least~$2$, the corresponding nonroot vertex $v$ has $m_v=|S|-1$ branch edges.
The $2^t-|S|$ circuit columns outside $S$ are independent and already achieve the exterior rank upper bound $r(M)-m_v=2^t-|S|$ of Lemma~\ref{lem:local}.
Because $\F\cdot\mathbf{1}$ is the sole linear relation on $C$ (over every field, including characteristic~$2$), a nonzero multiple of $\sum_{c\in A}v_c$ lies in $\spn(C\setm S)$ if and only if the indicator of $A$ is constant on $S$, i.e., $S$ is not mixed for $A$.
Hence each extra column must belong to $X_v$ for every mixed cluster $S$ of its test $A$; these branches must therefore form a chain.

Conversely, collapse every bottom sibling pair to its parent, keeping both labels there, and add a new root with one edge entering the old hierarchy root. This gives $2^t-1$ edges and height $t$. Place each nonzero extra column at the vertex for its deepest mixed cluster, and zero columns at the root.
Every exterior $E\setm X_v$ then has rank exactly $2^t-|S|=r(M)-m_v$, certifying~\eqref{eq:local} by Lemma~\ref{lem:local}.
\end{proof}

A collection of disjoint sets of positions equipped with tests \emph{fits height $h$} if its positions map injectively to leaves of a perfect binary tree of height $h$ so that every test passes (padding unused leaves with blank positions in no test).
For $h\ge1$, a passing test of size at most $2^{h-1}$ must lie wholly in one child of the root. If it met both, it could fill neither, making both children mixed. For larger tests the same rule applies to the complement.
Conversely, these conditions together with passing the restricted tests in both children suffice, since the root is the only newly introduced cluster.

A \emph{block} consists of disjoint positive-length private runs $w_1,\ldots,w_s$ separated by positive-length gaps $q_1,\ldots,q_{s-1}$ in linear order $w_1,q_1,w_2,\ldots,q_{s-1},w_s$, with one test per run $w_i$ consisting of $w_i$ together with its adjacent gap(s).
Each gap lies in two consecutive tests; a blank position is treated as a test-free block of size~$1$.

\begin{lemma}[Whole-block splitting]\label{lem:blocksplit}
For $h\ge 1$, if every block in a collection has size at most $2^{h-1}$, then the collection fits height $h$ if and only if it partitions into two subcollections of whole blocks (possibly one empty) each fitting height $h-1$.
\end{lemma}
\begin{proof}
Each test has size at most $2^{h-1}$, so it lies wholly in one child; positive overlaps across consecutive gaps force every whole block into one child.
The converse joins the two subhierarchies under a new root.
\end{proof}

Given two nonblank blocks $R,S$ with facing end tests such that $R,S$ together fit height $b-1$, we \emph{enclose} them at level $b$ by concatenating their rows with a new gap $G$ of length $2^{b-1}$ (a \emph{guard}) between them, extending their two facing end tests by $G$.
The resulting block $J$ satisfies $2^{b-1}<|J|\le 2^b$.

\begin{lemma}[Guard enclosure]\label{lem:guard}
For any collection $\mathcal{T}$ of other blocks and blanks, $J,\mathcal{T}$ fit height $b$ if and only if $R,S,\mathcal{T}$ fit height $b-1$.
\end{lemma}
\begin{proof}
For sufficiency, place the guard $G$ alone in one child of the root and $R,S,\mathcal{T}$ in the other; both extended tests fill the guard half and restrict to their original tests on the other half.
For necessity, both extended tests exceed $2^{b-1}$, so their complements $C_1,C_2$ each lie in one child, with $C_1\cup C_2$ equal to all positions outside $G$.
If $C_1\cap C_2\ne\varnothing$, then $C_1\cup C_2$ lies in one child of size $2^{b-1}$, and restricting tests to that child proves the claim.
If $C_1\cap C_2=\varnothing$, then the two extended tests cover all $2^b$ leaves, forcing $\mathcal{T}=\varnothing$, and the standing precondition that $R,S$ fit height $b-1$ yields the claim.
\end{proof}

Given a list of $s\ge 2$ nonblank blocks fitting height $a$, we \emph{enclose the list} by joining the last two at level $a+1$ and successively enclosing each preceding block with the current join, raising the level by~$1$ each step to final level $a+s-1$.
Repeated application of Lemma~\ref{lem:guard} (with the remaining blocks as bystanders) guarantees legality at every join and shows that, alongside any bystanders $\mathcal{T}$, fitting height $a+s-1$ is equivalent to fitting the original list and $\mathcal{T}$ at height $a$.

\step{Testing word equality}
For any integer $\ell\ge 3$ and binary word $w\in\{0,1\}^\ell$, set
\[
 j_\ell=\lceil\log_2(\ell-2)\rceil,\qquad h_\ell=9+3j_\ell,\qquad z_\ell=2^{1+j_\ell}.
\]
We inductively build a left block $L(w)$ and right block $R(w)$ with outer guards at levels $h_\ell$ and $h_\ell-1$, respectively, such that for all $w,w'\in\{0,1\}^\ell$,
\begin{equation}\label{eq:wordtest}
 L(w),\,R(w')\text{ fit height }h_\ell \quad\Longleftrightarrow\quad w=w',
\end{equation}
and $|L(w)|+|R(w')|=2^{h_\ell}-z_\ell$ independently of $w,w'$ (so $z_\ell$ blanks fit alongside a matching pair).

For $\ell=3$ ($j_3=0$, $h_3=9$, $z_3=2$), interpret $w$ as $i\in\{0,\ldots,7\}$ and define its two odd codes $33+2i$ and $61-2i$ (summing to $94$).
Form $L(w)$ by enclosing two single-run blocks of lengths $33+2i$ and $61-2i$ at level~$9$. For $R(w')$ enclose two runs at level~$8$, of lengths $63-c'$ for the two codes $c'$ of $w'$. These complementary lengths sum to $32$.
Each pair fits height~$7$ because any two disjoint runs fitting in a given power of two can be placed as a prefix and a suffix of the leaf order (at every level, only the boundary cluster can be mixed).
Undoing both guards via Lemma~\ref{lem:guard} leaves height~$7$ (two height-$6$ halves of size $64$).
Since $94>64$ and $33+32=65>64$, Lemma~\ref{lem:blocksplit} forces one left run and one right run into each half.
Each matched pair satisfies $c+(63-c')\le 64$, hence $c\le c'$ because both $c,c'$ are odd; equal sums force $c=c'$ in both pairs.
Since $33+2i\le 47\le 61-2i$ throughout, the unordered pair $\{c_1,c_2\}$ uniquely recovers
\begin{equation}\label{eq:code}
 i=(\min\{c_1,c_2\}-33)/2,
\end{equation}
including the tie $(47,47)$ at $w=111$.
Conversely, equal codes give two pairs of total size $63$, each placed as a prefix and a suffix with one blank between, leaving $z_3=2$ blanks in all.

For $\ell>3$, append a padding zero if $\ell$ is odd to split $w$ into equal halves, and prefix the first half by~$0$ and the second by~$1$; their length $\ell'=\lceil\ell/2\rceil+1$ satisfies $3\le\ell'<\ell$ and $j_{\ell'}=j_\ell-1$.
Enclose the two left blocks of these halves at level $h_\ell$ to obtain $L(w)$, and the two right blocks at level $h_\ell-1$ to obtain $R(w)$ (each pair fits $h_{\ell'}+1=h_\ell-2$ by one merge).
Undoing both outer guards leaves height $h_{\ell'}+1$, splitting via Lemma~\ref{lem:blocksplit} into two height-$h_{\ell'}$ parts.
Each part contains exactly one shorter left block (whose size exceeds $2^{h_{\ell'}-1}$); after undoing its outer guard, two shorter right blocks would exceed the remaining capacity $2^{h_{\ell'}-1}$, so each part receives one left and one right block.
By induction the shorter words match; the prefix bits fix their order and the fixed length $\ell$ fixes padding, proving~\eqref{eq:wordtest}.
Unused space doubles to $z_\ell=2z_{\ell'}$, every private run has length at least~$2$, every gap has length at least~$128$, and each word pair has $4\cdot 2^{j_\ell}$ private runs.

\subsection{Main planar subcubic hardness theorem}
\begin{theorem}[Planar subcubic Hamiltonian hardness]\label{thm:fulltime}
It is NP-complete to decide whether the cycle matroid of a simple planar graph of maximum degree at most~$3$ has contraction$^*$-depth $t$, given a Hamiltonian cycle on $2^t$ vertices.
The hard outputs simultaneously have optimum $d\in\{t,t+1\}$, pathwidth at most~$4$, and a supplied branch-decomposition with every cut of raw connectivity at most~$2$.
The reduction outputs admit two separate totally unimodular representations over every field, each with at most $3$ nonzeros per row: one has a full identity block of order $r(M)$, and the other has at most $2$ nonzeros per column.

Under SH, for every fixed $0<\varepsilon<1$, no deterministic algorithm for the decision, the value, or constructing one optimal depth-decomposition on these inputs runs in bit time
\[
 2^{O(n^{1-\varepsilon})}L^{O(1)}\qquad\text{or}\qquad 2^{O(2^{(1-\varepsilon)d})}L^{O(1)}.
\]
Thus the leading coefficient~$1$ in Theorem~\ref{thm:basic} is optimal under SH.
\end{theorem}
\begin{proof}
\step{Eight comparisons and record enclosures}
Start with the tripartite exact-cover instance on $g=64p_0$ triples and $36p_0\le g$ vertices per class $X,Y,Z$.
Create one record of type $E$ per triple; for each vertex of degree $j$ in its class, create one record marked \emph{real} and $j-1$ records marked \emph{dummy}.
There are $g$ records of each type $E,X,Y,Z$.
Partitioning them into $g$ quartets (one of each type) whose three vertices are the endpoints of the triple and whose three marks agree is equivalent to a perfect tripartite matching. The all-real quartets give the matching and, conversely, a matching leaves exactly the required dummy counts. From here on only existence matters.

Set $\ell=3+\log_2 g\ge 9$, and form eight comparisons of length-$\ell$ words using the eight distinct three-bit prefixes $000,\ldots,111$ followed by $\log_2 g$ bits encoding either a vertex index in $\{0,\ldots,36p_0-1\}$, a mark bit ($1$ for real, $0$ for dummy), or zero:
\[
\begin{array}{c|c|l}
 \text{left}&\text{right}&\text{quantity compared}\\\hline
 E & X,Y,Z & \text{one endpoint index per class}\\
 X,Y & Y,Z & \text{marks on }X,Y\text{ and on }Y,Z\\
 X,Y,Z & Y,Z,X & \text{zeros (padding to }8\text{ comparisons)}
\end{array}
\]
The list lengths of word blocks for $E,X,Y,Z$ are $3,4,5,4$, respectively.
For a quartet of records, all $16$ blocks fit height $r=h_\ell+3$ if and only if all eight comparisons pass: dividing three times via Lemma~\ref{lem:blocksplit} forces one left block per height-$h_\ell$ part (by size) and then at most one right block (after peeling the left guard), so~\eqref{eq:wordtest} applies with prefixes enforcing the pairing.
Each quartet leaves $8z_\ell$ unused positions regardless of the words.

Each individual record list has at most $5\le 8$ blocks of height $h_\ell$, hence fits height $r$.
Enclose the lists of types $E,X,Y,Z$ by $2,3,4,3$ successive joins to final levels $r+12, r+10, r+7, r+3$, respectively, writing $H=r+12$ and $j=j_\ell$.
Notice that each starting budget is at least $r$.
Take all $4g$ record blocks together with $8gz_\ell=16g\,2^j$ blanks.
Per quartet the joins occupy the consecutive levels $r+1,\ldots,r+12$, consuming $2^H-2^r$ positions. The word blocks with their slack take $2^r$, so the total number of positions is $g\cdot 2^H=2^t$ for $t=H+\log_2 g$.

If this collection fits height $t$, applying Lemma~\ref{lem:blocksplit} $\log_2 g$ times yields $g$ parts of height $H$.
Each part must contain exactly one $E$-block (size $>2^{H-1}$); peeling its two outer joins leaves budget $r+10$, forcing one $X$-block per part, and repeating for $Y$ and $Z$ leaves all $16$ word blocks at height $r$, producing a valid matching.
Conversely, a valid matching builds height $t$ with the $8gz_\ell$ blanks filling the slack.
Regardless of satisfiability, grouping records into arbitrary quartets and merging $Z$ with $8z_\ell$ blanks ($r+4$), then $+Y$ ($r+8$), $+X$ ($r+11$), and $+E$ ($H+1$) always fits height $t+1$.

\step{Graph drawing, depth gap, and pathwidth}
Arrange all $4g$ blocks cyclically with at least one blank separator between consecutive blocks (there are $4\cdot 2^j\ge 32$ blanks per block on average) to form a cycle $C$ of $2^t$ edges, and draw a chord across each test interval.
Each run has length at least $2$ and every test includes an adjacent gap of length at least $128$ since every record is enclosed. Its complement includes all $16g\,2^j\ge8192$ blanks. Cutting $C$ at a separator blank, consecutive intervals $[a_i,b_i)$ within a block satisfy $a_i<a_{i+1}<b_i<b_{i+1}$ and $b_i<a_{i+2}$ when defined.
Thus the chords form a matching and both arcs of each chord have length greater than two. The graph $G$ is simple, subcubic and triangle-free. Only consecutive chords within a block alternate endpoints, so drawing them alternately inside and outside $C$ yields a planar embedding.

By Lemma~\ref{lem:cycletest}, $\delta(M(G))=t$ if and only if the matching exists.
To prove $\delta(M(G))\le t+1$ unconditionally, subdivide one separator blank edge into $2^t+1$ edges (inserting $2^t$ fresh blank positions) to fill the unused leaves of the height-$(t+1)$ hierarchy on a cycle of length $2^{t+1}$.
Lemma~\ref{lem:cycletest} gives depth $t+1$ for the subdivided graph, and contracting the $2^t$ inserted nonloop edges restores labelled $G$ with depth at most $t+1$ by minor monotonicity.
Along the linear vertex order starting at a separator blank $(v_{2^t-1},v_0)$, each prefix cut has at most two chords in progress; the bags $\{v_0,v_{k-1},v_k\}\cup\{v_a : \text{chord }(v_a,v_b)\text{ with }a<k\le b\}$ have size at most~$5$, giving pathwidth at most~$4$.

\step{Two separate TU representations and cut connectivity}
The reduced signed incidence matrix of $G$ (omitting one vertex row) represents $M(G)$ over every field, has at most $3$ nonzeros per row and at most $2$ per column, and is totally unimodular (expanding any square submatrix along a column of support $\le 1$, or using zero row sum when every column has two entries).

For the dual $N=M(G)^*$, use one coordinate $p$ for the cycle relation and one coordinate $y_i$ per chord relation (orienting chords consistently with their intervals): the dual columns are $y_i$ (chord), $p$ (blank), $p-y_i$ (private run), and $p-y_i-y_{i+1}$ (gap between tests $i,i+1$).
These relations are independent (by chord entries) and span the nullspace by dimension, representing $N$ over every field.
Choose one blank $p$ and, alternately along each block, $y_i$ (odd $i$) or $p-y_i$ (even $i$) as basis columns.
A gap column is now the difference of its even and odd basis columns. Every other nonbasis column is a unit or a difference of two units. This is a reduced signed incidence matrix $[\,I\mid R\,]$ of a loopless graph (use an extra vertex for the omitted row).
Dualizing gives $[\,-R^{\mathsf T}\mid I\,]$ representing $M(G)$ over every field: it is totally unimodular, has a full identity block of order $r(M(G))$, and has at most $3$ nonzeros per row.
The formats cannot coincide here. A nonbasis column of support at most two alongside a full identity block would give a circuit of size at most three, impossible in $G$. The standard row bound uses the specific basis above, since rows in a standard graphic matrix correspond to fundamental cuts of a spanning tree.

Group equal columns of $N$ into bundles. Order them along a caterpillar starting with the blanks $p$. Within each block take, for each successive index $i$, the chord $y_i$, its private run $p-y_i$, and then the following gap $p-y_i-y_{i+1}$ if present. At a bundle boundary the two sides share only the coordinate $p$ and at most one unfinished chord coordinate, so their spans intersect in dimension at most two. Replace each bundle leaf by a binary tree on its labels. Any cut inside a bundle has one side of rank at most one.
By duality invariance of $\lambda$, every cut has raw connectivity at most~$2$.

\step{Size, NP-completeness, and SH exclusion}
Each word pair uses $4\cdot 2^j$ private runs, so
\[
 n=2^t+32g\,2^j,\qquad 2^t=2^{24}g\,2^{3j},\qquad 2^j=\Theta(\log_2 g),
\]
giving $n=\Theta(m\log_2^3(m+2))$ and $2^d=\Theta(n)$ for both possible optima.
Constructing $G$, both matrices, the path-decomposition, and the cut tree takes polynomial time.
For NP membership verify simplicity, the degree bound, the supplied $2^t$-Hamiltonian cycle (which certifies $\delta(M(G))\ge t$), planarity by two-coloring the alternating-chord conflict graph, and a depth-decomposition of height at most $t$ via Lemma~\ref{lem:local}. Indeed, in any plane embedding the cycle separates the two chord sides, and nonalternating chords on each side can be drawn without crossings. No recognition of the reduction image is needed.
Under SH, either forbidden bound $2^{O(n^{1-\varepsilon})}L^{O(1)}$ or $2^{O(2^{(1-\varepsilon)d})}L^{O(1)}$ yields $2^{O((m\log_2^3(m+2))^{1-\varepsilon})}L_{\mathrm{SAT}}^{O(1)}=2^{O(m^{1-\varepsilon/2})}L_{\mathrm{SAT}}^{O(1)}$ for \textsc{3-Sat}, a contradiction.
\end{proof}

\begin{remark}[Optimal rational row transformations]\label{rem:rowmult}
The SH exclusion of Theorem~\ref{thm:fulltime} applies also to computing an invertible rational multiplier $D$ minimizing the dual tree-depth of $DA$ on either TU matrix $A$ of Theorem~\ref{thm:fulltime}.
Indeed, $A$ has full row rank $r=2^t-1\ge 1$, so by Proposition~\ref{prop:matrix} and its converse, the minimum dual tree-depth of $DA$ equals $\delta(M(A))$.
Given $D$ explicitly (of bit length $L_{\mathrm{out}}$ at most the algorithm's running time), form $DA$ and the graph on rows joining pairs that share a nonzero column position, in polynomial time in $L_{\mathrm{in}}+L_{\mathrm{out}}$. The graph tree-depth is the dual tree-depth of $DA$, since each column support is a clique and pairwise comparable rows lie on one path. Test tree-depth at most $t$ by recursing on components and trying every root in each component.
As $t\le\log_2 n$, the test takes $r^{O(t+1)}=2^{O(\log_2^2 n)}$ steps. This and the polynomial dependence on output length preserve either forbidden form and decide $\delta(M(A))=t$.
\end{remark}

\section{Full SH equivalence for graphic and cographic matroids}\label{sec:graphsh}
\head{Full SH equivalence for graphs}

Theorem~\ref{thm:fulltime} gives SH exclusions in $n$ and $2^d$ for cycle matroids. In $n$ we give the converse for both graphic and cographic matroids with graph input, without any width or image restriction.

\begin{proposition}[Graphic and cographic SH equivalence]\label{prop:graphSH}
For graphic matroids given by graphs, and separately for cographic matroids given by graphs (including simple graphs), the Satisfiability Hypothesis is equivalent to the absence of a fixed $0<\varepsilon<1$ and a deterministic algorithm of bit cost $2^{O(n^{1-\varepsilon})}L^{O(1)}$ for threshold decision on $n$ edges.
The same equivalence holds for computing the value $\delta$ or constructing one optimal depth-decomposition.
For the \emph{cycle matroids} of all graphs in the planar subcubic Hamiltonian class of Theorem~\ref{thm:fulltime}, all three equivalences also hold with $2^d$ in place of $n$, as does the one for the equality test there.
\end{proposition}
\begin{proof}
\step{Hardness direction}
For graphic matroids, Theorem~\ref{thm:fulltime} supplies the hardness direction directly.
For cographic matroids, the matrix $[\,I\mid R\,]$ constructed in the proof of Theorem~\ref{thm:fulltime} is the reduced signed incidence matrix of a loopless graph $G^*$ on $n$ edges whose cycle matroid is $N=M(G)^*$; thus $M^*(G^*)=M(G)$ has the same $n$ and depth.
If simple graphs are required, subdivide every edge of $G^*$ once to obtain a simple graph $H'$ on $2n$ edges.
In $M^*(H')$, each nonloop of $M^*(G^*)$ is duplicated in parallel (leaving contraction$^*$-depth unchanged: place the duplicate at the same tree vertex, and use restriction for the reverse) and each loop (bridge of $G^*$) becomes two loops, preserving depth exactly.

\step{Fast tree verification on graphs}
For the converse, given any graph $G$ on $n$ edges and integer threshold $t\ge 0$, we construct in polynomial time an equivalent \textsc{3-Sat} formula of $O(n\log_2^{O(1)}(n+2))$ clauses.
Handle $n=0$ directly ($\delta=0$). Work with an explicit edge list, permitting loops and parallel edges. After parsing in polynomial bit time remove isolated vertices and renumber the at most $2n$ remaining vertices.
Compute $r=r(M)$ once (by counting connected components for $M(G)$, or subtracting from $n$ for $M^*(G)$) and replace $t$ by $\min(t,r)$, so $t$ fits in $O(\log_2(n+2))$ bits regardless of $L$.
If $r=0$, the unique one-vertex tree works.

Assume $r\ge 1$.
A candidate tree $T$ with $r$ edges and label map $f$ is specified by vertices $0,1,\ldots,r$ (root~$0$), parent indices $p(v)\in\{0,\ldots,v-1\}$ for $v=1,\ldots,r$, and endpoints $f(e)\in\{0,\ldots,r\}$ for $e\in E$.
Every depth-decomposition admits such a numbering.
First validate all ranges, compute depths $\dep_T(v)$, subtree vertex counts $m_v$ (equal to branch edge counts for $v\ge 1$), and subtree label counts $|X_v|$ in linear time, and check $\max_v\dep_T(v)\le t$.
By Lemma~\ref{lem:local}, validity is now equivalent to $m_v\le r(M)-r_{M(G)}(E\setm X_v)$ in the graphic case, or $m_v\le |X_v|-r_{M(G)}(X_v)$ in the cographic case, for every nonroot $v$. Set $X_0=E$ for the traversal.

To compute all $r$ graphic ranks simultaneously, form a heavy-light decomposition of $T$~\cite{ST1983}: at each internal vertex select a child of maximum subtree size $m_w$, partitioning $V(T)$ into disjoint downward heavy paths.
List the paths in increasing order of their top vertices' indices (each path from top to bottom).
Because $p(v)<v$ and every non-heavy step at least halves subtree size, each root-to-vertex path crosses at most $\log_2(r+1)$ non-heavy links.
Consequently, for each edge $e\in E$, the positions of $\{v\in V(T) : e\in X_v\}$ form $O(\log_2(n+2))$ disjoint intervals in the list, produced in reverse-sorted order by jumping between path heads; hence both the active intervals (cographic) and their complementary intervals (graphic) are computed directly in $O(\log_2(n+2))$ steps per edge.

Build a balanced binary tree (segment tree) on the list of $r+1$ positions.
Each interval partitions into $O(\log_2(n+2))$ full subtrees (only the two boundary paths refine at each level); store each edge $e$ at the roots of the subtrees covering its active intervals (total $O(n\log_2^2(n+2))$ stored entries).
Traverse the segment tree depth first, inserting stored edges on entry and undoing insertions on exit using union-by-size disjoint sets without path compression (maintaining a rollback stack of merges and counting successful merges as the current graphic rank).
Each union/find takes $O(\log_2(n+2))$ steps because each pointer step at least doubles component size, and each rollback takes $O(1)$ steps.
At leaf $v$, the active edge set is precisely $E\setm X_v$ (graphic) or $X_v$ (cographic), verifying~\eqref{eq:local} for all $v=1,\ldots,r$ in $T_{\mathrm{ver}}=O(n\log_2^3(n+2))$ operations on $w=O(\log_2(n+2))$-bit words.

\step{Self-contained RAM-to-\textup{\textsc{3-Sat}} encoding via a Bene\v{s} network}
We encode acceptance by $O(n\log_2^{O(1)}(n+2))$ clauses of width at most three, using a rearrangeable switching network~\cite{Benes1964}. For memory consistency we use the Bene\v{s} routing approach of Ben-Sasson et al.~\cite[full version, Section~4.1]{BSCGT2013}. Compare the sorting circuits in~\cite[Theorem~2 and Section~3]{RAM2012} for a related random-access model.
Take a computable worst-case bound $T_{\mathrm{ver}}=O(n\log_2^3(n+2))$ on all guesses, using an absorbing halt state. Start with zero memory and fixed registers. Include writes of the renumbered input, threshold and guessed certificate in this bound and in the trace.
Each step has a constant number of memory access slots (padded by dummy reads). A slot records $(\text{address},\,\text{time},\,\text{old word},\,\text{new word})$ with the timestamp fixed to the step and slot indices, strictly ordered even within a step. Reads leave the word unchanged.
Local fan-in-2 Boolean circuits of size $w^{O(1)}$ enforce register transitions, program counter updates, address/word checks, and final acceptance.

Pad the tuples to a power of two $K=\Theta(T_{\mathrm{ver}})$ by reads of a reserved zero word at distinct later times. Route the tuples through a Bene\v{s} network of $O(K\log_2(K+2))$ two-way switches, using one shared switch bit across all bits of each pair of records.
Recursively, pairing inputs and outputs and routing one record from each pair into each of two half-size networks realizes every permutation: the prescribed input-pair to output-pair connections form a $2$-regular bipartite multigraph whose even cycles $2$-color alternately to select the two half-networks.
Conversely, every switch assignment defines a bijection.
Check locally at adjacent positions of the permuted output that tuples are strictly sorted by $(\text{address},\,\text{time})$, that the first occurrence of every address has $\text{old word}=0$, and that every subsequent occurrence at the same address has $\text{old word}$ equal to the previous $\text{new word}$.
By induction on time, this certifies exact RAM semantics.
Introduce a variable per gate output, forbid each inconsistent truth-table row by a clause of width at most three, fix input constants and require the accepting bit by unit clauses. This gives an equivalent \textsc{3-Sat} formula of $O(T_{\mathrm{ver}}\log_2(T_{\mathrm{ver}}+2)\,w^{O(1)})=O(n\log_2^{O(1)}(n+2))$ clauses in polynomial time.

If SH fails, fix one deterministic $2^{O(m^{1-\alpha})}L_0^{O(1)}$ \textsc{3-Sat} solver with $0<\alpha<1$. The clause bound absorbs the polylogarithms at saving $\alpha/2$, giving threshold decision in $2^{O(n^{1-\alpha/2})}L^{O(1)}$ bit time.
Trying thresholds $t=0,\ldots,r$ computes $\delta(M)$, and fixing the $O(n\log_2(n+2))$ certificate bits $(p,f)$ one at a time via unit clauses constructs an optimal tree in polynomially many calls.

Finally, throughout the planar subcubic Hamiltonian class with cycle length $2^t$, handshaking gives $2n\le3\cdot2^t$. For $M(G)$ the cycle gives $d\ge t$ by Lemma~\ref{lem:circuit}, so $n\le\tfrac32 2^d$. This transfers the saving to $2^d$ even without the output gap. For $M^*(G)$ the same comparison fails already on a bare cycle, whose dual is an all-parallel class of depth one.
\end{proof}

For dense matrices use the field formats and bit bounds of Appendix~\ref{app:dense-sh}. In $n$, Corollary~\ref{cor:shn} takes $t\le\lceil\log_2(n+2)\rceil$ for decision or $d\le\lceil\log_2(n+2)\rceil+1$ for optimization, with extensions to larger polylogarithmic bounds and to bounded raw width with a hard family. In $2^{d/q}$, Corollary~\ref{cor:shd} concerns value and tree construction for fixed $q\ge1$ under $n\le 2^{d/q}\log_2^2(n+2)$.

\section{Row sparsity and a polynomial divisor in the exponent}\label{sec:rowsparse}
\head{Row sparsity without connectivity}

Theorem~\ref{thm:fulltime} proves that bounding row support at~$3$ without higher connectivity leaves the SH leading coefficient equal to~$1$.
For fixed row cap $s\ge3$, we gain a divisor $(d+1)^{1+1/\log_2 s}$ in the inner exponent, using only an independence oracle. Sparsity bounds both the sizes of the relevant restrictions and the branching of entire prefixes of their trees. We first use $s$ explicitly for both bounds, then show how to obtain the same rates without knowing it.

\subsection{Sparse generators and the coarse connected size bound}
Let $M_0$ be a connected matroid on ground set $E_0$ admitting a representation over some field $\F$ with at most $s\ge 1$ nonzeros per row, and write $N_0=M_0^*$.
Represent $N_0$ by a basis of the orthogonal complement of the row space of $M_0$; then the linear dependence space $V$ of $N_0$ is generated by vectors supported on at most $s$ elements.

For any partition of $E_0$ into nonempty parts $X_1,\ldots,X_r$, define its excess
\[
 \Delta=\sum_{i=1}^r r_{N_0}(X_i)-r(N_0).
\]
Writing $V_i\subseteq V$ for the subspace of dependencies supported inside $X_i$, the sum $\bigoplus_{i=1}^r V_i$ is direct, and subtracting nullities gives $\dim\bigl(V/\bigoplus_{i=1}^r V_i\bigr)=\Delta$.
Choose $\Delta$ sparse generators forming a basis modulo $\bigoplus_i V_i$.
If $r\ge 2$, every part $X_i$ must meet the union of their supports (otherwise $V$ splits off $X_i$, contradicting connectedness of $N_0$), giving at most $1+s\Delta$ parts.

Applying this to the bipartition $(Y,E_0\setm Y)$, the chosen supports meet $Y$ in a set $B_Y$ of size at most $s\,\beta(Y)$, where $\beta(Y)=\lambda_{N_0}(Y,E_0\setm Y)=\lambda_{M_0}(Y,E_0\setm Y)$ (taking $B_{E_0}=\varnothing$).
For $J\subseteq Y$ disjoint from $B_Y$, projection of $V$ onto $J$ has the same image as projection of the dependencies internal to $Y$. The former image has dimension $|J|-r_{N_0}(J)+\lambda_{N_0}(J,E_0\setm J)$ by subtracting the nullity off $J$. Comparing with the analogous expression inside $Y$ gives
\begin{equation}\label{eq:shortrows}
 \lambda_{N_0}(J,E_0\setm J)=\lambda_{N_0\res Y}(J,Y\setm J)\qquad (J\subseteq Y\setm B_Y).
\end{equation}

\begin{lemma}[Coarse connected size bound]\label{lem:coarse-size}
If a connected matroid $M_0$ on $n$ elements admits a representation with at most $s\ge 1$ nonzeros per row, then $n\le (4s)^{\delta(M_0)}$.
\end{lemma}
\begin{proof}
The claim is immediate for $n\le1$. Otherwise write $d=\delta(M_0)$ and take an optimal hierarchy of binary splits~\eqref{eq:split} in $N_0=M_0^*$ down to singletons.
Label each split by the cumulative cost along its path, including its own cost (at most $d$).
Let $\Delta_j$ be the excess of the partition obtained after performing all splits labelled at most $j$ (so $\Delta_0=0$, and $\Delta_j$ equals the sum of all split costs paid so far by telescoping).
Each positive split of cost $u$ labelled $j$ acts on a distinct part present after all splits labelled at most $j-u$.
Since that partition has at most $1+s\Delta_{j-u}$ parts,
\[
 \Delta_j-\Delta_{j-1}\le \sum_{u=1}^j u(1+s\Delta_{j-u}).
\]
For every $s\ge 1$,
\[
 \frac{1}{4s}+s\sum_{u=1}^\infty\frac{u}{(4s)^u}=\frac{1}{4s}+\frac{1}{4(1-1/(4s))^2}\le \frac{1}{4}+\frac{4}{9}<1,
\]
so induction yields $1+s\Delta_j\le (4s)^j$ for all $j\ge 0$.
At $j=d$ every part is a singleton, giving $n\le 1+s\Delta_d\le (4s)^d$.
\end{proof}

\subsection{Class-set interaction and first-division forest replay}
We adapt the class formula, simultaneous replay and admission tests of~\cite[Lemmas~A.4, A.6 and Section~A.7]{WolffOracle} to unshortened groups.
Fix a case of Lemma~\ref{lem:free} on a connected subproblem $M=M_0/(E_0\setm X)$ at budget $h$ within a threshold-$t$ search, with $N=M^*=N_0\res X$, $R=(M\res S)^*$ and fixed sides $L_1,L_2$. Along the search $\beta(X),\eta_X\le t-h$ by~\eqref{eq:boundary-cost} and Lemma~\ref{lem:exchanges}, also on unsuccessful paths.
Fix an integer cutoff $0\le a<h$. Among groups with $s_j=1$ and $\dd(J_j)\le a$, designate some as \emph{small}. Eventually we take exactly those with $\beta(J_j)=1$ among them.
Assign all other groups individually. Work on one side $i\in\{1,2\}$, letting $C_{\mathrm{fix}}$ be $L_i$ together with the groups assigned individually to side~$i$. The \emph{available exterior} of a small group $J$ consists of $C_{\mathrm{fix}}$ and all other small groups.
For $U\subseteq J$, put $r=r_N$, $p_J(U)=r_{N/L_i}(U)$, and $\sigma_J(U)=r(U)-p_J(U)\in\{0,1\}$, calling $U$ \emph{active} if $\sigma_J(U)=1$ (note $\sigma_J(J)=1$).
Let $g(J)$ denote the parallel class of $S\cap J$ in $R$.

\begin{lemma}[Simultaneous class-set rank formula]\label{lem:roleformula}
There exists a function $\rho$ such that for every $Y\subseteq C_{\mathrm{fix}}$ and any subsets $X_J\subseteq J$ of the small groups,
\begin{equation}\label{eq:roleformula}
 r\left(Y\cup\bigcup_J X_J\right)=\sum_J p_J(X_J)+\rho\bigl(Y,\{g(J) : \sigma_J(X_J)=1\}\bigr),
\end{equation}
where the class argument is a set (ignoring multiplicities).
\end{lemma}
\begin{proof}
For any $W$ in the available exterior of $J$ and $U\subseteq J$, we claim $\lambda_N(U,W)=\sigma_J(U)\,b_J(W)$, where $b_J(W)=\lambda_N(J,W)\in\{0,1\}$.
Contracting the entire available exterior leaves $p_J$ by Lemma~\ref{lem:free}(ii), so $\lambda_N(U,W)\le \sigma_J(U)$.
When $\sigma_J(U)=1$, the gain of $J\setm U$ over $U$ equals $p_J(J)-p_J(U)$, unchanged by contracting the entire available exterior and hence unchanged by contracting $W$, which gives $\lambda_N(U,W)=b_J(W)$.

Subtracting private ranks, we may drop any inactive piece and replace any active piece by the full group $J$.
If two full groups $J,J'$ of the same class are present, then $\lambda_N(J,J')=1$ by~\eqref{eq:groupgain}, so removing either leaves the difference unchanged.
If only one is present, then $b_J(W)=b_{J'}(W)$ whenever $J,J'$ are both outside $W$ (expanding $\lambda_N(J,W\cup J')=\lambda_N(J',W\cup J)=1$).
Defining $\rho(Y,\mathcal{G})$ by taking one full representative per class in $\mathcal{G}$ and subtracting their private ranks gives~\eqref{eq:roleformula}.
\end{proof}

\step{Keeping groups whole above the cutoff}
At budget $f>a$ in a feasible hierarchy~\eqref{eq:split} we may isolate small groups or route them intact. Suppose a split of cost $k$ cuts a whole group $J$, and let $W$ be the other labels. If $W=\varnothing$, stop with $J$. If $b_J(W)=0$, separate $J$ for free. Otherwise the gain of $J$ over $W$ is $p_J(J)$, while the two child gains are at least the private ranks of the two pieces, summing to at least $p_J(J)+1$ by private connectedness. Hence $k\ge1$ and the induced split on $W$ costs at most $k-1$. Its parts fit $f-k$ by restriction, so $\dd(W)\le f-1$, also if $W$ lies in one child. Separate $J$ at cost one, using $\dd(J)\le a\le f-1$, and continue on $W$. Induction on the number of labels gives the assertion.

\step{The local records}
On first reaching budget $f\le a$, start with whole small groups. Within each group keep pieces on which the private rank $p_J$ adds. This property persists on subsets and under further refinement into private components. On a union of subsets of these pieces, $\sigma_J$ is the maximum of their indicators, by monotonicity and, if all vanish, subadditivity of $r$. Thus each active piece contributes its class to~\eqref{eq:roleformula}. An inactive piece with this additivity property is a direct summand and may be detached.

An \emph{entrance} is a whole group or an active part just created by a division, with budget $f\le a$. Split it into its private components, requiring the union of inactive ones to fit $f$ (that is, $\dd\le f$). Pair the active components bijectively with a \emph{forest}, an unordered multiset of rooted trees. A component $U$ admits its tree by one of the following rules.
\begin{enumerate}
\item A \emph{stop} records $0\le s'\le f$, requires $\dd(U)\le s'$ and has charge and weight $2^{s'}$.
\item A \emph{division} records integers $0\le g<f$, $u\ge1$ and an ordered pair of entries. An active entry is a nonempty forest at budget $g$. An empty entry records a nonempty inactive part with no child trees. Both entries may be empty. If $v$ entries are active, require $u+v-1\le f-g$. There must be an ordered bipartition $U=A\mathbin{\dot\cup}B$ into nonempty parts with the indicated activities and
\[
                 p_J(A)+p_J(B)-p_J(U)=u.
\]
An inactive part must fit $g$ and an active part must admit its specified forest at that entrance. The division has charge $u\max(1,v)2^g$. Add the weights of both child forests to obtain the tree weight.
\end{enumerate}
Forest weight is the sum of tree weights and must be at most $2^f$ at \emph{each} entrance of budget $f$. At the initial entrance there is one tree by Lemma~\ref{lem:free}(ii). The incoming $f$ is supplied separately. The record omits the route of an intact component before its event.

\begin{lemma}[Simultaneous first-division replay]\label{lem:events}
At any feasible node of budget $f\le a$ consisting of a subset of $C_{\mathrm{fix}}$ and whole unshortened small groups, each group admits a single tree (since $(N/L_i)\res J$ is connected) such that replacing the groups simultaneously by any distinct available small groups of the same respective classes admitting those trees on this side preserves feasibility at budget $f$.
\end{lemma}
\begin{proof}
Choose the hierarchy jointly for all groups. At each step first detach inactive private components and separate direct summands for free before any positive split. Each summand fits the current budget by restriction, so we may continue with a successful hierarchy there.
If an active private component $U$ meets a global component $C$ containing labels outside $U$, then $U\cap C$ is active. Otherwise it would split off $C$ by private additivity and~\eqref{eq:roleformula}. If $C$ cut $U$, the induced split of $U$ would have positive private cost and at least one active side, hence positive ordinary cost, impossible at a free separation. Thus $U$ stays intact. When $U$ meets no such $C$, separate $U$ as a whole and record a stop at the \emph{current} budget. This covers budget zero, where the restriction in $N$ is independent.

At a paid split of cost $k>0$ from budget $j$ to $g=j-k$, route intact components as in the hierarchy. For each component cut here record a division. Its ordinary cost on $U$ alone is $u+v-1\le k$ by the rank indicators and monotonicity of connectivity. Thus the test holds even for entrance budget $f>j$. In each child detach inactive parts and enter each active part with its forest.

Track the active components from any one entrance and all their active descendants. At any reached node of budget $j$ we bound the \emph{total} future charges of this collection by $2^j$, by induction up the hierarchy.
Tracked pieces share one class and have additive private ranks, so any nonempty subcollection has rank equal to its private rank sum plus~$1$; two distinct tracked pieces have connectivity~$1$, hence stay together at free separations and can stop only when solitary (charge $2^j$).
At a paid split of cost $k$ leaving $g=j-k$, let $b\in\{0,1,2\}$ count children retaining any tracked active piece (including intact pieces), and let $u_i,v_i$ be the data of tracked pieces cut here.
On the union of tracked pieces, the split cost is $\sum_i u_i+b-1\le k$, whence
\begin{equation}\label{eq:workbudget}
 b+\sum_i u_i\max(1,v_i)\le 2^k
\end{equation}
(at most $k+1$ for $b\le 1$ since $v_i\le b$, and at most $2+2(k-1)=2k$ for $b=2$).
Induction bounds future child charges by $b\,2^g$, and current charges are at most $(2^k-b)2^g$, giving total weight at most $2^j$ at every entrance.

For replay, fix local witnesses for every replacement, pairing components with occurrences of trees in their multisets. The original hierarchy gives the missing routes. Keep the fixed labels in place. At a free separation use a separate part for each whole stop, solved within its recorded budget. At a paid split divide the indicated components using their witnesses, respecting the two ordered entries, and send every intact component along its old route.

Subtract the parent rank from the sum of child ranks in~\eqref{eq:roleformula}. Each intact component contributes zero private difference, each division its recorded $u$. The correction depends only on the fixed labels and the set of active classes in each part and in the parent. All are unchanged, even for repeated classes. Thus a free separation is still a direct sum and a paid split retains its cost and two nonempty sides. Charge that split \emph{before} detaching any newly inactive parts, even when a division has two empty entries. They and any inactive private components at the next entrance separate freely and fit by the local tests. This proves simultaneous feasibility.
\end{proof}

\begin{lemma}[Truncated-rank tree admission from one table]\label{lem:admission}
On a connected input $M_0$ with basis $D_0$ at threshold $t$, build the radius-$(5t+10)$ exchange table of Lemma~\ref{lem:exchanges}.
In a search case as above, for any group $J$ of seed rank one, either side $i$ and cutoff $a<h$, the table suffices to test $\dd(J)\le a$, read $\beta(J)$, and decide admission from $J$ for all trees of weight at most $2^a$ and entrance budgets at most $a$, without further oracle queries.
\end{lemma}
\begin{proof}
Here $M=M_0/(E_0\setm X)$ has $\eta_X\le t-h$.
For a group of seed rank one $J$, the primal matroid $P=(N\res J)^*=M_0/(E_0\setm J)$ has $\eta_J=|D_0\cap J|-r_P(J)\le \eta_X+1$ (since $r_N(J)=t_j+1$, $J\setm D$ has $t_j$ dual-basis labels on $J\cap T$, and $|(D_0\cap X)\setm D|=\eta_X$).
Greedy extraction gives a basis $D_P\subseteq D_0\cap J$ of $P$, and testing $\dd(J)\le a$ via Proposition~\ref{prop:local} needs radius at most $\eta_J+a\le t$ at $D_0$.
Let $Y=L_i\cup J_{\{1,\ldots,b\}}$, a possible child, so $\beta(Y)\le t$ by~\eqref{eq:boundary-cost}. The cost inside $Y$ of separating $J$ is one by Lemma~\ref{lem:free} and~\eqref{eq:groupgain}. Thus
\[
 \beta(J)=\bigl(r_{M_0}(J)-|D_0\cap J|\bigr)+\bigl(r_{M_0}(E_0\setm J)-|D_0\setm J|\bigr)\le \beta(Y)+1\le t+1,
\]
and both nonnegative summands are read exactly at radius $t+1$.

Put $Y'=L_i\cup J$ (one side of a cost-$k$ split, so $\eta_{Y'}\le \eta_X+k$) and $F=\bigl((N/L_i)\res J\bigr)^*=\bigl(M_0/(E_0\setm Y')\bigr)\res J$.
Since $r_F(J)-r_P(J)=1$, extend $D_P$ by one label $e\in J$ to a basis $D_F=D_P\cup\{e\}$ of $F$ (at most one label outside $D_0$).
Any radius-$b$ exchange in $F$ (respectively $P$) requires at most $\eta_{Y'}+1+b$ (respectively $\eta_J+b$) exchanges from $D_0$.
Taking $b=4a+8$ gives $\eta_{Y'}+1+b\le (t-h)+k+4a+9\le 5t+4<5t+10$ and $\eta_J+b\le 4t+5<5t+10$; by duality complementation, this yields the radius-$(4a+8)$ exchange tables for both $p_J$ and $r\res J$ on $J$.

For $A\subseteq J$ write $\partial_r(A)=\lambda_r(A,J\setm A)$, and similarly $\partial_p$ for $p_J$. The basis excess of a subset is at most its boundary, since the basis elements in the complement are independent. Also $\partial_p\le\partial_r+1$ by the indicators. In either rank, passing to a child increases boundary by at most the local split cost, by~\eqref{eq:boundary-cost} in the dual description.

Tabulate the rules on subsets of $J$ by increasing budget, allowing all ordered bipartitions and matching the trees to active components. Use~\eqref{eq:split} on decreasing set size for all terminal depth tests. Discard any proposed step using a saturated lookup (excess truncated at $4a+8$). To find private components of a set, enumerate private zero cuts with unsaturated ranks and put two labels together if no such cut separates them.

Consider a genuine derivation from $J$. A refinement into all private components counts as one step on a path, since each can be cut off from the entire remainder at private cost zero. Any such cut raises $\partial_r$ by at most one, by the indicator formula. There are at most $a+1$ refinements. Divisions spend at most the successive budget drops $f-g$ in ordinary cost, and a terminal test uses at most the remaining budget. Thus $\partial_r\le2a+1$ and $\partial_p\le2a+2$ throughout. All required ranks, including those on both sides of every private zero cut at a refinement, are strictly within the radius.

Conversely follow an accepted derivation from $J$. Every unsaturated rank is exact. Up to any first incorrect private component computation the same path bounds apply. At that set every true private zero cut has both private boundaries at most $2a+2$ and both ordinary boundaries at most $2a+2$. None could have been missed, so the components are correct. This proves soundness from the root without assuming exact tests on arbitrary unreachable sets.
\end{proof}

\subsection{Prefix branching bound and the sparse-row algorithm}
Now consider a single unshortened small group $J$ whose private matroid $F=\bigl((N/L_i)\res J\bigr)^*$ is connected and admits a representation with at most $s\ge 3$ nonzeros per row.
In any tree of Lemma~\ref{lem:events} on $J$, write $d_i$ for the total number of child trees (across both child forests) at event $i$, and $u_i$ for its private split cost ($u_i=0$ at a stop).

\begin{lemma}[Prefix branching and bit bound]\label{lem:branch}
For every ancestor-closed set $I$ of events in a tree admitted by $J$,
\begin{equation}\label{eq:branch}
 \sum_{i\in I} d_i\le \sum_{i\in I}\bigl(1+(s-1)u_i\bigr).
\end{equation}
Moreover, a tree of the above syntax of weight at most $S$ satisfying~\eqref{eq:branch} on all ancestor-closed sets and the recursive weight constraints can be encoded in $O(S^\rho)$ bits, with an absolute constant independent of $s\ge3$ and with the entrance budget external, where
\[
 \rho=\frac{\log_2 s}{1+\log_2 s}.
\]
\end{lemma}
\begin{proof}
For any partition of $F^*$ into $r$ parts with excess $\Delta$, choose $\Delta$ sparse generators of the dependence space of $F^*$ modulo internal dependencies; joining all parts hit by each generator by a tree of at most $s-1$ edges produces a connected graph on the $r$ parts (else $F^*$ would be disconnected), so $r\le 1+(s-1)\Delta$.
Executing exactly the divisions in an ancestor-closed prefix $I$ (keeping all stopped and detached inactive parts, noting that breaking a child into private components adds zero excess) yields a partition of excess $\Delta=\sum_{i\in I}u_i$ with $1+\sum_{i\in I}(d_i-1)$ active pieces still to process (just the root for $I=\varnothing$). Their number is at most $r$, proving~\eqref{eq:branch}.

Put $B_i=1+(s-1)u_i$, and for each event $i$ define over its strict ancestors $j$:
\[
 \pi_i=\prod_{j\prec i} B_j^{-1},\qquad U_i=\prod_{j\prec i}(1+u_j).
\]
Let $W_i$ be the total weight of the subtree rooted at $i$.
We claim that every antichain $A$ of events satisfies
\[
 \sum_{i\in A}\pi_i\le 1\qquad\text{and}\qquad \sum_{i\in A}U_i W_i\le S.
\]
For the first bound the empty antichain and the root alone are immediate. Otherwise let $I$ be the set of strict ancestors of $A$.
Since $w_i=\pi_i/B_i$ is nonincreasing along root-to-leaf paths, decomposing $w_i$ as a positive linear combination of indicator functions of ancestor-closed superlevel sets and summing~\eqref{eq:branch} gives $\sum_{i\in I}d_i\pi_i/B_i\le \sum_{i\in I}\pi_i$.
The left side sums $\pi_c$ over all children $c$ of $I$; cancelling internal terms yields $\sum_{i\in A}\pi_i\le \pi_{\mathrm{root}}=1$.
For the second bound, at any division event $i$ the child weights sum to at most $v\,2^g$, while the event charge is $u_i\max(1,v)2^g$, so child weights sum to at most $W_i/(1+u_i)$; induction gives $\sum_{i\in A}U_i W_i\le S$.

Because $s\ge 3$, $u\mapsto (1+u)^{\log_2 s}$ is convex with equality to $1+(s-1)u$ at $u=0,1$, so $B_i\le (1+u_i)^{\log_2 s}$ for all integers $u_i\ge 0$.
Since $\rho/(1-\rho)=\log_2 s$, this gives $\pi_i^{1-\rho}U_i^\rho\ge 1$.
H\"older's inequality yields
\[
 \sum_{i\in A}W_i^\rho\le \left(\sum_{i\in A}\pi_i\right)^{1-\rho}\left(\sum_{i\in A}U_i W_i\right)^\rho\le S^\rho.
\]
Since each child has weight at most half its parent's, $A_j=\{i:2^j\le W_i<2^{j+1}\}$ is an antichain of size at most $(S/2^j)^\rho$.
Order the trees within each forest canonically, say lexicographically by their recursively defined codes. In preorder give a tag for stop or division. For a stop write $s'$. For a division write $g,u_i$ and \emph{both} child counts $d_{i1},d_{i2}$, followed by the codes of the first forest and then the second. A zero count means inactive. This decodes uniquely, including the boundary between forests, even for repeated trees. Each recorded integer is at most $W_i$ since charges are positive and $2^g$ is at most the division charge. For the binary expansion of each integer plus one, write its length in unary (ones terminated by a zero), then its digits. This costs $O(j+1)$ bits per event in $A_j$. No bound on the incoming budget in terms of $W_i$ is needed.
Summing over $j\ge 0$ gives $O\bigl(S^\rho\sum_{j\ge 0}(j+1)2^{-j\rho}\bigr)=O(S^\rho)$, with $\sum_{j\ge 0}(j+1)2^{-j\rho}=(1-2^{-\rho})^{-2}\le 8.35$ uniformly for all $s\ge 3$ (as $\rho\ge\frac{\log_2 3}{1+\log_2 3}$).
\end{proof}

\begin{example}[Failure of the pointwise bound]\label{ex:prefixes}
Take a binary circuit $x_1,\ldots,x_m$ ($m\ge 4$) and an independent vector $e$, and represent $N$ locally by the pairs $x_i,x_i+e$, the partial sums $z_j=x_1+\cdots+x_j$ ($2\le j\le m-2$), and the exterior label $e$.
The $m$ triangles $\{x_i,x_i+e,e\}$ and the $m-2$ triangles forming and closing the partial sums are independent (by shifted labels and successive partial sums) and span the $2m-2$-dimensional dependence space, giving primal row support~$3$.
In the private matroid $F^*=N/e$, the pairs become parallel and the $z_j$ triangulate the $m$-circuit.
First separate all $z_j$ (independent and inactive) at private cost $m-3$, leaving one connected active component. Divide the pairs as evenly as possible into two collections of whole pairs. This costs $u_2=1$ privately yet creates $d_2=m$ active private components, since each pair is independent before contraction and parallel afterwards.

Let $b=\lceil\log_2\lceil m/2\rceil\rceil$. At the second division use entrance $b+2$ and outgoing budget $b$, with a stop at zero per pair. Each forest weighs at most $2^b$, and the event with descendants weighs $2\cdot2^b+m\le2^{b+2}$. The first division fits entrance $b+2+m-3$ since $(m-3)+1\le 2^{m-3}$. These budgets are feasible even jointly. In either proper collection, recursively bisecting whole pairs costs one per level in $N$ and ends with independent pairs. Thus $d_2\le1+2u_2=3$ fails arbitrarily while~\eqref{eq:branch} holds.

To realize this group in Lemma~\ref{lem:free}, duplicate the exterior $e$, adding a two-term relation. Take $T$ to consist of the $x_i$ and $z_j$. It is a connected hyperplane in the dual representation $N$ so $S=E\setm T$ is a fundamental circuit in $M$ (take as primal basis the complement of a basis of $T$ extended by the first copy of $e$). In $N/T$ the seed is parallel. Use the two copies as $B_1,B_2$, first and last in the order. The shifted labels, precisely the requirements of $T$ on both sides, form one unmarked strongly connected component between them, giving the group of all nonexterior labels.
\end{example}

\begin{theorem}[Row sparsity without connectivity]\label{thm:boundedroles}
Fix a known integer $s\ge 3$.
On matroids admitting a representation with at most $s$ nonzeros per row, a deterministic independence-oracle algorithm computes $d=\delta(M)$ and an optimal depth-decomposition in time
\[
 2^{O_s\left(2^d/(d+1)^{1+1/\log_2 s}\right)}(n+1)^{O(1)}
\]
using $2^{O_s((d+1)^2)}(n+1)+O\bigl(2^d(n+1)\log_2(n+2)\bigr)$ independence queries, with no knowledge of the field or representation.
For a given threshold $t$, the analogous algorithm returns an optimum if $d\le t$ and a negative decision otherwise, with $t$ in place of $d$.
(The known bound $s$ is used in both optimization and threshold testing.)
\end{theorem}
\begin{proof}
At threshold $t\ge 1$ (handling $t=0$ in $n$ queries by checking for a nonloop), find a basis $D$ greedily in $n$ queries and recover the fundamental support $S_e$ of each $e\notin D$ by bisecting $D$: a single query tests whether $S_e\cap Z=\varnothing \iff (D\setm Z)\cup\{e\}$ is dependent~\cite{Nguyen2019,CLSSW2019,AR2026}.
Explore positive halves depth first, rejecting immediately if any support reaches $2^t$ elements (which certifies a circuit longer than $2^t$, forcing $\delta(M)>t$ by Lemma~\ref{lem:circuit}).
This finds all fundamental supports---and hence the connected components of $M$---in $O(2^t(n+1)\log_2(n+2))$ queries.
On each connected component $M_0$ of size $m$, reject immediately if $m>(4s)^t$ (sound by Lemma~\ref{lem:coarse-size}, since restriction preserves row support~$\le s$).
Otherwise build the radius-$(5t+10)$ exchange table of Lemma~\ref{lem:admission} in $(m+1)^{O(t+1)}=2^{O_s((t+1)^2)}$ queries per component (at most $2^{O_s((t+1)^2)}(n+1)$ total).

Run Proposition~\ref{prop:local} in each $M_0$, using Lemma~\ref{lem:free} in place of guessing the seed division. Keep the path candidate and all base cases. For $h<8$ use the original search, still with the same table.

\step{Choosing and computing the cutoff}
For $h\ge8$ take the largest integer $0\le a\le\min(h-1,\lfloor 2\log_2 h\rfloor)$ for which there are at most $2^{\lfloor h/8\rfloor}$ distinct single trees at entrance budget $a$ obeying the syntax, all recursive weight bounds and~\eqref{eq:branch} for every ancestor-closed set. This ignores admission by particular groups. A tree fitting a lower entrance budget also qualifies at $a$ if it meets the prefix condition. At $a=0$ only the stop at zero qualifies.

For each trial let $S'=2^a\le h^2$. Generate trees of weight \emph{at most} $S'$. There are at most $S'$ events. Encode a plane shape by balanced parentheses, and the positive charges $c_i$ in preorder by a composition of their sum. These use $O(S')$ bits. Record \emph{one side bit per child}, listing the children of the first entry before the second, at a cost of at most $S'-1$ bits. Given these bits and $c_i$, choose a stop (then $2^{s'}=c_i$) or a division with $0\le g\le\lfloor\log_2 c_i\rfloor$. The side bits determine $v$, hence $u_i=c_i/(\max(1,v)2^g)$, which must be a positive integer. A division with no children is allowed. This costs $O(c_i)$ bits per event. Decode, check all constraints (even enumerating all subsets of events), sort each multiset canonically and count distinct codes. Thus all trials together take $2^{O(h^2)}$ time for fixed $s$.

The sharper encoding of Lemma~\ref{lem:branch} gives log-count $O(2^{a\rho})$. Since $1/\rho=1+1/\log_2 s<2$, for large $h$ the power of two just below a sufficiently small constant times $h^{1/\rho}$ meets both cutoff limits and the count test. Hence $2^a=\Omega_s(h^{1/\rho})$.

\step{Individual assignments}
For a feasible split at cost $k$, each child's groups have seed rank at most $k$ and fit budget $h-k$. Applying Lemma~\ref{lem:rare}(ii)--(iii) to each side, discard the case if the number of groups with $s_j\ge2$ plus the number of rank-one seed classes exceeds $4k\,2^{(h-k)/2}$, or if more than $4k\,2^{h-k-a}$ rank-one groups have $\dd(J_j)>a$ (or any do when $h-k\le a$). These tests use Lemma~\ref{lem:admission}.
Assign the higher-rank and deep groups individually. Do the same for rank-one groups $J$ with $\dd(J)\le a$ but $\beta(J)>1$. At most $st$ groups have this last property by~\eqref{eq:shortrows} on $Y=L_1\cup J_{\{1,\ldots,b\}}$, since $\beta(Y)\le t$ and separating each such $J$ inside $Y$ costs one. The remaining groups have $\beta(J)=1$ by monotonicity and are the small groups.

For every surviving small group $J$ ($\beta(J)=1$, $s_j=1$, $\dd(J)\le a$) and either side $i$, put $Y'=L_i\cup J$ and $F=\bigl((N/L_i)\res J\bigr)^*=\bigl(M_0/(E_0\setm Y')\bigr)\res J$.
The contraction rank loss on $J$ satisfies
\begin{align*}
 r_{M_0}(J)-r_F(J)
 &=r_{N_0}(E_0\setm J)-r_{N_0}(E_0)-r_{N_0}(Y'\setm J)+r_{N_0}(Y')\\
 &=\beta(J)-\lambda_{N_0\res Y'}(J,Y'\setm J)=1-1=0,
\end{align*}
so all subset ranks agree and $F=M_0\res J$.
Thus $F$ inherits row support at most $s$ without invoking contraction stability; moreover $F$ is connected (by Lemma~\ref{lem:free}(ii)) and $\delta(F)\le \dd(J)+1\le a+1$ (prepending one root edge to an optimal tree for $P=(N\res J)^*$ certifies $\delta(F)\le \dd(J)+1$ since $r_F(J)=r_P(J)+1$ and $r_F(U)\le r_P(U)+1$ for all $U\subseteq J$), so Lemma~\ref{lem:coarse-size} bounds $|J|\le (4s)^{a+1}=h^{O_s(1)}$, and Lemma~\ref{lem:branch} applies to $J$ without any shortening.

\step{One matching per vector of counts}
For each small group and each side tabulate admission for the candidate trees at each $0\le f\le a$ by Lemma~\ref{lem:admission}. Include all their constituent subtrees in the calculation, even if a subtree in isolation fails~\eqref{eq:branch}. On $K=|J|=h^{O_s(1)}$ labels this takes $2^{h^{O_s(1)}}(m+1)^{O(t+1)}$ time by subset and bipartition enumeration, with polynomial-time matching for each forest.
Guess counts by class, side, entrance budget and tree, plus one unrestricted count per class and side for groups isolated above $a$. Make that many slots of each kind, totalling the number of small groups. Join a group to every slot of its class for which it passes the specified side and admission test (no test for unrestricted slots). Find one perfect matching by augmenting paths if possible. Use just that matching to form the split and solve both actual children recursively, retaining the best successful tree.

For completeness, take an optimal split, pass to its representative completion preserving residual depth by~\eqref{eq:res}, and use \emph{optimal} child budgets, possibly smaller than $h-k$. Normalize the hierarchies above $a$. Each group isolated there can be replaced by any small group of its class, since even a cost-one isolation leaves at least $a$. At every first entrance with $f\le a$, extract trees jointly by Lemma~\ref{lem:events}. Their full prefixes obey Lemma~\ref{lem:branch}. These choices yield a guessed vector with a perfect matching. For any matching of that vector assign equal slots bijectively to their original occurrences. At higher nodes intact groups contribute no private split cost and the active class sets are unchanged. At each low entrance replay applies simultaneously, so neither optimal child budget increases. Testing the actual children gives soundness.

For running time, the count vector has $O(2^{h/2}(a+1)2^{h/8})$ entries bounded by $2^h$ (since every group meets $S$, $b\le |S|\le 2k\,2^{h-k}\le 2^h$), costing $O((a+1)(h+1)2^{5h/8})$ bits; individual assignments of higher-rank groups, deep rank-$1$ groups, and at most $st$ exceptions with $\beta(J)>1$ cost $O(2^{h/2}+2^{h-a}+st)=O_s(2^h/(h+1)^{1/\rho})+O(st)$ bits.
At every search node, the local tabulation work is bounded by $2^{h^{O_s(1)}}(m+1)^{O(t+1)}\le 2^{t^{O_s(1)}}$, multiplying the total number of search nodes once; its exponent $t^{O_s(1)}$ is $o_s(2^t/(t+1)^{1/\rho})$ and is absorbed into the overall bound.
Along a path the other choices (seeds, bases, split costs, component and child indices) take $O((t+1)\log_2(m+1))$ bits, since the costs sum to at most $t$ and we cap thresholds at rank. Since $\sum_{h\le t} 2^h/(h+1)^{1/\rho}=O_s(2^t/(t+1)^{1/\rho})$ and exceptions add $O(st^2)$ bits along a path, each component runs in $2^{O_s(2^t/(t+1)^{1/\rho})}(m+1)^{O(1)}$ time.
Combining component trees by identifying roots solves threshold $t$ (returning a negative decision on failure, since contraction during excluded-minor extraction need not preserve row support).
Trying $t=0,1,\ldots,d$ proves the optimization bound (summing query terms geometrically).
\end{proof}

\begin{remark}[Support at most~$2$ and rank queries]\label{rem:rankqueries}
When $s\le 2$, let $L$ be the loops of $N=M^*$. Project the dependence generators onto $E\setm L$. They still span all dependencies there, and each nonzero projection must join two parallel nonloops. Thus $N\setm L$ is a direct sum of parallel classes, including singletons. Dually $M$ is a direct sum of coloops, loops and circuits. Find its components by fundamental exchanges in polynomial time and apply Lemma~\ref{lem:circuit} on the circuits.
Rank queries simulate all the independence tests. The term with $\log_2(n+2)$ comes from learning the fundamental graph. To omit it while retaining the stated depth dependence one needs quantitative control also on a failed trial. Compare~\cite[Theorem~9.1 and its proof]{WolffOracle}, which gives an $O(2^{3d}n)$ rank-query learner and enforces a budget at threshold $t$. Its Proposition~9.2 by itself assumes an induced-edge bound. We use only bisection here.
\end{remark}

\begin{corollary}[No supplied row cap]\label{cor:unknowncap}
One deterministic independence-oracle algorithm, given neither a row cap nor a representation, solves both tasks of Theorem~\ref{thm:boundedroles} on all matroids. For each fixed integer $s\ge3$ its time and query bounds on inputs admitting row cap $s$ are those of that theorem. It runs in polynomial time for row cap at most two.
\end{corollary}
\begin{proof}
Use the same threshold iteration, test at zero and fundamental-support bisections, including rejection upon finding $2^t$ neighbours. Replace the two uses of $s$ as follows.

\step{Grow a component until the first failure}
Handle singletons directly and connected components of nullity one as circuits by Lemma~\ref{lem:circuit}. This suffices for row cap at most two by Remark~\ref{rem:rankqueries}. In any remaining component the fundamental circuits cover the labels and their intersection graph is connected. Indeed an uncovered basis label would be isolated, and disjoint families with disjoint unions would separate the fundamental graph.
Order the circuits so each after the first meets the preceding union. Each successive union $U$ gives a connected restriction $M_0$ of size $m=|U|$ with basis $D\cap U$, since the fundamental supports are included. Test it at threshold $t$ (capped at its rank) with a fresh exchange table as in Theorem~\ref{thm:boundedroles}, using the local change below. On failure reject the \emph{entire} threshold by restriction monotonicity. On success keep only the final optimum per component.

There are at most $n$ tests, one per nonbasis label. For any true row cap $s$, each restriction inherits it. The first union has size at most $2^t$, and each later one, \emph{even the first failure}, has size $m\le(4s)^t+2^t$ by Lemma~\ref{lem:coarse-size} on the preceding success. Thus the tables together cost $2^{O_s((t+1)^2)}(n+1)$ queries in addition to the original bisections.

\step{Count only trees actually admitted}
For $h<8$ keep the original search. At $h\ge8$ in each case of Lemma~\ref{lem:free}, try every integer $0\le a\le\min(h-1,\lfloor2\log_2 h\rfloor)$. Generate the syntax at budget $a$ with all recursive weight bounds, \emph{omitting}~\eqref{eq:branch}. This takes $2^{O(h^2)}$ time by the side-bit encoding above. The list contains every constituent subtree since increasing the incoming budget to $a$ preserves syntactic validity.

First read $\beta(J)$ and test $\dd(J)\le a$ for \emph{all} seed-rank-one groups, including those with $\beta(J)>1$. By Lemma~\ref{lem:admission} and Proposition~\ref{prop:local} this takes $2^{O(2^a)}(m+1)^{O(t+1)}$ time per group before any subset enumeration on $J$ (lookups use the outer table). For those passing with $\beta(J)=1$, tabulate admission from the whole group on both sides and at every $0\le f\le a$. Already on this trial, irrespective of parent feasibility, the rank loss $1-1=0$ above gives $F=M_0\res J$ on either side. Hence $F$ is connected of depth at most $a+1$, so $|J|\le(4s)^{a+1}=h^{O_s(1)}$. Even rejected trials therefore take in total $2^{h^{O_s(1)}}(m+1)^{O(t+1)}$ time per case with no further queries.

Let $\mathcal U_a$ be the union of the single trees admitted at whole groups, ignoring group, class, side of the split and incoming budget, retaining the ordered pair of unordered forests at each division. Take the largest trial with $|\mathcal U_a|\le2^{\lfloor h/8\rfloor}$. Zero qualifies since only a stop at zero is possible. For a true cap $s\ge3$, Lemma~\ref{lem:branch} gives a \emph{common} encoding of the whole union, so $\log_2(1+|\mathcal U_a|)=O(2^{a\rho})$ with no factor for the number of groups. As before this ensures $2^a=\Omega_s(h^{1/\rho})$ for the chosen trial.

Use the chosen tables for the same pretests, individual assignments and matching. The bound $st$ on exceptions is used only in the analysis. Every tree extracted for a whole group at first entrance belongs to the union. A subtree may violate~\eqref{eq:branch} in isolation, but it remains available in the tables and needs no separate slot. Thus simultaneous replay and solving the actual children still recover an optimum. Correctness is independent of representability. The path estimates of Theorem~\ref{thm:boundedroles} apply unchanged, and the extra factor of at most $n$ searches fits the polynomial time factor.
\end{proof}

This argument does not remove the supplied $s$ in the threshold bound of Theorem~\ref{thm:rowtime} or the second threshold bound of Theorem~\ref{thm:dualrows}. For instance, the cycle matroid of $K_4$ is $3$-connected and self-dual with row cap three by incidence. Restricting to a fundamental four-cycle loses $3$-connectivity and makes the dual a parallel class of size four, requiring row cap four.

\section{Higher connectivity and row sparsity: coefficient \texorpdfstring{$1/q$}{1/q} upper bounds}\label{sec:conn-ub}
\head{Connectivity and row sparsity upper bounds}

A row cap of three without higher connectivity, or higher connectivity without a row cap, allows SH coefficient one (Theorem~\ref{thm:fulltime} and Section~\ref{sec:lifts}). With both hypotheses the \emph{size} bound has base $C_qs$ and exponent $d/q$. The leading term in the \emph{running-time exponent} for fixed $q,s$ is of order $2^{d/q}$.

\begin{proposition}[Uniform size bound]\label{prop:sizeq}
Fix an integer $q\ge 2$.
Suppose $M_0$ is a $(q+1)$-connected matroid on $n\ge 2q$ elements admitting a representation over some field with at most $s$ nonzeros per row.
Then $s\ge q+1$ and
\[
 n\le C_q(C_q s)^{d/q},\qquad C_q=128q^4,
\]
where $d=\delta(M_0)$.
In particular, $\log_2(n+1)=O\bigl((1+d/q)\log_2(s+1)\bigr)$ uniformly in $q\ge 2$.
\end{proposition}
\begin{proof}
Because $M_0$ is $(q+1)$-connected on $n\ge 2q$ elements, every set of size at most $q$ is independent in both $M_0$ and $N_0=M_0^*$.
Hence $r(M_0)\ge q\ge 2$, and every nonzero representing row of $M_0$ is a dependence in the compatible dual representation of $N_0$, forcing $s\ge q+1\ge 3$.
Since $C_q=128q^4<128s^4$, the uniform logarithmic bound follows immediately from the displayed inequality.

For any collection of $m$ nonempty disjoint subsets $Y_1,\ldots,Y_m\subseteq E_0$, form the partition into $Y_1,\ldots,Y_m$ together with $E_0\setm\bigcup_{i=1}^m Y_i$ (if nonempty), let $\Delta=\sum r_{N_0}(\text{part})-r(N_0)$ be its excess, and mark the at most $s\Delta$ elements in the supports of $\Delta$ sparse generators of the dependence space of $N_0$ modulo internal dependencies.
As in~\eqref{eq:shortrows}, every subset $J\subseteq Y_i$ avoiding the marks satisfies $\lambda_{N_0}(J,E_0\setm J)=\lambda_{N_0\res Y_i}(J,Y_i\setm J)$.
Assuming $\dd(Y_i)\le h$ for all $i=1,\ldots,m$, we prove by induction on $h$ that
\begin{equation}\label{eq:sizeq}
 \sum_{i=1}^m |Y_i|\le C_q(m+s\Delta)(C_q s)^{h/q}.
\end{equation}
The case $m=0$ is vacuous; assume $m\ge 1$.

\step{The first $q$ units of cost}
In each $Y_\ell$, follow a feasible dual split hierarchy~\eqref{eq:split}, separating all components at cost~$0$ in a single step whenever possible. Stop each path at a singleton or immediately after the first positive split bringing its cumulative cost to at least $q$.
At a node $X\subseteq Y_\ell$ reached at cumulative cost $i<q$, the boundary of $X$ within $Y_\ell$ has connectivity at most $i$ by~\eqref{eq:boundary-cost} in the dual. The same holds for any union of components of $N_0\res X$ by taking a zero-cost split.

For each fixed $0\le i<q$, consider the parents $U$ of positive splits reached at cost $i$ \emph{before} paying for that split, across all $m$ hierarchies.
These parents are pairwise disjoint, connected in $N_0\res U$, and have $|U|\ge 2$.
If $U$ avoids the marks, then $\lambda_{N_0}(U,E_0\setm U)\le i<q$; since $|U|<q$ is impossible (sets of size $\le q$ are independent in $N_0$, hence disconnected for $|U|\ge 2$), we must have $|E_0\setm U|<q$.
Since $n\ge 2q$, at most one unmarked parent can occur at level $i$.
Summing over $0\le i<q$ yields at most $q(1+s\Delta)$ positive splits before stopping.

There are therefore at most $m+2q(1+s\Delta)\le (2q+1)(m+s\Delta)$ initial sets or children of positive splits.
At each such set reached below cost $q$ (including a singleton itself) there are fewer than $q$ unmarked singleton components. Otherwise $q$ of them form a set of size $q$ with complement of size at least $q$ and global connectivity $\le i<q$. Marked singleton stops contribute at most $s\Delta$ overall. Stops at cost at least $q$ are children of positive splits, at most $2q(1+s\Delta)$.
Since $(q-1)(2q+1)+1+2q\le8q^2$, both the number of positive splits and the total number of stops are at most $K_q(m+s\Delta)$, where $K_q=8q^2$.

\step{Restarting the induction}
Count singleton stops of cost below $q$ directly (at most $K_q(m+s\Delta)$).
For each $j$ with $q\le j\le h$, collect all stops of cumulative cost exactly $j$ (say $m_j$ of them) and group all remaining labels into one remainder part, giving excess $\Delta_j$.
Refining the initial partition only along the paths to those stops uses at most $K_q(m+s\Delta)$ positive splits, each of cost at most $j$, and free component separations. Merging the remaining parts cannot raise excess. Hence
\[
 m_j\le K_q(m+s\Delta),\qquad \Delta_j\le \Delta+j K_q(m+s\Delta),
\]
which implies $m_j+s\Delta_j\le (K_q+1+sjK_q)(m+s\Delta)$ (using $s\Delta\le m+s\Delta$).
Applying the induction hypothesis at height $h-j$ to each $j\in[q,h]$ and dividing the total by~\eqref{eq:sizeq}, it suffices to verify
\[
 \frac{K_q}{C_q}+\sum_{j=q}^\infty\frac{K_q+1+sjK_q}{(C_q s)^{j/q}}\le 1.
\]
Using $K_q+1\le 2sK_q$ and $s^{1-j/q}\le 1$ for $j\ge q$, and grouping $j\in[\ell q,(\ell+1)q)$ (each block having $q$ terms with $j+2\le (\ell+2)q$ and $C_q^{j/q}\ge C_q^\ell$), the sum is at most
\[
 K_q q^2\sum_{\ell=1}^\infty\frac{\ell+2}{C_q^\ell}\le \frac{8K_q q^2}{C_q},
\]
since $x=1/C_q\le 2^{-11}$ gives $\sum_{\ell\ge 1}(\ell+2)x^\ell=x(3-2x)/(1-x)^2\le 8x$.
Thus the left-hand side is at most $\frac{1}{16q^2}+\frac{1}{2}\le \frac{33}{64}<1$.
This closes the induction (including $h<q$, where the sum is empty).
Initializing with $m=1$, $Y_1=E_0$, and $\Delta=0$ gives $n\le C_q(C_q s)^{d/q}$.
\end{proof}

\begin{theorem}[Connectivity and row sparsity upper bound]\label{thm:rowtime}
Fix an integer $q\ge 2$.
Suppose $M_0$ is a $(q+1)$-connected matroid on $n\ge 2q$ elements admitting a representation over some field with at most $s$ nonzeros per row.
A deterministic independence-oracle algorithm computes $d=\delta(M_0)$ and an optimal depth-decomposition in time
\[
 2^{O\left(q\,2^{d/q}+s(d+1)\log_2(d+2)\right)}(n+1)^{O(1)}
\]
using $2^{O\left((d+1)(1+d/q)\log_2(s+1)\right)}$ independence queries.
Optimization uses only the promised $q$ and needs neither $s$, the field, nor a representation.
If a bound $s$ is also supplied, the analogous threshold algorithm stops at threshold $t$ (with $t$ in place of $d$) and returns an optimum or a negative decision.
\end{theorem}
\begin{proof}
Write $N_0=M_0^*$.
At threshold $t$, if $s$ is supplied, reject immediately whenever $n>C_q(C_q s)^{t/q}$ (sound by Proposition~\ref{prop:sizeq}, testable by taking $q$th powers).
Build the radius-$t$ exchange table of Lemma~\ref{lem:exchanges} at a basis $D_0$ of $M_0$ in $(n+1)^{O(t+1)}$ queries, and run the local search of Proposition~\ref{prop:local} using the four-basis branching of Lemma~\ref{lem:free} (whose rank lookups are all answered exactly by the radius-$t$ table).

At a recursive subproblem $N=N_0\res X$ at budget $h$ with $\beta(X)\le t-h$ (holding along every search path, including unsuccessful ones, by~\eqref{eq:boundary-cost}) and a case of Lemma~\ref{lem:free} at cost $1\le k<h$, put $Y=L_1\cup J_{\{1,\ldots,b\}}$.
Since $Y$ is one side of a cost-$k$ split, $\beta(Y)\le t-h+k\le t$.
In the sparse representation, $|B_Y|\le st$, so at most $st$ groups meet $B_Y$.
For any group $J_j$ avoiding $B_Y$, Lemma~\ref{lem:free}(ii) and~\eqref{eq:groupgain} give $\lambda_{N_0\res Y}(J_j,Y\setm J_j)=(s_j+t_j)-t_j=s_j$, hence $\lambda_{N_0}(J_j,E_0\setm J_j)=s_j$ by~\eqref{eq:shortrows}.
At most one group has $|E_0\setm J_j|<q$ since $n\ge 2q$.
For any other group avoiding $B_Y$ with $s_j<q$, $(q+1)$-connectivity forces $|J_j|=s_j$, hence $t_j=0$; connectedness of $(N/L_1)\res J_j$ of rank~$0$ then forces $|J_j|=1$.

Accordingly, set aside all nonsingleton groups with $s_j<q$ (testing only $s_j$ and $|J_j|$, using neither $s$ nor $B_Y$).
By the argument above, at most $1+st$ groups are set aside, regardless of feasibility.
Every subcollection $I'$ of the remaining groups with $s(I')<q$ consists exclusively of singletons ($t_j=0$), so $r_{N_0}(J_{I'})=s(I')<q$ by~\eqref{eq:groupgain}; because every $q$-subset of $N_0$ is independent, $|I'|=|J_{I'}|=s(I')$.
Therefore, in any feasible assignment, Lemma~\ref{lem:rare}(i) with $p=q$ applies separately to the remaining groups on each side (at height $h-k$ and seed rank at most $k$), bounding the total number of remaining groups by $2k\,A_q(h-k)$.
Discard the case if more than $2k\,A_q(h-k)$ remaining groups exist; otherwise enumerate all assignments of all groups (both remaining and set aside).

\step{Charging set-aside groups once along a path}
To avoid an $O(s(t+1)^2)$ exponent, fix once and for all a basis $\mathcal{G}$ of at most $n$ sparse generators of the dependence space of $N_0$ (used only in the analysis).
Follow any path of the search tree, recording which child is followed at each split, and also assigning an arbitrary followed child at a last attempted assignment even if it fails before recursing.
Along the path there are at most $t$ positive splits and at most $t+1$ component steps; the parts left behind together with the final part partition $E_0$ with total excess $\Delta\le t$ (summing the split costs by telescoping).
Choose $\Delta$ generators from $\mathcal{G}$ independent modulo dependencies internal to this final partition, marking their at most $st$ elements.
Every actual side $Y'$ along the path is a union of final parts. The projection argument for~\eqref{eq:shortrows} therefore works inside $Y'$ with these same marks. If $J_j$ was assigned to $Y'$, its local connectivity to $Y'\setm J_j$ is again $s_j$, now using Lemma~\ref{lem:free}(ii) for the actual side and the groups assigned there. Thus every set-aside group meets a mark, except possibly the unique group at its split with complement smaller than $q$.

Encode the path by its usual guesses, stopping point and followed-child indices ($(n+1)^{O(t+1)}$ choices), the indices of the $\Delta\le t$ generators in $\mathcal G$ ($(n+1)^{O(t)}$ choices), and for each of the at most $st$ marked labels its first departure step from the followed part, or a symbol for never leaving ($2^{O(st\log_2(t+2))}$ choices). Include one bit per split for the possible short-complement exception, and assignment bits for the remaining groups.
Replaying the path reconstructs the groups in canonical order before their bits are read. A mark present now leaves at this step exactly when its group goes to the other child. Thus this encoding is injective, even for the final attempted assignment. Only the count uses $\mathcal G$ and the marks.
The remaining groups cost at most $2k\,A_q(h-k)\le 4k\,2^{(h-k)/q}$ bits per split, telescoping via
\[
 k\,2^{(h-k)/q}\le \frac{q}{\ln 2}\bigl(2^{h/q}-2^{(h-k)/q}\bigr)
\]
(since $\mathrm{e}^z-1\ge z$ for $z=k\ln 2/q>0$).

\step{Total time and queries}
The oracle queries are for the basis and table only. Table work, guesses and polynomial factors contribute $(n+1)^{O(t+1)}$ to time. After the supplied-$s$ size test this factor, and hence also the query count, is bounded by $2^{O((t+1)(1+t/q)\log_2(s+1))}$.
Setting $x=t/q$, we have $(t+1)\log_2(s+1)\le s(t+1)\log_2(t+2)$, $x\log_2(s+1)=O(x^2+s)$, and $(t+1)x^2=(qx+1)x^2=O(q\,2^x)$, so the logarithm of the query factor is absorbed into $O\bigl(q\,2^{t/q}+s(t+1)\log_2(t+2)\bigr)$.
This proves the threshold bound (returning a negative decision on failure).
For optimization, run successive thresholds $t=0,1,\ldots,d$ without the initial size test. Bound $n$ by Proposition~\ref{prop:sizeq} at the true $d$ even on failed trials. The same estimates with $d$ in place of $t$ absorb all $d+1$ trials and require only $q$.
\end{proof}

\section{Higher-connectivity lifts: matching \texorpdfstring{$1/q$}{1/q} versus column-only coefficient one}\label{sec:lifts}
\head{Higher-connectivity lifts}

We now prove matching lower bounds for Theorem~\ref{thm:rowtime} over every field, and separate the roles of row and column sparsity at arbitrary fixed connectivity.
First, adding a single dense row lifts Theorem~\ref{thm:fulltime} to $3$-connectivity with column support at most~$3$ while keeping SH leading coefficient~$1$.
Next, a $0$--$1$ template valid over all fields gives signed lifts at every fixed $(q+1)$-connectivity, with SH coefficient $1/q$ under the stated row and column bounds and coefficient one with only the column bound.
Finally, increasing the girth of the source graphs lets us dispense with private rows and use interpolation over sufficiently large fields.

\subsection{Three-connectivity with bounded column support alone}

\begin{proposition}[Optimal first contraction]\label{prop:triangle}
Let $z$ be a nonloop of a matroid $P$ such that for every set $A\subseteq E(P)$ not spanning $z$, the complement $E(P)\setm A$ spans $P$.
Then $\delta(P)=1+\delta(P/z)$.
Moreover, from any depth-decomposition of $P$ of height $h$, one can construct a depth-decomposition of $P/z$ of height at most $h-1$ in polynomial time with rank access.
\end{proposition}
\begin{proof}
The inequality $\delta(P)\le 1+\delta(P/z)$ is~\eqref{eq:step}.
For the reverse and tree conversion, induct on $|E(P)|$; the base case $E(P)=\{z\}$ is immediate ($r(P)=1\implies h\ge 1$).
For $|E(P)|\ge 2$, split the height-$h$ tree of $P$ by Lemma~\ref{lem:binary} into nonempty $A,B$ ($z\in B$) at cost $k=\lambda_P(A,B)$, giving trees $T_A,T_B$ for $P/B,P/A$ of height at most $h-k$.
Put $Q=(P/z)\oplus U_{0,1}(\{z\})$ (retaining $z$ as a loop on side~$B$), so $\lambda_Q(A,B)=k+\bigl(r_P(A\cup\{z\})-r_P(A)\bigr)-1$.

If $A$ spans $z$, then $\lambda_Q(A,B)=k-1\ge 0$, $Q/B=P/B$, and $Q/A=P/A$ (since $z$ is already a loop in $P/A$); reassembling gives height at most $h-1$, and erasing loop $z$ yields $P/z$.
Otherwise $A$ does not span $z$, so $B$ spans $P$ by hypothesis, giving $k=r_P(A)$, $\lambda_Q(A,B)=k$, and $r(Q/B)=0$.
In $P/A$, $z$ remains a nonloop (forcing $h-k\ge 1$) and retains the hypothesis (if $X\subseteq B$ fails to span $z$ in $P/A$, then $A\cup X$ fails to span $z$ in $P$, so $B\setm X$ spans $P$ and hence $P/A$).
Applying induction to $T_B$ yields a tree for $(P/A)/z$ of height at most $h-k-1$; restoring $z$ as a loop at the root, reassembling with $k$ common edges, and erasing $z$ gives height at most $h-1$ in at most one recursive call per step.
\end{proof}

The test on disjoint pairs below specializes the intersection criterion for separations~\cite[Proposition~13.4.7]{Oxley2011}. Cunningham and Edmonds~\cite[p.~758]{CE1980} trace this method to Cunningham's thesis and distinguish the recursive $3$-connectivity test of Bixby and Cunningham. For NP membership without image recognition we give a self-contained proof via matroid partition~\cite[Theorem~1c]{EF1965}.

\begin{lemma}[Polynomial certificate for $3$-connectivity]\label{lem:conn-cert}
A matroid $M$ on $|E|\ge 4$ elements is $3$-connected if and only if it is simple, has no coloops, and for every pair of disjoint $2$-element sets $P,Q\subseteq E$ (putting $R=E\setm(P\cup Q)$ and $k=r(M)-2$), the matroids $M_1=(M/P)\res R$ and $M_2=(M/Q)\res R$ possess a common independent $k$-set.
\end{lemma}
\begin{proof}
Simplicity and coloop-freeness are equivalent to $\lambda_M(A,E\setm A)\ge 1$ on singletons and $r(P)=r(Q)=2$ on pairs.
For disjoint pairs $P,Q$ and $Z\subseteq R$, $\lambda_M(P\cup Z,\,Q\cup(R\setm Z))=r_1(Z)+r_2(R\setm Z)-k+2\ge 2$ iff $r_1(Z)+r_2(R\setm Z)\ge k$.
If a common independent $k$-set $I\subseteq R$ exists, splitting $I$ across $(Z,R\setm Z)$ gives $r_1(Z)+r_2(R\setm Z)\ge |I|=k$.

Conversely, suppose $r_1(Z)+r_2(R\setm Z)\ge k$ for all $Z\subseteq R$.
Testing $Z=\varnothing,R$ forces $r_1(R)=r_2(R)=k$, so $r_2^*(Z)=|Z|+r_2(R\setm Z)-k$ rewrites the condition as $r_1(Z)+r_2^*(Z)\ge |Z|$ for all $Z\subseteq R$.
It suffices to partition $R$ into $I_1\mathbin{\dot\cup}I_2$ independent in $M_1$ and $M_2^*$, respectively (since $|I_1|\le k$ and $|I_2|\le |R|-k$ then force $|I_1|=k$ and $I_1$ a common basis of $M_1,M_2$).
We prove by induction on $|S|$ that any two matroids $N_1,N_2$ on $S$ satisfying $r_{N_1}(Z)+r_{N_2}(Z)\ge |Z|$ for all $Z\subseteq S$ admit a partition $S=I_1\mathbin{\dot\cup}I_2$ with $I_j$ independent in $N_j$ (base $S=\varnothing$ trivial).
If some nonempty proper $T\subsetneq S$ is tight ($r_{N_1}(T)+r_{N_2}(T)=|T|$), partition $T=A_1\mathbin{\dot\cup}A_2$ by induction (each $A_j$ is then a basis of $N_j\res T$) and partition $S\setm T=B_1\mathbin{\dot\cup}B_2$ in $(N_1/T,N_2/T)$ (which preserves the inequality by subtracting the tight equality); then $A_j\cup B_j$ is independent in $N_j$.
Otherwise every nonempty proper subset has slack at least~$1$: pick $e\in S$ nonloop in some $N_j$ (say $N_1$), contract $e$ in $N_1$ and delete $e$ in $N_2$; every nonempty $W\subseteq S\setm\{e\}$ is proper in $S$ and keeps $r_{N_1/e}(W)+r_{N_2\setm e}(W)\ge r_{N_1}(W)+r_{N_2}(W)-1\ge |W|$, closing the induction.
\end{proof}

\begin{corollary}[Three-connectivity and column support~$3$ keep coefficient~$1$]\label{cor:triangle}
Over every fixed field, threshold decision for contraction$^*$-depth is NP-complete on $3$-connected column matroids of signed $\{0,1,-1\}$ matrices with at most $3$ nonzeros per column and a supplied branch-decomposition of raw cut connectivity at most~$3$.
The SH leading coefficient is one. The reduction from Theorem~\ref{thm:fulltime} with cycle length $2^t$ has optima $t+1,t+2$.
\end{corollary}
\begin{proof}
Given a representation $(a_e : e\in E)$ of a simple connected matroid $M$ on $|E|\ge 2$ elements, adjoin one new coordinate and form the $2n+1$ columns
\[
 z=(0,1),\qquad e_0=(a_e,0),\qquad e_1=(a_e,1)\qquad (e\in E),
\]
defining $\widehat M$.
Any set $A$ not spanning $z$ misses at least one element of each pair $\{e_0,e_1\}$ (as $e_1-e_0=z$), so $E(\widehat M)\setm A$ contains $z$ and at least one copy of every $a_e$, spanning $\widehat M$.
Contracting $z$ duplicates every column of $M$ in parallel (leaving depth unchanged), so Proposition~\ref{prop:triangle} gives $\delta(\widehat M)=\delta(M)+1$ over every field.

For any cut $(A,B)$ of $\widehat M$ with $z\in B$, let $U,V\subseteq E$ be the old indices met by $A,B$.
Projecting along $z$ yields $\lambda_{\widehat M}(A,B)=r_M(U)+r_M(V)-r(M)+\mathbf{1}_{z\in\cl(A)}$.
If $A$ contains no full pair, then $V=E$ and $|U|=|A|$, so simplicity gives $\lambda\ge r_M(U)\ge \min(2,|A|)$.
If $A$ contains a full pair, the indicator is one, enough when $B=\{z\}$. For $|B|\ge2$ we have $U,V\ne\varnothing$ with $U\cup V=E$. If disjoint they have connectivity at least one by connectedness, and if overlapping, at least $r_M(U\cap V)\ge1$ by submodularity. Thus $\lambda\ge2$ in this last size range, proving $3$-connectivity.
Given an old cut tree of raw width at most two, expand each leaf $e$ to its pair and attach $z$ by subdividing an edge. Old cuts increase by at most one, and any further cut isolates a set of rank at most two.

Apply this construction to the reduced signed incidence matrix of Theorem~\ref{thm:fulltime} (which is simple and connected since every chord closes a cycle with the Hamiltonian cycle).
The resulting signed matrix has $2n+1$ columns with at most three nonzeros each. The two depths are $t+1,t+2$, so use threshold $t+1$. Since $2^d$ changes by a factor of two, the exclusions of Theorem~\ref{thm:fulltime} transfer and Theorem~\ref{thm:basic} gives the upper bound. Over any fixed field these signed entries require only prime-subfield arithmetic. Check the supplied cuts by ranks, and use Lemmas~\ref{lem:local} and~\ref{lem:conn-cert} for polynomial certificates of the depth bound and $3$-connectivity.
Note that any linear functional nonzero on $z$ must be nonzero on at least one member of every pair $\{e_0,e_1\}$, so no row-basis change can keep row support below $n+1$.
(Incidentally, other ranks vary with characteristic: orienting the $2^t$-cycle consistently, the columns $(a_e,1)$ form a circuit in characteristic~$2$ and are independent in zero or odd characteristic, yet $\delta(\widehat M)=\delta(M)+1$ holds over every field.)
\end{proof}

\subsection{Round-block lifts for arbitrary connectivity over every field}
We first record a weighted consequence of the argument of Lemma~\ref{lem:binary}.

\begin{lemma}[Weighted path cover]\label{lem:multiple}
Let $M$ be a \emph{nonempty} matroid and let $q\ge 1$, $b\ge 0$ be integers.
Suppose a rooted tree $T$ of height $h$ has $q\,r(M)+b|E|$ edges and label map $f\colon E\to V(T)$ satisfying $|P(X)|\ge q\,r_M(X)+b|X|$ for every $X\subseteq E$.
Then one can construct in polynomial time with rank access a depth-decomposition of $M$ of height at most $\lfloor(h-b)/q\rfloor$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:local} applies verbatim to the nondecreasing submodular function $g(X)=q\,r_M(X)+b|X|$, with capacity $\nu_g(X)=q\,\nu_M(X)+b|X|$ (forcing every branch to be nonempty).
At $|E|=1$, $h\ge q\,r(M)+b$ directly gives $r(M)\le \lfloor(h-b)/q\rfloor$.
For $|E|\ge 2$, split at the end of the common prefix as in Lemma~\ref{lem:binary} into nonempty $A,B$.
The deficits $\nu_g(A)-e_A$ and $\nu_g(B)-e_B$ are nonnegative and sum to the prefix length minus $qk$, since the additive terms $b|A|+b|B|-b|E|$ cancel in the cost, where $k=\lambda_M(A,B)$. Prepend each deficit on its side as before. On $A$ the new function is $g(B\cup X)-g(B)=q\,r_{M/B}(X)+b|X|$ for $X\subseteq A$, and similarly on $B$. Both trees satisfy the weighted hypothesis at height at most $h-qk$.
By induction these convert to trees for $M/B,M/A$ of height at most $\lfloor(h-qk-b)/q\rfloor=\lfloor(h-b)/q\rfloor-k$; rejoining with $k$ common edges closes the induction.
\end{proof}

A matroid is \emph{round} if in every bipartition of its ground set at least one side is spanning (equivalently, no two proper flats cover its ground set~\cite[p.~266]{GW2003}).

\begin{lemma}[Round-block normalization]\label{lem:round}
If $E$ is partitioned into blocks whose restrictions are round, then any depth-decomposition $(T,f)$ of $M$ can be modified on the same tree $T$ (in polynomial time with rank access) so that every block is placed at a single vertex.
\end{lemma}
\begin{proof}
Using the postorder pivots $e_v$ of Lemma~\ref{lem:pivot}, put $H_v=\cl_M\bigl((E\setm X_v)\cup\{\text{earlier pivots}\}\bigr)$, so $e_v\notin H_v$.
For any $X\subseteq E$, if $X\subseteq H_{v_1},\ldots,H_{v_m}$ (in postorder), then $e_{v_i}$ adds rank~$1$ to $X\cup\{e_{v_1},\ldots,e_{v_{i-1}}\}$ for each $i$, forcing $m\le r(E)-r_M(X)$.
For a round block $B$, the vertices $v$ with $B\not\subseteq H_v$ lie on a single root path: two incomparable vertices $u,v$ have disjoint $X_u,X_v$, so $(B\setm X_u)\cup(B\setm X_v)=B$ and roundness forces one side to span $B$, placing $B$ inside $H_u$ or $H_v$.
Assign all of $B$ to the deepest vertex with $B\not\subseteq H_v$ (or the root if none).
Then every $v$ with $X\not\subseteq H_v$ lies on the new path union $P'(X)$, so $|P'(X)|\ge r(E)-|\{v : X\subseteq H_v\}|\ge r_M(X)$.
\end{proof}

Fix an integer $q\ge 2$ and write $q=a+c$ with integers $a\ge1$, $c\ge0$.
Let $b\ge0$ be an integer and let $B$ have full row rank $R=b+q$ and round column matroid. Write its columns as $(u_i,v_i,w_i)$ with lengths $b,a,c$. Assume every $q$ columns of the first $b$ rows are independent.
Given a representation $(a_e:e\in E)$ of $M$ over the same field, use one private $b$-space per $e\in E$, $a$ copies of the column space of $M$, and one common $c$-space, replacing each $e\in E$ by the block
\begin{equation}\label{eq:roundlift}
 B_e=\bigl\{\bigl(u_i\text{ in space }e,\ v_i\otimes a_e,\ w_i\bigr) : i\text{ a column of }B\bigr\},
\end{equation}
writing $P$ for the resulting column matroid.

\begin{theorem}[Round-block connectivity lift]\label{thm:roundlift}
For every connected represented matroid $M$ on $|E|\ge 2$ elements, the matroid $P$ of~\eqref{eq:roundlift} is $(q+1)$-connected and satisfies
\[
 \delta(P)=a\,\delta(M)+b+c,
\]
with polynomial-time tree conversion in both directions given rank access and the block partition.
\end{theorem}
\begin{proof}
Since $M$ is connected on $|E|\ge 2$, every $a_e\ne 0$, so each block $B_e$ is linearly isomorphic to $B$ (hence round, of rank $b+q$).
For every nonempty $I\subseteq E$, full row rank of $B$ gives
\begin{equation}\label{eq:roundcover}
 r_P\Bigl(\bigcup_{e\in I}B_e\Bigr)=b|I|+a\,r_M(I)+c.
\end{equation}
In any cut $(X,Y)$ of $P$, assign each block to a side spanning it (by roundness), partitioning $E=I\mathbin{\dot\cup}J$.
If $I,J\ne\varnothing$, \eqref{eq:roundcover} and connectedness of $M$ give $\lambda_P(X,Y)\ge a\,\lambda_M(I,J)+c\ge a+c=q$.
Otherwise one side (say $Y$) spans $P$; projecting onto the disjoint private $b$-spaces shows every set of at most $q$ columns of $P$ is independent, so $\lambda_P(X,Y)=r_P(X)\ge \min(q,|X|)$, proving $(q+1)$-connectivity.

For the upper bound subdivide each \emph{original} edge of a tree for $M$ into $a$ edges. Then prepend $c$ common edges once and append a private path of length $b$ from the old position of each $e$, placing all of $B_e$ at its end. For any nonempty subset meeting precisely the blocks indexed by $I$, these paths cover at least $a\,r_M(I)+c+b|I|$ edges, enough by~\eqref{eq:roundcover}. The total is $r(P)$ and the new height is $a$ times the old height plus $b+c$.
Conversely, given a height-$h$ tree of $P$, normalize every block to one vertex by Lemma~\ref{lem:round}.
At the end of the maximal common prefix of length $\ell$, partition the branches and stopping blocks into two nonempty block collections $I,J$.
Writing $B_I=\bigcup_{e\in I}B_e$, the two path unions overlap in exactly the prefix. Thus
\[
 r(P)+\ell\ge r_P(B_I)+r_P(B_J)=r(P)+a\,\lambda_M(I,J)+c.
\]
Delete the first $c$ edges. Every nonempty block collection loses exactly $c$ path edges, leaving at least $a\,r_M(I)+b|I|$ for each index set $I$ by~\eqref{eq:roundcover}, with equality for $E$. Lemma~\ref{lem:multiple} with multiplier $a$ yields a tree for $M$ of height at most $\lfloor(h-b-c)/a\rfloor$.
\end{proof}

\begin{lemma}[Universal all-field $0$--$1$ round template]\label{lem:roundexists}
For every fixed integer $q\ge 2$, there exists a single $0$--$1$ matrix $B$ with $b=40q$ private rows, $R=b+q=41q$ rows in total, and $160R=6560q$ columns satisfying the hypotheses of~\eqref{eq:roundlift} simultaneously over every field.
\end{lemma}
\begin{proof}
Draw two independent batches $B^{(1)},B^{(2)}$ of $80R$ i.i.d.\ uniform columns in $\{0,1\}^R$.
Over any fixed field $\F$, two proper linear hyperplanes $H_1,H_2$ cover at most $3/4$ of $\{0,1\}^R$: multiplying their nonzero linear forms and replacing $x_i^2\mapsto x_i$ produces a nonzero multilinear polynomial $\tilde f$ of degree $d\in\{1,2\}$ (a shared coordinate gives a nonzero linear term; disjoint supports give a nonzero quadratic term, valid also in characteristic~$2$).
Fixing all variables outside a top-degree monomial shows $\Pr[\tilde f\ne 0]\ge 2^{-d}\ge 1/4$ by uniqueness of multilinear interpolation. This last estimate is the Boolean case of~\cite[Theorem~5]{AF1993}.

If a batch fails to span $\F^R$ or fails roundness, two sublists of at most $R-1$ columns span proper subspaces covering the batch.
Choosing the two index sets has at most $\bigl(\sum_{j=0}^R\binom{80R}{j}\bigr)^2$ choices; setting $x=1/80$ gives $\sum_{j=0}^R\binom{80R}{j}\le 80^R(1+1/80)^{80R}\le (80\mathrm{e})^R<2^{8R}$ for all $R\ge 1$.
Conditioned on the chosen columns, at least $80R-2(R-1)>78R$ independent columns remain, so the failure probability of one batch over a fixed field is at most
\[
 2^{16R}(3/4)^{78R}<2^{-16R}\qquad (\text{as }3^{78}<2^{124}).
\]
Condition on a first batch that succeeds over $\Q$. If it fails over $\F_p$, some rationally nonzero full minor vanishes modulo $p$. Indeed some partition then has neither side spanning (possibly the entire batch fails to span), whereas over $\Q$ one side contains a basis.
There are at most $\binom{80R}{R}\log_2(R!)<2^{8R}\cdot2^R=2^{9R}$ exceptional primes since each minor has magnitude at most $R!$. The second batch is independent of the first, so a union bound over these primes costs at most $2^{9R}\cdot2^{-16R}=2^{-7R}$.
One successful batch over a field guarantees spanning and roundness of $B=[\,B^{(1)}\mid B^{(2)}\,]$ over that field.

For private $q$-independence, split the $b=40q$ private rows into two halves of $20q$ rows.
Over any fixed field, a $j$-dimensional subspace meets $\{0,1\}^{20q}$ in at most $2^j$ vectors (projecting onto $j$ pivot coordinates), so $q$ fixed columns fail independence in one half with probability at most $\sum_{j=0}^{q-1}2^{j-20q}<2^{-19q}$.
For this fixed tuple, condition on the first half. On success over $\Q$ choose one nonzero $q$-row minor there. Only its at most $\log_2(q!)$ distinct prime divisors need be tested. For each such prime the second half, independent of the first, has conditional failure probability $<2^{-19q}$. Sum these probabilities, without assuming independence across primes.
Using $\binom{160R}{q}=\binom{6560q}{q}\le (6560\mathrm{e})^q<2^{15q}$ and $1+\log_2(q!)<2^{2q}$ (valid for all $q\ge 1$), the union bound over all $\binom{160R}{q}$ $q$-tuples is at most
\[
 \binom{160R}{q}\bigl(1+\log_2(q!)\bigr)2^{-19q}<2^{15q}\cdot 2^{2q}\cdot 2^{-19q}=2^{-2q}.
\]
The total failure probability is less than $2^{-16R}+2^{-7R}+2^{-2q}<1$ for all $q\ge 2$.
All ranks over a field equal those over its prime subfield. Every nonzero minor has magnitude at most $R!$, so primes above $R!$ preserve the rational ranks. For fixed $q$, enumerate the finite set of candidate matrices and test the rank and partition conditions over $\Q$ and all primes through $R!$. This deterministic construction is a constant overhead only for fixed $q$.
\end{proof}

\begin{corollary}[All-field $(q+1)$-connected hardness: $1/q$ versus $1$]\label{cor:roundhard}
Fix an integer $q\ge 2$.
Over every fixed field, threshold decision for contraction$^*$-depth is NP-hard on $(q+1)$-connected column matroids of $\{0,1,-1\}$ matrices with at most $19680q$ nonzeros per row, at most $42q$ nonzeros per column, and a supplied branch-decomposition of raw cut connectivity at most $41q$.
Under SH, for every fixed $0<\varepsilon<1$, no deterministic algorithm for the decision or the value on these inputs runs in bit time
\[
 2^{O(2^{(1-\varepsilon)d/q})}L_{\mathrm{in}}^{O(1)}\qquad\text{or}\qquad 2^{O(n^{1-\varepsilon})}L_{\mathrm{in}}^{O(1)},
\]
with $n=\Theta_q(2^{d/q})$ on the hard inputs.
With the row-support bound removed (keeping $(q+1)$-connectivity, $\{0,1,-1\}$ entries, column support at most $41q+1$, and cut connectivity at most $41q$), threshold decision remains NP-hard and the leading coefficient $1/q$ rises back to~$1$ over every field.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:roundlift} to the reduced signed incidence matrix of Theorem~\ref{thm:fulltime} using the fixed $0$--$1$ template $B$ of Lemma~\ref{lem:roundexists} ($b=40q$, $R=41q$, $6560q$ columns).
\begin{enumerate}
\item With $a=q, c=0$: $\delta(P)=q\,\delta(M)+40q$, private rows have at most $6560q$ nonzeros, each copied incidence row meets at most $3$ blocks hence has at most $3\cdot 6560q=19680q$ nonzeros, and column support is at most $b+2a=42q$.
\item With $a=1, c=q-1$: $\delta(P)=\delta(M)+41q-1$, column support is at most $b+2a+c=41q+1$, and since every block spans the common $(q-1)$-space, any row nonzero on that space meets every block even after arbitrary row-basis changes.
\end{enumerate}
In both cases, expanding each leaf of Theorem~\ref{thm:fulltime}'s cut tree into its block gives cut connectivity at most $R=41q$ inside a block and at most $2a+c\le 2q$ between blocks by~\eqref{eq:roundcover}.
The construction is polynomial for fixed $q$. Use threshold $at+b+c$ from the source threshold $t$. The new number of labels is $6560q$ times the old one. Thus on both outcomes it is $\Theta_q(2^{d/a})$, where $d=\delta(P)$. The exclusions follow from Theorem~\ref{thm:fulltime}, and the upper bounds from Theorems~\ref{thm:rowtime} and~\ref{thm:basic}, respectively. Only prime-subfield arithmetic is needed for these signed inputs. The depth identities hold in all characteristics even if some other ranks change.
\end{proof}

\begin{remark}[Explicit support constants]\label{rem:smallcaps}
Proposition~\ref{prop:sizeq} forces $s\ge q+1$. The signed bounds of Corollary~\ref{cor:roundhard} can be reduced to row, column and raw width caps $(7128q,34q,33q)$, or column and width caps $(33q+1,33q)$ in the column-only case. In Lemma~\ref{lem:roundexists} use $b=32q$, $R=33q$ and two batches of $60R$ columns, $N=3960q$ in all. Here are the changed estimates.

In one field the two spanning sublists have at most $(60\mathrm e)^{2R}<2^{15R}$ choices, so a batch fails with probability at most $2^{15R}(3/4)^{58R}<2^{-9R}$ since $3^{58}<2^{92}$. After rational success there are fewer than $2^{15R/2}\log_2(R!)<2^{17R/2}$ exceptional primes. Testing these with the independent second batch gives total failure below $2^{-9R}+2^{-R/2}$. For private independence each half of $16q$ rows fails on a fixed tuple over a fixed field with probability below $2^{-15q}$. Using the second half for the primes of a good first-half minor as before, the union bound costs less than
\[
 (3960\mathrm e)^q(1+\log_2(q!))2^{-15q}
 \le 2^{14q}2^{q-1}2^{-15q}=1/2,
\]
since $\log_2(q!)\le\binom q2$ and $1+\binom q2\le 2^{q-1}$ by the even binomial sum.
For each row weight $Z$, Markov's inequality on $(3/2)^Z$ gives
\[
 \Pr[Z\ge 3N/5]\le(5/4)^N(3/2)^{-3N/5}
 =(3125/3456)^{N/5}<2^{-N/50},
\]
as $(3125/3456)^{10}<1/2$. Adding $33q\,2^{-3960q/50}$ still leaves total failure below one for $q\ge2$. Include the weight test in the finite search. For $a=q$ each copied row now has weight at most $3\cdot 3N/5=7128q$ and $\delta(P)=q\delta(M)+32q$. The remaining bounds follow as before with the new $b,R$.

At $q=2$, take $a=2$, $b=c=0$ and the three nonzero binary vectors of length two. The private independence hypothesis fails, but each block is a simple round rank-two matroid over every field. Across blocks no two columns are parallel since the original incidence columns are nonparallel. This simplicity suffices when one side spans in the cut proof, and the whole-block and depth arguments are unchanged. Each copied incidence row meets at most three blocks in two entries each, giving support at most six. Columns use at most four rows. Within a block the cut value is at most two, and between blocks it doubles to at most four by~\eqref{eq:roundcover}. Thus tripling the number of columns and doubling both depths gives the $1/2$ exclusion already at row and column caps six and four. Theorem~\ref{thm:cone} attains row cap three with unbounded column support.

For the bounded-row outputs of Corollary~\ref{cor:roundhard} ($a=q$, $c=0$), even changing to an arbitrary standard representation cannot bound column support. In any dependency of the source incidence columns, all $16g\,2^j$ blanks have the same coefficient up to signs, by the cycle and chord relations in Theorem~\ref{thm:fulltime}. In the lift, any circuit meeting a blank block and another block must meet every blank block. Indeed the partial sum of a minimal relation on the first block is nonzero by minimality, with zero private projection. Thus in some copied incidence space the block coefficients yield an old relation nonzero at that blank. This proves the circuit assertion. For any basis the connected fundamental graph supplies a fundamental circuit crossing the chosen block. Its nonbasis column in standard form has support at least $16g\,2^j-1$, independently of how the same matroid is represented.
\end{remark}

\subsection{A smaller row cap by interpolation}
The private rows force independence of small sets across blocks. We can dispense with them if the original directions already have that property and the field supplies a small round block.

\pagebreak[3]
\begin{proposition}[Row cap $3q$ with unrestricted entries]\label{prop:interpolation}
Fix an integer $q\ge2$ and a field $\F$ of size at least $2q-1$. Consider explicit matrices over $\F$ with unrestricted entries and independence testable in polynomial bit time as in Section~\ref{sec:intro}. On $(q+1)$-connected inputs with $n\ge2q$, row cap $3q$, column cap $2q$ and supplied raw width at most $2q$, threshold decision is NP-hard and the SH coefficient is $1/q$. SH excludes fixed power savings in $n$ or $2^{d/q}$ for threshold, value and optimal tree. A fixed alphabet suffices for hardness, with $O_q(1)$-bit integers over $\Q$.
\end{proposition}
\begin{proof}
\step{Increase girth without losing the gap}
In a graph of Theorem~\ref{thm:fulltime}, replace each Hamiltonian cycle edge by a path of length $D=2^k>q$ for fixed $k$. The chords form a matching and internal subdivision vertices have degree two, so every cycle contains a whole path. The cycle matroid $M'$ has girth greater than $q$ and is connected since each chord closes a circuit with cycle edges. In the dual each subdivided edge becomes $D$ parallel copies. Expand its cut-tree leaf accordingly. Old cuts retain their values and new ones cost at most one.

The spanning cycle now has $2^{t+k}$ edges. Each test of Lemma~\ref{lem:cycletest} expands to all copies of its positions. A passing hierarchy expands by attaching a perfect height-$k$ tree to each leaf. Conversely, each test can mix at most one size-$D$ cluster by the chain condition. Its cardinality is divisible by $D$, excluding even one. Thus each cluster has constant membership in \emph{all} tests. For every membership pattern the number of clusters equals the old number of positions of that pattern. Label them bijectively by these positions and truncate there. This recovers one passing hierarchy even if copies from different positions were interleaved.

Expanding the unconditional padded hierarchy of Theorem~\ref{thm:fulltime} likewise gives a passing hierarchy of height $t+k+1$ on $2^{t+k+1}$ positions. Contract its $D2^t$ additional blank edges to recover $M'$. Thus the two optima are $t+k$ and $t+k+1$ with the original answers.

\step{Replace private independence by girth}
At $2q-1$ distinct field elements evaluate the Lagrange basis polynomials of degree below $q$ for the first $q$ points. The resulting matrix $B$ starts with the identity. Each row has exactly $q$ nonzeros since it has $q-1$ prescribed roots. Every $q$ columns are independent by the same root bound, so the block is round.
Take $v_i\otimes a_e$ for columns $v_i$ of $B$ and $a_e$ of the reduced signed incidence matrix of the subdivided graph. This is~\eqref{eq:roundlift} with $a=q$, $b=c=0$, outside the private independence hypothesis of Theorem~\ref{thm:roundlift}.

In the resulting matroid $P$, blocks indexed by $I$ have union rank $q\,r_{M'}(I)$ since each spans all $q$ copies of its old direction. Assign each block to a spanning side of a cut. If both sides receive blocks, the cost is at least $q$ by connectedness of $M'$. Otherwise one side spans $P$. Any set of at most $q$ columns uses at most $q$ old directions, independent by girth, so a relation separates by direction and vanishes within each block by independence in $B$. This proves $(q+1)$-connectivity.
Subdividing each tree edge for $M'$ into $q$ edges and placing whole blocks at their old labels gives $\delta(P)\le q\delta(M')$ by the union ranks. Conversely normalize blocks by Lemma~\ref{lem:round} and apply Lemma~\ref{lem:multiple} with $b=0$ to obtain equality.

Each copied incidence row meets at most three blocks in $q$ entries each. Columns have weight at most $2q$. Expanding leaves to blocks gives raw width at most $2q$ between blocks and $q$ inside. Use threshold $q(t+k)$. On both outcomes
$n=(2q-1)|E(M')|=\Theta_q(m\log_2^3(m+2))=\Theta_q(2^{d/q})$.
Theorem~\ref{thm:fulltime} transfers the hardness and exclusions, and Theorem~\ref{thm:rowtime} gives the upper bound. Over $\Q$ clear the fixed denominators. The optimal multiplier exclusion also transfers there by Remark~\ref{rem:rowmult}, since the matrix has full row rank and the threshold is $O_q(\log_2 n)$.

Only a fixed alphabet is needed on the hard family. In characteristic zero take rational points. In positive characteristic use a sufficiently large finite subfield if available. Otherwise the field contains a transcendental element $T$, since $2q-1$ distinct algebraic points over the prime field would generate a large enough finite field. Use distinct powers of $T$ and compute ranks over the rational function field in $T$. After clearing fixed denominators, minors have degree $O_q(n)$, so polynomial arithmetic and fraction-free elimination suffice in polynomial bit time.
\end{proof}

\section{Phase transitions for growing row support and width of round restrictions}\label{sec:transitions}
\head{Growing row support and round restrictions}

We determine the SH leading coefficient under two growing caps on row support. For the lower bounds above $1/q$ we use growing round templates, and in one regime also depth-preserving tree inflation. We show why \emph{these templates} force unbounded raw branch-decomposition width.

\subsection{Growing sparse-column round templates and tree inflation}

\begin{lemma}[Growing sparse-column round template]\label{lem:longblock}
Fix an integer $p\ge 2$.
For every sufficiently large integer $R$, one can construct in time polynomial in $R$ a $0$--$1$ matrix $B$ of $R$ rows, $O_p(R^2)$ columns, and $O_p(1)$ nonzeros per column that satisfies the hypotheses of~\eqref{eq:roundlift} (with $a+c=p$ and $b=R-p$) simultaneously over every field.
\end{lemma}
\begin{proof}
First fix a large constant $D=D(p)>6p$.
Draw two batches of $80D$ i.i.d.\ uniform columns in $\{0,1\}^D$ as in Lemma~\ref{lem:roundexists}: spanning and roundness over every field fail with probability $<2^{-16D}+2^{-7D}$.
Moreover, for any fixed subset $K$ of $j\in\{1,\ldots,p\}$ columns and any $c\in K$, the number of rows restricting to the unit vector $\mathbf{e}_c^{\mathsf T}$ on $K$ is $\operatorname{Binomial}(D,2^{-j})$ (with $2^{-j}\ge 2^{-p}$), so the probability of at most $6p$ such unit rows is exponentially small in $D$, while there are only $O_p(D^p)$ pairs $(K,c)$.
For sufficiently large constant $D=D(p)$, a deterministic finite search ($O_p(1)$ time) fixes one $0$--$1$ matrix $B_0\in\{0,1\}^{D\times 160D}$ that is spanning and round over every field and has more than $6p$ unit rows singling out every column in every subset of at most $p$ columns.

Reserve a set $Z$ of $p+1$ of the $b=R-p$ private coordinates.
For every unordered pair $\{u,v\}$ of the remaining $R-p-1$ coordinates, choose greedily a $D$-element coordinate set $S_{u,v}\supseteq Z\cup\{u,v\}$ whose intersection outside $Z$ with every previously chosen set has size at most~$4$.
At each step, a uniformly random $(D-p-3)$-element completion outside $Z\cup\{u,v\}$ creates a forbidden overlap with a fixed previous set only if it hits at least three further coordinates of that set. The probability is $O_D(R^{-3})$, hence $O_D(R^{-1})$ over fewer than $R^2$ previous sets. For sufficiently large $R$ a greedy scan over completions succeeds in $R^{O_p(1)}$ time.

Place a copy of $B_0$ on the rows of each chosen $S_{u,v}$ (zero off $S_{u,v}$), giving $O_p(R^2)$ columns with at most $D=O_p(1)$ nonzeros each.
Every coordinate lies in some $S_{u,v}$, so $B$ has full row rank $R$ over every field.
Given any two nonzero linear functionals over any field, pick one coordinate where each is nonzero; some $S_{u,v}$ contains both (even if they coincide or lie in $Z$), and roundness of $B_0$ on $S_{u,v}$ yields a column missed by neither, so $B$ is round over every field.
Finally take at most $p$ columns $K$ and distinguish $c\in K$ from the copy on $S_{u,v}$. Of that copy's coordinates, at most $(p+1)+4(p-1)$ occur in other copies represented in $K$ and at most $p$ are nonprivate. These obstruct at most $6p-3$ rows. Among the $>6p$ rows isolating $c$ within the columns of $K$ from its own copy, at least one therefore isolates it across $K$ and is private. This proves private $p$-independence over every field.
\end{proof}

\begin{lemma}[Depth-preserving $F$-ary tree inflation]\label{lem:inflate}
Fix an integer $q\ge 2$.
Apply~\eqref{eq:roundlift} to a \emph{nonempty} represented matroid $M$ using multiplier $a=1$, a common $q$-space ($c=q$), $b$ private coordinates per label, and a template $B$ over the same field satisfying the hypotheses of~\eqref{eq:roundlift} with $p=q+1$ in place of $q$.
For any integer $0\le t\le\delta(M)$, the resulting matroid $P_0$ is $(q+1)$-connected of depth $\delta(P_0)=q+b+\delta(M)\ge q+b+t$.
For any integers $F\ge 2q+2$ and $l\ge 1$ satisfying
\[
 ql+40q\le b+t,
\]
one can adjoin $\Theta_q(F^l)$ columns with entries in $\{0,1,-1\}$ and $O_q(1)$ nonzeros per column so that the enlarged matroid $P$ retains $(q+1)$-connectivity and exact depth $\delta(P)=\delta(P_0)$, while each row gains $O_q(F)$ additional nonzeros.
\end{lemma}
\begin{proof}
A block over a loop is a linear image of $B$ and remains round since spanning sides map to spanning sides. Formula~\eqref{eq:roundcover} still holds for every nonempty $I$. In particular, every block spans the common $q$-space, so opposite block assignments already give connectivity at least $q$ even for disconnected $M$. If one side spans all blocks, private independence gives the required inequality as in Theorem~\ref{thm:roundlift}. There are at least $2q$ columns since $b\ge q+1$.
For the depth proof there, the common prefix has length at least $c=q$ even at a zero-cost source split. With just one source label the entire block is round, so Lemma~\ref{lem:round} puts it at one vertex and forces depth equal to rank, again $q+b+\delta(M)$. Nonemptiness ensures that the common space is spanned.

Take a full $F$-ary rooted tree $\mathcal{T}$ of height $l\ge 1$, giving each vertex $v\in V(\mathcal{T})$ a disjoint set of $q$ coordinates $z_{v,1},\ldots,z_{v,q}$, identifying the root's $q$ coordinates with the existing common $q$-space of $P_0$.
For each parent-child edge $uv$ of $\mathcal{T}$, add the $q$ link columns $z_{u,i}-z_{v,i}$ ($1\le i\le q$).
At each leaf $w$ put a fresh copy of Lemma~\ref{lem:roundexists}'s template for $q$ on $40q$ new private coordinates (its first rows) and $z_{w,1},\ldots,z_{w,q}$ (its last rows), giving $6560q$ columns per leaf.
In total we add $q\sum_{j=1}^l F^j+6560q F^l=\Theta_q(F^l)$ columns with $O_q(1)$ nonzeros each and $\{0,1,-1\}$ entries; each root coordinate gains $F$ nonzeros, and each other new coordinate gains at most $F+1+6560q=O_q(F)$ nonzeros.

\step{Preserving depth}
Because $P_0$ is a restriction of $P$, $\delta(P)\ge \delta(P_0)$.
For the upper bound take the independent row coordinates of $M$ furnished by Proposition~\ref{prop:matrix} on an optimal labelled tree (no such rows if $r(M)=0$). Prepend the $q$ common coordinates and append $b$ private edges per label at its assigned vertex, giving height $q+b+\delta(M)$.
Below the last common coordinate attach $\mathcal{T}$ with each nonroot vertex expanded to its $q$ coordinates and each leaf followed by its $40q$ private coordinates. This branch has total height $q+ql+40q\le q+b+t\le q+b+\delta(M)$.
Every column is supported on one root path. The old blocks span all the chosen old coordinates by~\eqref{eq:roundcover}. Links successively give the new vertex coordinates, and leaf blocks span their private coordinates. Thus the rows are independent and $\delta(P)=\delta(P_0)$.

\step{Preserving $(q+1)$-connectivity}
Call the original blocks of $P_0$ (located at the root of $\mathcal{T}$) and the new leaf blocks \emph{terminal blocks}.
For any cut $(X,Y)$ of $P$, assign each terminal block to a side spanning it (by roundness).
If two terminal blocks at vertices $w_1,w_2\in V(\mathcal{T})$ go to opposite sides (say $w_1$ to $X$, $w_2$ to $Y$, allowing $w_1=w_2=\text{root}$), let $w_1=v_0,\ldots,v_s=w_2$ be the unique path in $\mathcal{T}$.
For each $i\in\{1,\ldots,q\}$ let $e_j$ denote the index-$i$ link on $v_{j-1}v_j$, taken with the path sign in the sums. Then
\[
 \xi_i:=z_{w_1,i}-\sum_{e_j\in X}(z_{v_{j-1},i}-z_{v_j,i})=z_{w_2,i}+\sum_{e_j\in Y}(z_{v_{j-1},i}-z_{v_j,i})
\]
lies in $\spn(X)\cap\spn(Y)$ and has coordinate sum $1\ne 0$ over every field (including characteristic~$2$, since every link has coordinate sum~$0$).
Because $\xi_1,\ldots,\xi_q$ use disjoint coordinate sets, $\lambda_P(X,Y)\ge q$.

Otherwise, one side (say $Y$) spans all terminal blocks.
Let $m=\sum_{i=1}^q m_i$ count the link columns in $X$ (with $m_i$ of index $i$).
Deleting the $m_i$ index-$i$ links from $\mathcal{T}$ leaves a forest $\mathcal{F}_i$: within each component of $\mathcal{F}_i$, all differences are spanned by $Y$, so only components containing neither the root nor any leaf can lose rank (at most~$1$ each).
Every vertex of such an internal component $C$ has degree $F+1$ in $\mathcal{T}$, so $C$ has $(F-1)|C|+2\ge F+1$ boundary edges in $X$; double counting gives at most $2m_i/(F+1)$ internal components, hence $r(P)-r_P(Y)\le 2m/(F+1)$.
The $m$ link columns in $X$ are independent over every field (forming forests in disjoint coordinates).
If $m\ge q+1$, then $\lambda_P(X,Y)\ge m\bigl(1-\frac{2}{F+1}\bigr)\ge (q+1)\frac{2q+1}{2q+3}>q$.
If $m\le q$, then $2m/(F+1)<1$, so $r(P)-r_P(Y)=0$ and $Y$ spans $P$. In any relation on at most $q$ columns, projection to the private spaces kills all block coefficients. The original blocks have private $(q+1)$-independence on their $b$ rows and the leaf blocks have private $q$-independence on their $40q$ rows. The remaining links form forests, so $\lambda_P(X,Y)=r_P(X)\ge \min(q,|X|)$.
\end{proof}

\subsection{Exact SH phase transitions for growing row support}

\begin{theorem}[Growing row-support phase transitions]\label{thm:rateq}
Fix an integer $q\ge 2$, $\rho\ge 0$, and $C>0$, taking $C\ge 7128q$ if $\rho=0$ (at $q=2$, $C\ge6$ suffices with column cap four, or $C\ge3$ without a column cap).
Consider $(q+1)$-connected column matroids on $n\ge2q$ labels, given by signed $\{0,1,-1\}$ matrices over any fixed field. The following promises on maximum row support $s$ yield the indicated SH leading coefficients. The upper bounds require only the existence of some representation with the stated cap.
{\small\[
\begin{array}{c|c|l}
 \text{row-support bound} & \text{SH leading coef.} & \text{lower-bound reduction type} \\\hline
 s\le C\,2^{\rho d} & \min\{1,\,\max\{1/q,\,\rho\}\} & \text{polynomial (NP-hard + SH)} \\
 s\le C\,2^{\rho\sqrt{\log_2 n}} & \min\{1,\,\max\{1/q,\,\rho^2/q\}\} & \text{quasipolynomial above }1/q
\end{array}
\]}
The unconditional oracle optimizer uses only $q$. Both threshold problems are NP-hard by polynomial reductions. The exclusions hold over every fixed field on signed $\{0,1,-1\}$ matrices, even with column support bounded in terms of $q$ except in the separate $q=2$, $\rho=0$, $3\le C<6$ clause, where we impose no column cap.
\end{theorem}
\begin{proof}
\step{Unconditional upper bounds}
Alternate steps of the optimizers in Theorems~\ref{thm:rowtime} and~\ref{thm:basic} until one finishes. Both need at most $q$ as extra information. The second caps the coefficient at one. For $s\le C2^{\rho d}$ the first has running-time exponent $O(q2^{d/q}+C2^{\rho d}(d+1)\log_2(d+2))$ up to the polynomial input factor. Absorbing the factors polynomial in $d$ into any fixed positive coefficient slack proves the first upper bound.
For $s\le C2^{\rho\sqrt{\log_2 n}}$, the constant case $\rho=0$ is immediate. If $\rho>0$, write $z=\sqrt{\log_2 n}$. Proposition~\ref{prop:sizeq} gives
\[
 z^2\le (d/q)\log_2 s+O_q(d+1)\le (\rho d/q)z+O_{q,C}(d+1).
\]
If $z>\rho d/q$ divide by $z$ (here $d\ge1$) to get $z\le\rho d/q+O_{q,\rho,C}(1)$. Thus in either case $\log_2 s\le(\rho^2/q)d+O_{q,\rho,C}(1)$ and the first analysis applies.

\step{Conditional SH lower bounds}
Corollary~\ref{cor:roundhard} ($a=q,c=0$) gives NP-hardness and the baseline exclusion below $1/q$ at cap $19680q$. For $\rho=0$, Remark~\ref{rem:smallcaps} extends this to $C\ge7128q$. At $q=2$ use its smaller lift for $C\ge6$ or Theorem~\ref{thm:cone} for $3\le C<6$, the latter without a column cap. For $\rho>0$ either growing bound eventually allows the constant cap $19680q$, for any fixed $C>0$. In every reduction a bounded initial range can be bypassed by padding the source with a fixed number of forced fresh variables. Thus the second class is NP-hard even when the \emph{stronger time exclusion} uses quasipolynomial padding.
Now suppose we must rule out a coefficient $\beta\ge 1/q$ strictly below the tabled value.
Choose a fixed rational $\tau>1$ with $\beta<1/\tau<\min\{1,\rho\}$ (first line) or $\beta<1/\tau<\min\{1,\rho^2/q\}$ (second line).

Start from the reduced signed incidence matrix of Theorem~\ref{thm:fulltime} at threshold $t$ and apply~\eqref{eq:roundlift} with Lemma~\ref{lem:longblock} ($p=q+1$, $a=1$, $c=q$, $b=\lceil(\tau-1)t\rceil$). The constants and the starting size are fixed in advance. Neither algorithm nor reduction must evaluate a real promise parameter.
The resulting matrix has $O_q((b+q+1)^2 2^t)=\operatorname{poly}(m)$ columns, bounded column support $O_q(1)$, entries in $\{0,1,-1\}$, and exact depths $t+b+q$ and $t+b+q+1$, so $d=\tau t+O_q(1)$ and $\log_2 s\le t+O_{q,\tau}(\log_2 t)$.
For the first line, $\rho\tau>1$ absorbs the logarithmic error and any fixed constant $C>0$, giving a strictly polynomial-time reduction (yielding NP-hardness as well as SH exclusion since $2^{\beta d}=m^{\beta\tau+o(1)}$ with $\beta\tau<1$).

For the second line, apply Lemma~\ref{lem:inflate} with $F=2^t$ and $l=\lfloor(t+b-40q)/q\rfloor$ (valid for sufficiently large $t$).
This preserves both depths $d=\tau t+O_q(1)$, bounded column support, $\{0,1,-1\}$ entries, and $\log_2 s\le t+O_{q,\tau}(\log_2 t)$, while raising the column count to
\[
 \log_2 n=t\,l+O_q(1)=(\tau/q)t^2+O_{q,\tau}(t).
\]
Since $\rho\sqrt{\tau/q}>1$, the bound $s\le C\,2^{\rho\sqrt{\log_2 n}}$ holds for all sufficiently large instances.
Since $t=\log_2 m+O(\log_2\log_2 m)$ asymptotically, constructing and writing even the dense matrix after source normalization costs $2^{O_{q,\tau}((\log_2 m)^2)}=2^{o(m^{\beta\tau})}$. A deterministic bit bound $2^{O(2^{\beta d})}L_{\mathrm{in}}^{O(1)}$ would thus give $2^{O(m^{\beta\tau+o(1)})}L_{\mathrm{SAT}}^{O(1)}$ for \textsc{3-Sat}, contradicting SH since $0<\beta\tau<1$. This padded reduction gives a time exclusion only.
\end{proof}

For example, among these $(q+1)$-connected inputs on $n\ge2q$ labels, $s\le C\,2^{\sqrt{\log_2 n}}$ retains coefficient $1/q$. For fixed $\eta>0$, the cap $C\,n^\eta$ eventually dominates $C\,2^{\sqrt{q\log_2 n}}$, so the second line with $\rho=\sqrt{q}$ gives coefficient one. The coefficients also apply to explicit classes under the same connectivity and size hypotheses with existential row caps, provided they admit the oracle simulation of Section~\ref{sec:intro} and include the corresponding signed instances in their stated encodings.

\subsection{Width forced by growing round restrictions}
The constant templates of Corollary~\ref{cor:roundhard} allow raw width $O(q)$. In the constructions above $1/q$ in Theorem~\ref{thm:rateq}, each original block from Lemma~\ref{lem:longblock} is a round restriction of rank $R=b+q+1\to\infty$. The obstruction below leaves open other constructions under a width bound.

The numerical bound follows already from tree-width. A round restriction of rank $R>1$ has tree-width $R$~\cite[Proposition~6.2]{MP2024}. If the ambient matroid $N$ has minimum raw width $w$, its branch-width is $w+1$. Minor monotonicity and the width comparison~\cite[Proposition~3.1 and Theorem~4.2]{HW2006} (see also~\cite[Theorem~3.1]{HW2009}) give $R\le\operatorname{tw}(N)\le\max\{2w,1\}$, hence $w\ge\lceil R/2\rceil$. We prove the exact tripartition formula directly and show sharpness over every field.

\begin{proposition}[Sharp raw branch-decomposition width of round matroids]\label{prop:roundcut}
Let $M$ be a round matroid of rank $R>1$.
The minimum over all subcubic branch-decompositions $T$ of $M$ of $\max_{e\in E(T)}\lambda_M(e)$ equals
\[
 \min_{E=A_1\mathbin{\dot\cup}A_2\mathbin{\dot\cup}A_3}\max_{i\in\{1,2,3\}} r_M(A_i)\;\ge\; \lceil R/2\rceil,
\]
taken over partitions into three nonempty parts.
Consequently, any matroid containing a round restriction of rank $R>1$ has raw cut connectivity at least $\lceil R/2\rceil$ in every subcubic branch-decomposition.
Moreover, the lower bound $\lceil R/2\rceil$ is attained at every rank $R>1$ over every field.
\end{proposition}
\begin{proof}
Because $M$ is round of rank $R>1$, $|E|\ge 3$ (a two-element set of rank~$2$ is not round).
Given any partition $E=A_1\mathbin{\dot\cup}A_2\mathbin{\dot\cup}A_3$ into nonempty parts, attach three rooted binary trees on $A_1,A_2,A_3$ to a central degree-three vertex (use a leaf for a singleton). Every cut has one side inside some $A_i$, hence connectivity at most $\max_i r_M(A_i)$.

Conversely, let $T$ be any subcubic branch-decomposition of $M$.
First prune any unlabelled leaves and \emph{suppress all unlabelled vertices of degree~$2$} (preserving the set of cuts while eliminating degenerate degree-$2$ sinks at tied spanning cuts).
Following the tangle-orientation argument of~\cite[proof of Lemma~3.4]{GGRW2006}, orient each edge of the resulting cubic tree toward a spanning side (which exists by roundness, breaking ties arbitrarily).
Because the tree is finite and acyclic, it contains a sink $v$.
No leaf can be a sink (a singleton has rank at most~$1<R$, hence cannot span), so $v$ has degree~$3$, inducing a nonempty partition $E=A_1\mathbin{\dot\cup}A_2\mathbin{\dot\cup}A_3$.
Since all three incident edges point into $v$, each complement $E\setm A_i$ spans $M$, so its cut connectivity equals $r_M(A_i)+R-R=r_M(A_i)$.
Furthermore, any two parts together span $M$ (as each part's complement spans), so the sum of the two largest ranks is at least $R$, forcing $\max_i r_M(A_i)\ge\lceil R/2\rceil$.

For a matroid $N$ containing a round restriction $N\res S$ of rank $R>1$ and any subcubic branch-decomposition $T$ of $N$, pruning $T$ to the subtree spanned by $S$ and suppressing degree-$2$ vertices yields a cubic branch-decomposition of $N\res S$ whose cuts are restrictions of cuts of $T$; by monotonicity of $\lambda_N$, enlarging sides cannot decrease cut connectivity, forcing a cut of cost at least $\lceil R/2\rceil$ in $T$.

To prove sharpness over an arbitrary field $\F$: for even rank $R=2k$ ($k\ge 1$), take in $\F^k\oplus\F^k$ the three $k$-dimensional subspaces $W_1=\F^k\times\{0\}$, $W_2=\{0\}\times\F^k$, and $W_3=\{(x,x) : x\in\F^k\}$ (any two of which span $\F^{2k}$, including in characteristic~$2$).
In each $W_j$, let $A_j$ consist of the $k$ standard basis vectors of $W_j$ together with all $\binom{k}{2}$ pairwise sums of distinct basis vectors.
Each $A_j$ is round over every field (including $\F_2$): any two nonzero linear forms on $W_j$ either share a nonzero coordinate (witnessed by a basis vector) or have disjoint supports (witnessed by the sum of one coordinate from each support).
In any bipartition of $A_1\cup A_2\cup A_3$, one side spans at least two of $W_1,W_2,W_3$ and hence all of $\F^{2k}$, so the union is round with $\max_j r(A_j)=k=\lceil 2k/2\rceil$.
For $R=2k-1>1$, apply any surjective linear projection $\pi\colon\F^{2k}\to\F^{2k-1}$, retaining every column label even for coincident or zero images. Spanning sides remain spanning, preserving roundness, and each part has rank at most $k$. The lower bound forces the maximum to be $k$.
\end{proof}

\section{Minimum row support three in standard form and dual row bounds}\label{sec:cone-collapse}
\head{Minimum row support three and dual row bounds}

Proposition~\ref{prop:sizeq} forces row support at least $q+1$ for $(q+1)$-connected representable matroids on $n\ge2q$ elements. At $q=2$ the minimum three already attains SH coefficient $1/2$ over every field, even in totally unimodular cographic standard form $[\,I\mid B^{\mathsf T}\,]$. We prove an obstruction to short standard columns in these outputs and then give algorithms under a dual row bound.

\subsection{Minimum row support~\texorpdfstring{$3$}{3} in TU standard form}

\begin{theorem}[Cographic TU standard form with exact row support~$3$]\label{thm:cone}
Threshold decision for contraction$^*$-depth is NP-complete on matrices $[\,I\mid B^{\mathsf T}\,]$ where $B$ is the full signed incidence matrix of a simple $2$-connected planar graph $H$ ($2$-connected graphs have at least three vertices).
Every such matrix has exactly three nonzeros per row and is totally unimodular. Its column matroid is $M^*(H+o)$, the dual of the cycle matroid of the cone formed by adding a universal vertex $o$ to $H$. It is $3$-connected with identical ranks over every field. Put $n=|E(H+o)|$.

The hard outputs have pathwidth of $H$ at most five and a supplied branch-decomposition of raw width at most three. From Theorem~\ref{thm:fulltime} with $P=2^t$ positions they satisfy
\[
 n=12P-2,\qquad r=7P-2,\qquad
 d=\begin{cases}
  2t+3 & \text{if one height-$t$ hierarchy passes all tests},\\
  2t+4 & \text{otherwise}.
 \end{cases}
\]
Under SH, for every fixed $0<\varepsilon<1$, neither the decision, the value, nor constructing an optimal depth-decomposition admits deterministic bit time $2^{O(2^{(1-\varepsilon)d/2})}L^{O(1)}$ or $2^{O(n^{1-\varepsilon})}L^{O(1)}$, whether given the matrix $[\,I\mid B^{\mathsf T}\,]$ or the graph $H$ itself.
\end{theorem}

\step{Construction of $H$ and the cone $N=M(H+o)$}
Start with the $P=2^t$ cyclic positions, blocks, and tests of Theorem~\ref{thm:fulltime} (note $P=2^t\ge 2^{39}$, word length $\ell\ge 9$, private runs of length $\ge 2$, and $\ge 8192$ blanks).
Color the tests alternately along each record with colors $U,V$, so same-color tests are pairwise disjoint.
Form two disjoint stars, one of each color, with one leaf per test of that color; call the leaves and two centers $c_U,c_V$ the \emph{anchors}, and the star edges the \emph{test edges}.
Each position $i\in[P]$ selects one anchor of each color ($u_i\in U$, $v_i\in V$): the leaf of its test if present, and the center otherwise.
Assign each test leaf to a distinct private position of its test, and assign $c_U,c_V$ to two distinct blanks; since private runs and blanks are disjoint, each anchor is assigned to a unique position selecting it.

For each position $i$, order $\{u_i,v_i\}$ as $(a_i,b_i)$ with its assigned anchor first if present (arbitrarily otherwise).
Attach a private path $a_i\text{--}\cdots\text{--}x_i$ of length $c_i=2$ (if $i$ has an assigned anchor) or $c_i=3$ (otherwise), and join $x_i$ to $b_i$ by two paths of length~$2$ through private vertices $z_i,z_i'$ (Figure~\ref{fig:conegroup}).
This gives a simple graph $H$; adjoin an apex $o$ with a \emph{spoke} $ov$ to every $v\in V(H)$, letting $N=M(H+o)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35cm,y=1.1cm,>=Stealth, every node/.style={font=\small}]
\coordinate (o) at (2.5,2.4);
\coordinate (a) at (0,0);
\coordinate (p) at (1,0);
\coordinate (q) at (2,0);
\coordinate (x) at (3,0);
\coordinate (z) at (4,.62);
\coordinate (w) at (4,-.62);
\coordinate (b) at (5,0);
\foreach \i in {p,q,x} \draw[teal,thick] (o)--(\i);
\draw[ink,thick] (a)--(p)--(q)--(x);
\draw[rust,thick] (x)--(z)--(b) (o)--(z);
\draw[rust,thick] (x)--(w)--(b) (o) .. controls (6.45,2.3) and (6.75,-1.02) .. (w);
\foreach \i in {a,p,q,x,z,w,b,o} \fill[ink] (\i) circle(1.8pt);
\node[above] at (o) {$o$};
\node[left] at (a) {$a_i$};
\node[right] at (b) {$b_i$};
\node[below] at (x) {$x_i$};
\node[above right] at (z) {$z_i$};
\node[below right] at (w) {$z_i'$};
\node[below] at (1.45,-.18) {\color{ink}links};
\node[above left,text=teal] at (1.66,1.12) {tokens};
\node[right,text=rust] at (5.05,2.0) {two tripods};
\end{tikzpicture}
\caption{The position group $G_i$ at an unassigned position ($c_i=3$). Each tripod consists of the three edges incident with $z_i$ or $z_i'$. When $a_i$ is assigned to position $i$, shorten the path to length $c_i=2$ and include the spoke $oa_i$ among the three tokens of $G_i$.}
\label{fig:conegroup}
\end{figure}

Orient the cone so that deleting row $o$ from its incidence matrix gives $[\,I\mid -B\,]$. Dualizing gives $[\,B^{\mathsf T}\mid I\,]$, hence $[\,I\mid B^{\mathsf T}\,]$ after swapping the two column blocks. Transposing a signed incidence matrix and adjoining identity columns preserve total unimodularity by determinant expansion. Each row has its unit entry and the two endpoint entries.
Call the test edges and all $a_i\text{--}x_i$ path edges \emph{links} (forming two disjoint trees $T_U,T_V$ extending the stars), the three edges incident to $z_i$ (or $z_i'$) a \emph{tripod}, and the spokes to vertices of $T_U\cup T_V$ \emph{tokens}.
Group together for each $i$ its two tripods, its $c_i$ path links, the $c_i$ tokens on its new path vertices, and the token at its assigned anchor if any, giving each group $G_i$ exactly $3$ tokens; only test edges lie outside $\bigcup_i G_i$.
If there are $A$ anchors, the paths contribute $\sum_i c_i=3P-A$ links and the stars $A-2$. Thus there are $2P$ tripods, $3P$ tokens, $3P-2$ links, $|V(H)|=5P$, $n=12P-2$, and $r(N^*)=7P-2$.

\step{Connectivity, planarity, pathwidth, and cut tree}
In the anchor multigraph $G_0$ (with test edges and pairs $u_iv_i$), deleting any leaf leaves both stars connected through blanks, deleting a center leaves every leaf of its star adjacent to the other center via private positions, and deleting any $u_iv_i$ leaves both stars and another blank intact.
Replace each $u_iv_i$ by the private path followed by the two length-two alternatives. Subdividing a nonbridge preserves $2$-connectivity, since the old ends still communicate after loss of a subdivision vertex. Adding a further path with distinct old ends and new interior also preserves it. These operations give the simple $2$-connected graph $H$.

For \emph{any} simple $2$-connected $H$, $N=M(H+o)$ (and hence $N^*$) is $3$-connected: given a cut $(A,B)$ of $E(H+o)$, color each $v\in V(H)$ by the side containing its spoke $ov$, so $\lambda_N(A,B)$ is the sum of the two rank gains over each side's spokes.
If all spokes lie on one side, simplicity of $H$ gives $\lambda_N(A,B)\ge\min(2,|A|,|B|)$.
Otherwise both color classes $V_1,V_2$ are nonempty; if $\lambda_N(A,B)\le 1$, say side~$A$ has zero gain, then all nonspokes in $A$ lie inside $V_1$, so every $H$-edge between $V_1$ and $V_2$ (nonempty by connectedness of $H$) lies in $B$.
Projecting modulo $\spn\{e_v : v\in V_2\}$ shows all crossing edges meet exactly one vertex $u^*\in V_1$ (forcing gain~$1$ on $B$), so $2$-connectivity forces $V_1=\{u^*\}$, hence $A=\{ou^*\}$ and $\lambda_N(A,B)=1$.

After parallel edges in $G_0$ are collapsed, the leaves form disjoint paths, one per record, by the gap positions. The centers are adjacent to one another and to every leaf, by blanks, test edges and private positions. Join the leaf paths end to end. The resulting graph is planar by inserting successive leaves into the triangle of the predecessor and the two centers. Delete the extra joins and restore the parallel edges and gadgets in narrow strips. This proves planarity of $H$.

For a path-decomposition keep both centers throughout. Sweep the blanks and then the runs and gaps in record order. Among anchors retain in addition just the current test leaves (none at a blank), each continuously from its first to its last position. At a position traverse the private path using consecutive pairs, then use $x_i$ with $z_i$ and $z_i'$ in turn. This covers every edge and keeps the bags of size at most six.

For the cut tree, use the apex-deleted incidence coordinates. A cut sharing only $k$ vertex coordinates has connectivity at most $k$. Along a caterpillar order the runs, gaps and blanks as above, attaching each test edge to its run. At a boundary only the centers and at most one unfinished leaf are shared. An entire run with its test edge shares at most the same three coordinates, and a gap or blank only its two anchors. Within each such set first separate the test edge if present, then use a binary tree of position groups, whose unions in the set share only the two anchors.
Inside $G_i$ separate the two tripods together from the rest, then separate them from each other. Only $x_i,b_i$ are shared across these cuts, and a cut inside a tripod isolates at most two edges. On the path side use successive prefixes, starting with any assigned anchor token and pairing each link with the token at its new vertex. A prefix shares at most $a_i$ and the current vertex, and a cut isolating a pair or a singleton has rank at most two on that side. This gives raw width at most three, also in the dual.

\step{Normalizing and splitting}
A tripod is a bond of $H+o$: its three edges isolate its central vertex, and deletion of that vertex leaves the rest connected through $o$. It is therefore a three-element circuit of $N^*$, hence round. Co-location need not hold initially. On a path of length $r(N^*)$, put one tripod label at depth one and all remaining labels at the end. This satisfies~\eqref{eq:cover}. Given any tree for $N^*$, apply Lemma~\ref{lem:round} to the tripods and singleton remaining blocks. We may thus \emph{choose} a labelling on the same tree placing each tripod at one vertex. We do not require the two tripods of a position to stay together.

Call each whole tripod and each token a \emph{unit}. At a recursive node $S$ we have a tree for $(N\res S)^*$ with whole units still co-located individually. The links in $S$ are independent in $N$, so the union of the units spans $(N\res S)^*$ by duality. Every branch contains a unit, since otherwise its exterior spans and~\eqref{eq:local} gives it zero edges. Move individual links down to leaves. With at least two units, split at the end of the maximal common prefix as in Lemma~\ref{lem:binary}. If there are two or more branches, put branches on both sides. If there is only one, put that branch on one side and a stopping unit on the other. Such a unit exists by maximality, since a link cannot stop at an internal vertex. If there are no branches, divide the stopping units into two nonempty sets. Distribute remaining whole units and links there arbitrarily. This works also for rank zero. The deficit construction gives both child trees without separating any unit, so the procedure iterates, passing budget $h-k$ to each child of a cost-$k$ split at budget $h$.

For a node $S$ let $m(S)$ count tripods. In the link forest on all vertices of $T_U,T_V$ with just the links of $S$, mark the vertex of each token in $S$ and both link-tree vertices $x_i,b_i$ of each tripod in $S$. Let $b(S)$ count colors with a mark and $e(S)$ count marked components minus $b(S)$. Contract the forest. Each tripod center joins the apex and both its marked components, and every token joins its component to the apex. Thus the remaining rank counts the tripod centers and marked components, giving
\begin{equation}\label{eq:cone}
 r_N(S)=\#\{\text{links in }S\}+m(S)+b(S)+e(S),
\end{equation}
so $e(S)=0$ iff all marked vertices of each present color are connected by links in $S$.

\begin{lemma}[Tripod bound]\label{lem:tripod}
At any node $S$ of budget $h$ with $m(S)>0$, put $f=h+e(S)$.
Then $m(S)\le 2^{\lfloor f/2\rfloor}$, and at equality for even $f$, $S$ contains no tokens.
\end{lemma}
\begin{proof}
Induct on the number of units, which decreases even when only tokens are split off. For $m(S)=1$ the bound holds, and even equality requires $f=0$. Then $h=e(S)=0$, so $S$ is independent in $N$ and~\eqref{eq:cone} rules out tokens.
For $m(S)\ge2$, take the unit-preserving split $S=A\mathbin{\dot\cup}B$ above and put $k_0=b(A)+b(B)-2$. This is two if both sides have tripods, and otherwise the number of colors marked on the side with tokens and no tripods, at least one.
By~\eqref{eq:cone}, the cost is $k=k_0+e(A)+e(B)-e(S)$. Writing $f_A=h-k+e(A)$ and similarly for $B$,
\begin{equation}\label{eq:coneslack}
 f_A=f-k_0-e(B),\qquad f_B=f-k_0-e(A).
\end{equation}
If both sides have tripods, induction at budgets $\le f-2$ yields $m(S)\le 2^{\lfloor(f-2)/2\rfloor+1}=2^{\lfloor f/2\rfloor}$, with even equality forcing $f_A=f_B=f-2$ and no tokens on either side.
If only one side has tripods, induction gives $m(S)\le2^{\lfloor(f-1)/2\rfloor}$, reaching the asserted upper bound only for odd $f$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cone}]
At the root, $m=2^{t+1}$, $e=0$, and $3P>0$ tokens exist, so Lemma~\ref{lem:tripod} forces $h\ge 2t+3$.
Suppose $h=2t+3$. A node with $2^j$ tripods is \emph{tight} at adjusted budget $2j$ or $2j+1$, called even or odd respectively.
We build a perfect binary tree of clusters down to four tripods per cluster. Each cluster has a designated \emph{entrance} in the split hierarchy with those tripods, tight and of excess zero. An odd entrance also has a token, and all earlier siblings on its path in the split hierarchy have tripods and zero excess. The root satisfies these conditions.

Consider an entrance $S$ with $j\ge3$. At any even tight node, Lemma~\ref{lem:tripod} forbids tokens. Both children therefore have tripods. Equality in that lemma forces exactly $2^{j-1}$ per child, each with adjusted budget $2j-2$ and by~\eqref{eq:coneslack} zero excess. These are the next entrances. No odd case can follow.

At an odd entrance, if all tripods pass to one child $A$, then $f_A\le2j$ by~\eqref{eq:coneslack}, so $f_A=2j$ and $A$ is token-free. The budget equation for $f_A$ controls $e(B)$, and we need no assertion about $e(A)$. Keep $S$, \emph{before} token removal, as this cluster's entrance and use the even rule at $A$ to obtain the two next entrances.

Otherwise both children of the odd entrance have tripods. Each has adjusted budget at most $2j-1$, hence at most $2^{j-1}$ tripods. Thus both attain that count and both budgets are at least $2j-2$. In particular $e(A),e(B)\le1$. A child with a token cannot be at even equality and therefore forces the other child's excess to vanish.

Suppose only $A$ has tokens. Then $e(B)=0$ and $B$ has at least four tripods, hence meets two distinct positions $i_1,i_2$. For each such $i$, the same-color link path from $x_i$ to the mark of the other position must lie in $B$. It uses both links at the first internal vertex $p_i$ of the path from $a_i$ to $x_i$, even for length two. This private vertex is never a tripod mark. Its token $op_i$ cannot be in $B$, or in any earlier sibling, where it would give an isolated marked vertex in addition to marks of both colors from tripods, contradicting zero excess. Thus both tokens are in $A$, giving two such isolated marks there and $e(A)\ge2$, a contradiction.
Both children consequently have tokens, zero excess and adjusted budget $2j-1$. They satisfy the odd entrance invariant, including the condition on earlier siblings. This completes the induction.

After $t-1$ cluster splits along each path there are $2^{t-1}$ disjoint bottom entrances with four tripods each. Give each two demand vertices, both adjacent to the positions represented by its tripods. A set of demands meeting $s$ bottom entrances has size at most $2s$ and at least $2s$ neighbors, since $4s$ distinct tripods use at least $2s$ positions. Hall's theorem gives a matching using all $P$ positions. Indeed if a maximum matching misses a demand, alternately follow unused edges from demands and matched edges back. No unmatched position is reached, so the reached demands outnumber their neighbors, a contradiction. Attach the two matched positions as children of each bottom cluster, making a perfect height-$t$ hierarchy.

For each position in a nonsingleton cluster, at least one of its tripods belongs to the cluster's entrance by nesting. In each color the mark of that tripod is either the selected anchor or the tip of its private path at that anchor. For a cluster mixed for test $T$, take one position in $T$ and one outside it. The unique path in that color's link tree between their marks must go from the test leaf to a different anchor, using the test edge. Zero excess forces that edge into the entrance. Incomparable entrances are disjoint, so all mixed clusters for $T$ form a chain. Thus one hierarchy passes all tests.

\step{Upper bounds $2t+3$ and $2t+4$}
In a perfect height-$t$ hierarchy on positions keep each $G_i$ whole down to leaf $i$. Route each test edge to a leaf as specified below. A cluster denotes the set $S$ of its groups and all edges routed into it. In the link forest of $S$ all private paths of those groups are present, so for each color its marked components are exactly the components containing selected anchors.

At a leaf, any routed test edges are coloops of the restriction in $N$. In each color the star differences are independent even modulo its one selected anchor direction. Thus they cost nothing in the dual. In $G_i$ split off the two tripods together from the path links and three tokens. The tripods have rank four on six edges. The path and tokens have rank $c_i+1$ on $c_i+3$ edges. Their spans meet just in the $x_i$ direction. The split costs one, and both sides have nullity two, so their dual depths are at most two. This gives $\dd\le3$ at the leaf.

For each test start at the root and descend through mixed children while possible, choosing one if both are mixed. Route its edge to any leaf below the last mixed \emph{cluster} reached. If all tests pass, every mixed cluster contains its corresponding edge. For any color with at least two selected anchors, each selected test leaf has its edge to the center since its test is mixed. Hence $e(S)=0$ everywhere, all splits cost two by~\eqref{eq:cone}, and $d\le2t+3$.

For arbitrary outputs we construct a hierarchy in which (P1) at any split at most one test is mixed in both children, and (P2) each root-to-leaf path contains at most one such \emph{divergence}. For a given test the mixed clusters form an ancestor-closed subtree. It has at most one branching vertex. Comparable branchings violate (P2), and two incomparable ones would already branch at their least common ancestor. The test edge is present at all mixed clusters except possibly a chain in the unchosen child of that divergence. Divergences are incomparable by (P2) and each involves just one test by (P1), so no cluster lacks more than one mixed test edge.

When one is missing, its selected leaf is separated from at least one other selected anchor of that color. All remaining selected anchors of that color are connected through the center. Thus $e(S)$ is exactly the number of missing mixed edges, zero or one. At a divergence no earlier omission can persist by (P2), and exactly one child lacks the diverging edge. At any other split a missing edge can continue into at most one child and no new omission arises. Hence the cost $2+e(A)+e(B)-e(S)$ is three at a divergence and at most two elsewhere. Property (P2) and the leaf bound give $d\le2t+4$.

\step{The hierarchy for arbitrary outputs}
Group records into arbitrary $(E,X,Y,Z)$ quartets with $8z_\ell$ blanks each. Use the standard guard placements, putting each guard alone in one half. Every test is constant on that half. Between guards keep the blocks intact, pair by comparison prefix and recursively pair corresponding tagged halves, sharing the slack equally. At each of these whole-block merges, before reaching the base comparisons, the restriction of any test to the current positions meets at most one child. On peeling a guard, the two extended tests restrict on the other half to their earlier versions. This uses the size identities of Section~\ref{sec:planar}, regardless of equality. Thus divergence is possible only inside disjoint base comparisons, each of capacity $128$ after peeling both guards.
Because initial word length $\ell\ge 9>3$, the paired $3$-bit values $i,j\in\{0,\ldots,7\}$ share the same leading bit, so $|i-j|\in\{0,1,2,3\}$.
Pair the runs in code order. If $i=j$, each pair has size $63$ and fits as prefix and suffix with a blank between.
Otherwise put $x=2|i-j|-1\in\{1,3,5\}$. The paired totals are $64+x$ and $62-x$. Move $x$ positions from the larger pair's left run to the opposite half. The first half is filled by two runs. The other holds the smaller pair and the moved piece, totalling $62$, and two blanks. Only the moved run diverges here.

Fill a sub-half of size $32$ from the smaller pair's left run (length at least $33$). The other now has three positive pieces and two blanks. At capacity $C=32,16,8$, if a piece exceeds $C/2$, fill a half from it and continue with the other half. Otherwise if a largest piece has size at least $C/2-2$, put it as a prefix of one half followed by the needed blanks and put the other two as prefix and suffix in the opposite half, with any slack \emph{between} them. None of these operations produces another divergence.
At $C=8$ a largest piece has size two to four. Failure at $32$ or $16$ requires three pieces of size at most $C/2-3$ summing to $C-2$, so each has size at least four. One piece is at most $x$, forcing $x=5$. The four same-first-bit cases then give $(1,24,5)$, $(23,2,5)$, $(9,16,5)$ and $(15,10,5)$ at $32$. The last two finish there, the first two at $16$ with $(1,8,5)$ and $(7,2,5)$.
Hence~(P1)--(P2) hold everywhere, proving $d\le 2t+4$.

\step{NP-completeness and SH exclusion}
Format, simplicity, $2$-connectivity of $H$, and depth $\le k$ (Lemma~\ref{lem:local}) are polynomially verifiable.
Planarity of connected $H$ is certified in polynomial time by cyclic vertex orders: thickening vertices to oriented discs joined by untwisted edge strips along a spanning tree gives one disc ($1$ boundary walk), and each remaining strip increases the walk count by at most~$1$ (equality iff both ends lie on the same boundary walk, letting it split that disc in $S^2$); thus $H$ is planar iff the walk count equals $2-|V(H)|+|E(H)|$.
(If only the matrix $[\,I\mid B^{\mathsf T}\,]$ is supplied, specify the identity columns and vertex order.)
Use threshold $2t+3$. Since $n=12P-2=\Theta(2^{d/2})=\Theta(m\log_2^3(m+2))$ and the graph and dense matrix have polynomial encoding lengths, both SH exclusions follow as in Theorem~\ref{thm:fulltime}. Theorem~\ref{thm:rowtime} gives the matching coefficient $1/2$.
\end{proof}

\subsection{Short dual rows, with and without a primal bound}
The large columns in Theorem~\ref{thm:cone} have a structural cause. Put $j=j_\ell$. Gap positions select two leaves. Each center is used at all $16g\,2^j$ blanks and at some private positions, contributing one or two incidences per use, besides its star edges. There are $32g\,2^j$ private runs of lengths $2$ to $61$. Thus each center has degree
\[
 \Theta(g\,2^j)=\Theta(P/2^{2j})=\Theta(P/\log_2^2 P).
\]
In fact, in any spanning tree of $H+o$ take a tree edge on the path between centers. Its fundamental cut meets each of the edge-disjoint paths between centers through blank gadgets. In a standard representation of $N^*$ the complementary basis is such a spanning tree of $N$. The corresponding nonbasis column of $N^*$ has one entry for each \emph{other} edge of that cut by fundamental circuit duality, so some column has support at least $16g\,2^j-1$. Compare the circuit argument for Corollary~\ref{cor:roundhard}.

\newpage
\begin{theorem}[Two-sided row-support collapse]\label{thm:dualrows}
Let $p\ge 1$.
If $M^*$ admits a representation over some field with at most $p$ nonzeros per row, then a deterministic independence-oracle algorithm for $M$ computes $d=\delta(M)$ and an optimal depth-decomposition in time
\[
 2^{O(pd)}(n+1)^{O(d+1)},
\]
using $(n+1)^{O(d+1)}$ independence queries.
If in addition $M$ itself admits a representation (possibly over a different field, with no connectivity assumption) with at most $s\ge 1$ nonzeros per row, we also obtain the time bound
\[
 2^{O\left(pd+(d+1)^2\log_2(s+1)\right)}(n+1)^{O(1)},
\]
using $2^{O((d+1)^2\log_2(s+1))}(n+1)^{O(1)}$ queries.
Optimization needs neither $p$, $s$, the fields, nor either representation.
At a given threshold $t$, the first bound holds with $t$ in place of $d$ (returning a negative decision on failure) without knowing $p$; for the second threshold bound it suffices to supply $s$.
\end{theorem}
\begin{proof}
The dual of $M_X=M/(E\setm X)$ is $M^*\res X$, preserving dual row support at most $p$. Primal row support can increase. Contracting column one of the matrix with rows $(1,1,1,0,0)$ and $(1,0,0,1,1)$ leaves a four-element parallel class requiring row support four.

Write $M,N=M^*$ for a local subproblem on ground set $E'$.
Choose a representation of $N$ with row support at most $p$ and its compatible dual representation of $M$. For a split $(A,B)$ of $M$ of cost $k$, the dependence space of this representation of $M$ is generated by the rows representing $N$.
Choosing $k$ sparse generators forming a basis modulo dependencies supported within $A$ or within $B$, and letting $(P,Q)$ be their combined support on $(A,B)$, we obtain
\begin{equation}\label{eq:sparsewitness}
 |P|+|Q|\le pk,\qquad \lambda_M(P,Q)=k
\end{equation}
(monotonicity gives $\lambda_M(P,Q)\le k$, and independence of the $k$ generators modulo internal dependencies on $P,Q$ gives $\lambda_M(P,Q)\ge k$).

Now fix any case of Lemma~\ref{lem:free} at cost $k\ge 1$, and form the valid cost-$k$ split $A=L_1\cup J_{\{1,\ldots,b\}}$, $B=L_2$.
For each free group $J_j$, duality and the freedom to move $J_j$ intact to $B$ yield, by~\eqref{eq:groupgain},
\[
 \lambda_M(A\setm J_j,B)=r_N(A)+r_N(B\cup J_j)-r_N(E')-r_N(J_j)=(k+t_j)-(t_j+s_j)=k-s_j.
\]
Thus $\lambda_M(P\setm J_j,Q)\le k-s_j$ by monotonicity. Removing one label lowers connectivity by at most one, so~\eqref{eq:sparsewitness} forces $|P\cap J_j|\ge s_j$. Also $|Q|\ge r_M(Q)\ge \lambda_M(P,Q)=k$.
Since every group has $s_j\ge 1$,
\begin{equation}\label{eq:chargeall}
 \#\{\text{free groups}\}\le \sum_{j=1}^b s_j\le |P|\le pk-|Q|\le (p-1)k,
\end{equation}
holding unconditionally (even on infeasible cases, and vacuously at $p=1$ where $M$ has only loops and coloops).

Run Proposition~\ref{prop:local} with Lemma~\ref{lem:free} and the radius-$t$ exchange table at threshold $t$, enumerating all assignments of the at most $(p-1)k$ free groups.
Split costs telescope to at most $t$ down any path, contributing $2^{O(pt)}$ assignment choices; seeds, four-basis guesses, component steps, and table lookups cost $(n+1)^{O(t+1)}$ time and queries (omitting $pt$ from the query count).
Iterating $t=0,1,\ldots,d$ proves the first assertion (using neither $p$ nor any representation).

For the second assertion, first partition $M$ into connected components using its fundamental graph in polynomial time and $O(n^2)$ queries.
Each component $M_i$ inherits both dual row support $\le p$ and primal row support $\le s$, so Lemma~\ref{lem:coarse-size} bounds $|E(M_i)|\le (4s)^{\delta(M_i)}$.
Applying the first algorithm separately to each component turns $(|E(M_i)|+1)^{O(\delta(M_i)+1)}$ into $2^{O((d+1)^2\log_2(s+1))}$ without knowing $p$ or $s$.
At a threshold $t$ with $s$ supplied, reject if any component has size exceeding $(4s)^t$, and otherwise use the first threshold algorithm on each component. On success identify the roots, as in optimization.
\end{proof}

In particular, for a standard representation $[\,I\mid B\,]$ of row support $s$ and column support $c$, the complementary $[\,-B^{\mathsf T}\mid I\,]$ has row support at most $c+1$. Fixed $s,c$ thus give $2^{O((d+1)^2)}(n+1)^{O(1)}$ time with no connectivity assumption. A column cap in an arbitrary representation would not suffice for this inference. A cycle has incidence column support two, but its rank-one all-parallel dual needs a row supported on the entire cycle.

Nor does an existential dual row bound give short standard columns. Let $M^*$ be graphic on the $k$ by $k$ grid, of incidence row support at most four. Even $M$ has a row bound four, using the oriented bounded face cycles as a cycle-space basis (they are independent by peeling boundary rows of faces and have the required dimension). In any spanning tree walk into a component of more than half the vertices after deleting the current vertex, while possible. No step can reverse, so this ends at a centroid. By the degree bound its largest hanging subtree has size between $(k^2-1)/4$ and $k^2/2$. Its fundamental cut crosses $\Omega(k)$ edges. Indeed either at least $k/8$ rows of the grid are mixed, or there are whole rows on both sides and every column crosses. The preceding dual circuit argument gives unbounded standard column support for $M$.

Support also depends on the chosen basis. A cycle in standard form has a column using every row. In an $m$-spoke wheel ($m\ge3$) the spoke basis has row support three and column support at most two. A rim path of length $m-1$ and one spoke at its \emph{endpoint} give a row with $m+1$ nonzeros and a column with $m$ nonzeros.

With only a dual bound, the first search in Theorem~\ref{thm:dualrows} still has $d$ in the degree of $n$. We can instead run that search on small restrictions, protecting enough labels to control their dual row support.

\begin{theorem}[Dual row support alone]\label{thm:protected}
One deterministic independence-oracle algorithm computes $d$ and an optimal tree for $M$, or at threshold $t$ returns an optimum if $d\le t$ and a negative decision otherwise. Put $u=d$ or $u=t$, respectively. If $M^*$ admits a representation with at most $p\ge1$ nonzeros per row, the time is
\[
         2^{O((u+1)^2(p^2+\log_2(u+2)))}(n+1)^{O(p)}.
\]
Neither task uses $p$, the field or a representation. The algorithm is correct on every finite matroid.
\end{theorem}

See Appendix~\ref{app:protected} for the proof. The degree in $n$ depends on $p$ through a search for witnesses using ranks. For fixed $p$, the time is $2^{O_p((u+1)^2\log_2(u+2))}(n+1)^{O_p(1)}$. In particular the cographic matroid of a subcubic graph has $p\le3$ by incidence. This gives a fixed power saving in $2^d$ on that class, consistent with the cycle-matroid scope of Proposition~\ref{prop:graphSH} on this scale.

\subsection{Questions left by these bounds}\label{sec:open}
The results above leave the following questions undetermined.
\begin{enumerate}
\item \textbf{Minimum hard row cap.} For fixed $q\ge3$, what is the least row cap giving SH coefficient $1/q$ on $(q+1)$-connected inputs with $n\ge2q$ and no column cap? The floor is $q+1$ by Proposition~\ref{prop:sizeq}. With unrestricted entries over $\Q$ or a sufficiently large fixed field, Proposition~\ref{prop:interpolation} narrows the interval to $[q+1,3q]$. For signed matrices over every fixed field we obtain $[q+1,7128q]$ by Remark~\ref{rem:smallcaps}. Can one reach $q+1$ in either model? At $q=2$ the minimum is three by Theorem~\ref{thm:cone}.
\item \textbf{Subleading factor.} For fixed $s\ge3$ without a connectivity requirement, can one replace the divisor $(d+1)^{1+1/\log_2 s}$ in Theorem~\ref{thm:boundedroles} and Corollary~\ref{cor:unknowncap} by $(d+1)^K$ for arbitrary fixed $K$, or by $2^{\Omega(d^\alpha)}$ for some $0<\alpha<1$? The SH exclusion of time $2^{O(2^{(1-\varepsilon)d})}L^{O(1)}$ for fixed $0<\varepsilon<1$ does not settle this.
\item \textbf{Dual row support alone.} Here $M^*$ has row cap $p$ and deletion$^*$-depth $d$~\cite[Theorem~2]{GPP2025}. Theorem~\ref{thm:basic} already gives fixed-parameter tractability in $d$. Can one obtain $2^{\operatorname{poly}(p,d)}(n+1)^{O(1)}$ time with absolute polynomial degrees from an independence oracle, removing the dependence on $p$ in the degree of $n$ in Theorem~\ref{thm:protected}? For $p\le2$, $M$ is a direct sum of loops and parallel classes by the generator argument of Remark~\ref{rem:rankqueries}, so the value is at most one and takes $O(n)$ queries. At $p=3$ the new bound still depends exponentially on a function of $d$. Is polynomial time possible at arbitrary depth, in particular for cographic matroids of subcubic graphs?
\end{enumerate}

\appendix
\section{Tree compression and dual row support}\label{app:basic}
\head{Tree compression}

We first prove Theorem~\ref{thm:basic} using Section~\ref{sec:prelim} and the selection and compression arguments of~\cite[Sections~2--5]{WolffOracle}. We then adapt the compression to preserve short dual rows.

\subsection{Edge assignment and component selection}
Fix $B\subseteq E$ in a matroid $M$ and let $(C_i)_{i\in I}$ be the components of $M/B$, with \emph{private matroids} $M_i=(M/B)\res C_i$, private ranks $p_i=r_{M_i}(C_i)$, and private depths $h_i=\delta(M_i)$.
Write $C_J=\bigcup_{i\in J}C_i$ for $J\subseteq I$.

\begin{lemma}[Edge assignment]\label{lem:colors}
Let $T$ be any depth-decomposition of $N=M\res(B\cup C_R)$ ($R\subseteq I$).
One can mark $p_i$ edges of $T$ for each $i\in R$, pairwise disjointly across $i$, such that contracting all edges unmarked for $i$ and keeping only the labels of $C_i$ yields a depth-decomposition of $M_i$ (keeping just the edges marked for no index similarly realizes $M\res B$).
Whenever $p_i>0$, the marks for $i$ have a unique top edge $a_i$ lying on every root path to $C_i$, whose upper endpoint $u_i$ satisfies
\begin{equation}\label{eq:top}
 \dep_T(u_i)+h_i\le \operatorname{height}(T).
\end{equation}
\end{lemma}
\begin{proof}
The direct sum $D=(M\res B)\oplus\bigoplus_{i\in R}M_i$ has $r(D)=r(N)$ and $r_D(Y)\le r_N(Y)$ for all $Y$ by~\eqref{eq:diminish}, so $T$ is a depth-decomposition of $D$.
Apply Lemma~\ref{lem:pivot} to $D$ and mark an edge for $i$ when its pivot lies in $C_i$; exactly $p_i$ edges are marked for $i$, and in every branch at $v$ the number of marks for $i$ is at most $\nu_{M_i}(X_v\cap C_i)$ by Lemma~\ref{lem:pivot} and rank additivity.
Contracting all edges unmarked for $i$ preserves label sets $X_v\cap C_i$ below surviving edges and satisfies~\eqref{eq:local}.
When $p_i>0$, connectedness of $M_i$ rules out loops, so no surviving label sits at the contracted tree's root. The ranks of the root branches sum to at least $p_i$ and by~\eqref{eq:cover} to at most their total edge count $p_i$. Multiple branches would thus give a nontrivial direct sum. The unique first edge comes from an edge $a_i$ of $T$ on every path to $C_i$, above all other marks for $i$. Its surviving branch has height at least $h_i$, giving~\eqref{eq:top}.
\end{proof}

\begin{corollary}\label{cor:exceptions}
In Lemma~\ref{lem:colors}, let $T$ have height $t$.
\begin{enumerate}
\item If $\dep_T(w)>t-h$, at most $t$ indices $i\in R$ with $h_i\ge h$ satisfy $C_i\cap X_w\ne\varnothing$.
\item If $w,w'$ are incomparable, at most $t$ indices $i\in R$ meet both $X_w$ and $X_{w'}$.
\end{enumerate}
\end{corollary}
\begin{proof}
In~(i), $h>0$, so by~\eqref{eq:top} the unique top mark $a_i$ must lie on the root-to-$w$ path ($\le t$ edges).
In~(ii), any component meeting disjoint $X_w,X_{w'}$ has size $\ge 2$ (hence $p_i>0$) and its $a_i$ must lie on the common prefix of $w$ and $w'$ ($\le t-1$ edges).
\end{proof}

Define the \emph{excess} $\rho(J)=r_M(C_J)-\sum_{i\in J}p_i=\lambda_M(C_J,B)$ for $J\subseteq I$, and set $b=\rho(I)$.
Then $\rho$ is integer-valued, nondecreasing, submodular, with $\rho(\varnothing)=0$; its closure $\cl(J)=\{i\in I : \rho(J\cup\{i\})=\rho(J)\}$ satisfies, whenever $j\in\cl(J)\setm J$, $C_J\subseteq Y$, and $C_j\cap Y=\varnothing$,
\begin{equation}\label{eq:absorb}
 r_M(Y\cup C_j)-r_M(Y)=p_j
\end{equation}
(sandwiched between $C_J$ and $E\setm C_j$ by~\eqref{eq:diminish}).

\begin{lemma}[Ordered selection]\label{lem:select}
Given $G\subseteq I$ and the private depths $h_i$, one can choose $L\subseteq G$ of size at most $2^b-1$ in $2^{O(b)}(|E|+1)^{O(1)}$ independence-oracle time such that for every pair of closed sets $P,Q\subseteq I$ and every $i\in G$,
\begin{equation}\label{eq:pair}
 i\notin P\cup Q\quad\Longrightarrow\quad \exists\,j\in L\setm(P\cup Q)\text{ with }h_j\ge h_i,
\end{equation}
and for every $X\subseteq L$,
\begin{equation}\label{eq:four}
 \sum_{i\in X} 4^{\rho(\{i\})}\le 2\cdot 4^{\rho(X)}.
\end{equation}
\end{lemma}
\begin{proof}
Initialize $L=\varnothing$ and scan $G$ in nonincreasing order of $h_i$.
Accept $i$ into $L$ iff two closed sets $P,Q$ missing $i$ cover all earlier acceptances.
This directly guarantees~\eqref{eq:pair}.
To test acceptance (adapting the flat-covering branching of~\cite[Proposition~3.1]{KO2026}), branch from $(J,K)=(\varnothing,\varnothing)$: abandon if $i\in\cl(J)\cup\cl(K)$, succeed if $\cl(J)\cup\cl(K)$ covers all earlier acceptances, else pick an uncovered earlier acceptance $x$ and branch to $(J\cup\{x\},K)$ and $(J,K\cup\{x\})$.
If witnessing closed sets containing $J,K$ respectively exist, one of them contains $x$, so at least one branch preserves a witness. Conversely a successful pair of closures is a witness. Every step strictly increases $\rho(J)+\rho(K)\le 2b$, yielding at most $2\cdot 4^b$ nodes per test.

For any nonempty $X\subseteq L$, let $i$ be its last accepted element and $P,Q$ its witnessing closed sets; then $X\cap P$ and $X\cap Q$ cover $X\setm\{i\}$ and each has excess strictly below $\rho(X)$ (since adding $i$ raises excess).
An index of zero excess belongs to every closed set and is never accepted. Induction on $\rho(X)$ now gives $|X|\le 1+2(2^{\rho(X)-1}-1)=2^{\rho(X)}-1$ and $\sum_{j\in X}4^{\rho(\{j\})}\le 4^{\rho(X)}+2\cdot(2\cdot 4^{\rho(X)-1})=2\cdot 4^{\rho(X)}$.
\end{proof}

\subsection{Restoration, compression, and basis release}
Fix a nonnegative integer height bound $H$.
Run Lemma~\ref{lem:select} for $H+1$ disjoint rounds, taking $G=I$ initially and removing each selected layer from $G$ before the next round. Keep $\rho$ and closure on the original $I$ throughout. Let $R$ be the union of the layers together with one index maximizing $h_i$ over $I$ (if $I\ne\varnothing$), and put $N=M\res(B\cup C_R)$.

\begin{theorem}[Restoration]\label{thm:restore}
Every depth-decomposition $T$ of $N$ of height $t\le H$ extends to one of $M$ of the same height (keeping all old paths and label endpoints), constructible in polynomial time given optimal private trees for the omitted components.
\end{theorem}
\begin{proof}
For each nonroot vertex $w$ of $T$, put $A_w=\{i\in R : C_i\cap X_w=\varnothing\}$.
Call $w$ \emph{required} for an omitted $j\notin R$ if $j\notin\cl(A_w)$.
The retained maximum gives $h_j\le t$ by Lemma~\ref{lem:colors}, and by~\eqref{eq:pair} across the $H+1$ disjoint layers, any two closed sets missing $j$ miss at least $H+1>t$ retained indices of depth at least $h_j$.
By Corollary~\ref{cor:exceptions}(i) applied to two copies of $\cl(A_w)$, every required $w$ has $\dep_T(w)\le t-h_j$; by Corollary~\ref{cor:exceptions}(ii) applied to $\cl(A_w),\cl(A_{w'})$, no two incomparable vertices are both required.

Thus all vertices required for $j$ lie on a single root path of depth at most $t-h_j$.
Identify the root of an optimal tree for $M_j$ with the deepest vertex required for $j$ (or the root of $T$ if none), using fresh edges for distinct $j$.
The total number of edges becomes $r(N)+\sum_{j\notin R}p_j=r(M)$, and height remains $t$.
For any old edge entering $w$, letting $J$ index omitted components attached at or below $w$, every other omitted $j$ lies in $\cl(A_w)$ and raises exterior rank by exactly $p_j$ via~\eqref{eq:absorb}; hence capacity increases by $\sum_{j\in J}p_j$, matching the added branch edges.
Fresh edges for $j$ have $B$ and all other components in their exterior, inheriting~\eqref{eq:local} from $M_j$.
Lemma~\ref{lem:local} completes the proof.
\end{proof}

Now fix an ambient matroid $M$ on $E$ with a depth-decomposition of height at most $H$.
Build a hierarchy starting at side $X=E$ with budget $h=H$: at a \emph{side} $X$, branch to all components $C$ of $M_X=M/(E\setm X)$ at budget $h$ (splitting trees via Lemma~\ref{lem:colors} with empty exterior); at a nonsingleton \emph{component} $C$, split via Lemma~\ref{lem:binary} into two sides at budget $h-k$ ($k\ge 1$).
By~\eqref{eq:boundary-cost}, every node satisfies
\begin{equation}\label{eq:potential}
 \beta(X)\le H-h.
\end{equation}
Set
\begin{equation}\label{eq:bounds}
 a=2H+3,\qquad K_0=8a,\qquad S(H)=aK_0^H,
\end{equation}
and at each side $X$ test the weighted condition
\begin{equation}\label{eq:reduce}
 \sum_{C\text{ component of }M_X} 4^{\beta(C)}\le a\,4^{\beta(X)}.
\end{equation}

\begin{lemma}\label{lem:weighted}
Applying the $(H+1)$-layer selection of Theorem~\ref{thm:restore} to the components of $M_X$ (with $B=E\setm X$) leaves retained components satisfying~\eqref{eq:reduce} with the original weights.
\end{lemma}
\begin{proof}
Here $\rho(\{i\})=\beta(C_i)$ and total excess is $\beta(X)$.
Each of the $H+1$ layers contributes at most $2\cdot 4^{\beta(X)}$ by~\eqref{eq:four}, and the maximum-depth survivor adds at most $4^{\beta(X)}$, totaling at most $(2H+3)4^{\beta(X)}=a\,4^{\beta(X)}$.
\end{proof}

\begin{lemma}\label{lem:smallside}
If~\eqref{eq:reduce} holds at every side in the subtree of a node of budget $h$, then $|X|\le a K_0^h 4^{\beta(X)}$ at a side $X$ and $|C|\le K_0^h 4^{\beta(C)}$ at a component $C$.
\end{lemma}
\begin{proof}
Induct bottom-up.
Singletons satisfy $1\le K_0^h 4^{\beta(C)}$.
At a side $X$, summing component bounds and applying~\eqref{eq:reduce} gives $|X|\le K_0^h\sum_C 4^{\beta(C)}\le a K_0^h 4^{\beta(X)}$.
At a nonsingleton component $C$ split at cost $k\ge 1$, \eqref{eq:boundary-cost} gives $|C|\le 2a K_0^{h-k}4^{\beta(C)+k}\le K_0^h 4^{\beta(C)}$ since $2a\cdot 4^k\le (8a)^k=K_0^k$.
\end{proof}

\begin{proposition}[Compression]\label{prop:compress}
Given a depth-decomposition of height at most $H$ for $M$ on $n$ elements, one can compute an optimal depth-decomposition of $M$ in deterministic independence-oracle time $2^{O(2^H)}(n+1)^{O(1)}$.
\end{proposition}
\begin{proof}
Form the hierarchy.
While $|E|>S(H)$, descend from the root to any child violating Lemma~\ref{lem:smallside}'s size bound until all immediate children satisfy their bounds. The local inequalities in that proof rule out stopping at a component or a side satisfying~\eqref{eq:reduce}. Thus we stop at a side $X$ failing~\eqref{eq:reduce} whose component children each have size $|C|\le K_0^h 4^{\beta(C)}\le K_0^h 4^{H-h}\le K_0^H\le S(H)$ by~\eqref{eq:potential}.
Solve each $M_C$ up to threshold $H$ using Proposition~\ref{prop:local} in time $2^{O(2^H)}(S(H)+1)^{O(H+1)}=2^{O(2^H)}$ (since $S(H)=2^{O((H+1)\log(H+2))}$), apart from polynomial overhead in $n$ to implement minor queries against the original oracle.
Apply Lemma~\ref{lem:weighted}, omitting at least one component, record the reduction and omitted optimal private trees, delete the omitted labels one by one from the height-$\le H$ tree (Section~\ref{sec:prelim}), and rebuild the hierarchy.
After at most $n$ strict reductions, $|E|\le S(H)$; solve the final restriction by Proposition~\ref{prop:local} and lift in reverse order via Theorem~\ref{thm:restore}, yielding an optimal tree of $M$ (by minor monotonicity and lifting).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:basic}]
Following iterative compression~\cite[proof of Theorem~1.1]{NPS2022}, choose a basis $e_1,\ldots,e_r$ of $M$ and put $N_i=M/\{e_1,\ldots,e_i\}$.
Start with the one-vertex tree for $N_r$ ($r(N_r)=0$).
For $i=r,r-1,\ldots,1$: prepend one edge above the current optimal tree for $N_i$ and place $e_i$ at the old root, obtaining a valid tree for $N_{i-1}$ of height $H\le \delta(N_i)+1\le d+1$ by~\eqref{eq:step}, and optimize $N_{i-1}$ via Proposition~\ref{prop:compress} in time $2^{O(2^H)}(n+1)^{O(1)}$.
This computes $d$ and an optimal tree for $M=N_0$ in time $2^{O(2^d)}(n+1)^{O(1)}$.

At a given integer threshold $t\ge 0$ (capped at $r$), stop at the first $N_{i-1}$ whose optimum exceeds $t$ (keeping $H\le t+1$ throughout).
On failure, if $t=0$ return a single nonloop. For $t\ge1$ start with $M$ and scan the ground set once, deleting or contracting each element $e$ whenever the resulting minor still exceeds $t$ (at most $2n$ calls to the decision procedure just described, without recursive obstruction extraction).
Whenever neither deletion nor contraction of $e$ exceeds $t$, minor monotonicity and commutation ensure that property persists after all subsequent operations elsewhere, leaving a minor-minimal obstruction (excluded minor) of depth greater than $t$.
\end{proof}

\subsection{Protecting cut witnesses for the dual row bound}\label{app:protected}
\head{Compression with a dual row bound}

Deleting a label contracts it in the dual, which can destroy a row bound. The protected restriction of~\cite[Proposition~4.3 and Lemma~4.5]{WolffOracle} preserves one prescribed boundary across rebuilds and works for all compatible matroids. Here we protect cut witnesses for all sides in one hierarchy. We replace deleted contributions simultaneously in the \emph{original} representation to avoid compounding losses of sparsity.

\begin{proof}[Proof of Theorem~\ref{thm:protected}]
As in Proposition~\ref{prop:compress}, start with a matroid $M$ on $E$ and a tree of height at most $H$. Build the hierarchy of~\eqref{eq:potential} just once, distinguishing side and component nodes even when they have the same labels. All ranks, private problems $M_X=M/(E\setm X)$ and excesses used to plan deletions refer to this fixed $M$.

\step{Witnesses}
For each side $X$ put $B=E\setm X$. Starting at $W=\varnothing$, while $\lambda_M(W,B)<\beta(X)$, scan nonempty $Y\subseteq X\setm W$ in increasing order of size until
\[
              \lambda_M(W\cup Y,B)>\lambda_M(W,B).
\]
Add $Y$ to $W$ and \emph{restart at size one}. The full remainder always suffices. Fix the final $W_X=W$ for every side before any pruning.

For the analysis take columns $c_e$ representing $M$ compatibly with the sparse representation of $M^*$. Write $[X]$ for their span on $X$. The dependence space $V$ is generated by vectors of support at most $p$, and the map
\[
       V\longrightarrow D_X=[X]\cap[B],\qquad
       v\longmapsto \sum_{e\in X}v_e c_e
\]
is onto, by subtracting expressions for a common vector on the two sides. Until $[W]\cap[B]=D_X$, some generator maps outside $[W]\cap[B]$. Its as yet unused labels in $X$ suffice for an increase. Thus no scan passes size $p$, and at most $\beta(X)$ increases give
\[
        D_X\subseteq[W_X],\qquad |W_X|\le p\,\beta(X)\le pH.
\]
Only the rank scans are performed. With a sparse dual matrix in hand one could instead take the supports in $X$ of rows whose images form a basis of $D_X$.

\step{One plan in postorder}
At a side $X$ let $C_i$ be the components of $M_X$, with private ranks $p_i$ and optimal heights $h_i$ as in Theorem~\ref{thm:restore}. Keep its $H+1$ disjoint layers and a maximum-height child if there is one. Also keep every child meeting $W_Y$ for any side $Y$ on the path to $X$, including $X$. Denote all retained indices by $R_X$. At a retained nonsingleton component keep both sides of its split. Thus every witness of a processed side survives all subsequent deletions below it.

Compute optimal private trees at component nodes and selections at side nodes in postorder. Singletons are immediate. To solve a nonsingleton component $C$, start afresh with $M_C$ and apply the already computed selections strictly below $C$, this time \emph{top down}, skipping deleted subtrees. Solve the resulting restriction $M_C\res Z$ by the first algorithm of Theorem~\ref{thm:dualrows} and undo the deletions in reverse order using the stored private trees. This gives $h_C$ and its tree before the parent side makes its selection. At the root side simply identify the roots of the optimal component trees.

\step{Why the plan still permits restoration}
Write $\cl_X$ for closure in the original excess at $X$. Every omitted $j$ is in the closure of each layer, by taking both closed sets in~\eqref{eq:pair} equal to that layer's closure. Thus $j\in\cl_X(R_X\setm\{i\})$ for \emph{any} retained $i$, since one layer avoids $i$ when $H\ge1$. At $H=0$ the total excess is zero by~\eqref{eq:potential}.

Fix a side $U$ reached in the solve for $C$. Until then, let $E'$ be the surviving labels in $C$. For the exterior $D=(E\setm C)\cup(E'\setm U)$, including the initially contracted labels, we maintain
\[
 r_M(D\cup S)-r_M(D)=r_M((E\setm U)\cup S)-r_M(E\setm U)
 \qquad(S\subseteq U).
\]
Initially $D=E\setm U$. For each earlier batch removed at $X$, either $U\cap X=\varnothing$ or $U$ lies in a retained child $C_i$. The retained children are intact \emph{at that instant}, so just afterwards $D$ contains $C_J$ for $J=R_X$ or $J=R_X\setm\{i\}$, respectively. By~\eqref{eq:absorb}, adding the omitted children back one by one raises both ranks on the left by $\sum_{j\notin R_X}p_j$, preserving their difference.

Consequently at $U$ the current matroid $M'$ on $E'$ has the original private components, ranks and depths after contracting $E'\setm U$. Even absorption with the \emph{original} closure holds. For $j\in\cl_U(J)\setm J$ and $C_J\subseteq Y\subseteq E'\setm C_j$, diminishing returns give
\[
 p_j=\nu_{M'}(C_j)
 \le r_{M'}(Y\cup C_j)-r_{M'}(Y)
 \le r_M(C_J\cup C_j)-r_M(C_J)=p_j,
\]
where the middle difference equals the rank gain in $M$ over $Y\cup(E\setm C)$. In the proof of Theorem~\ref{thm:restore} define required vertices using $\cl_U$. Every pair of original closed sets missing $j$ still misses a witness of height at least $h_j$ in each layer by~\eqref{eq:pair}. Apply Corollary~\ref{cor:exceptions} in $M'$ with exterior $E'\setm U$ and retained set $R_U$. It gives the same path and depth constraints, and the displayed equality supplies all exterior increments. Each step thus lifts any tree of height at most $H$ without increasing height. Since $M_C\res Z$ is a minor, lifting its optimum recovers an optimum for $M_C$.

\step{Sparsity after all deletions}
The children $C_j$ actually deleted at the various sides $X$ partition $C\setm Z$. For $v\in V$ each contribution $\sum_{e\in C_j}v_ec_e$ belongs to $D_X$. Indeed modulo $[E\setm X]$ the relation vanishes separately on each component of $M_X$ by directness. Choose a linear map expressing vectors of $D_X$ on $W_X$ by fixing expressions for a basis. Since $W_X\subseteq Z$, we can replace every deleted contribution simultaneously.

Specifically, retain $v$ on $Z$, \emph{add} these coefficient vectors on the respective $W_X$, and drop the exterior $E\setm C$ in the quotient by $[E\setm C]$. This maps $V$ linearly onto the dependence space of $M_C\res Z$. Every relation there extends using only $Z$ and $E\setm C$, so it needs no replacements. Each sparse generator meets at most $p$ deleted children, each replaced on at most $pH$ surviving labels. The images span, giving a dual row cap $p'=p+p^2H$ for the reduced problem.

\step{Size and cost}
There are at most $H+1$ sides per path since component splits have positive cost. Put $a=2H+3+(H+1)pH$. At each side the extra children number at most $(H+1)pH$ and each has $\beta(C_i)\le\beta(X)$. Lemma~\ref{lem:weighted} therefore gives~\eqref{eq:reduce} with this $a$ for the retained children. Counting surviving singleton leaves in the induction of Lemma~\ref{lem:smallside} gives bounds $a(8a)^h4^{\beta(X)}$ at a side and $(8a)^h4^{\beta(C)}$ at a component. Thus $|Z|\le K=a(8a)^H$ at every start by~\eqref{eq:potential}.

There are $O(n+1)$ nodes, since each nonsingleton component splits into two nonempty sides and the leaves are singletons. Witness scans cost $(n+1)^{O(p)}$ in total, with at most $n$ increases per side. Selections cost $2^{O(H)}(n+1)^{O(1)}$. Rebuilding each restriction and lifting separately takes polynomial overhead. Every reduced problem has depth at most $H$ by minor monotonicity, and $\log_2(K+1)=O((H+1)(\log_2(H+2)+\log_2(p+1)))$. Apart from polynomial factors for minor access and the number of solves, the logarithm of the time for Theorem~\ref{thm:dualrows} is at most
\[
 O\bigl(p'H+(H+1)\log_2(K+1)\bigr)
 = O\bigl((H+1)^2(p^2+\log_2(H+2))\bigr).
\]
Finally use the basis release in the proof of Theorem~\ref{thm:basic}. Each new ambient matroid is a contraction of the input, preserving the dual row cap by restriction. There are at most $n$ releases with $H\le u+1$, stopping at the first failed threshold test. The row promise bounds only the work, since the scan always terminates, restoration uses ranks alone and the first search in Theorem~\ref{thm:dualrows} enumerates every assignment.
\end{proof}

\section{Modular converse: SH equivalences for dense matrices}\label{app:dense-sh}
\head{SH equivalences for dense matrices}

Proposition~\ref{prop:graphSH} gives the equivalences in $n$ with graphs as input. Here the input is a matrix alone. The verifier below applies at every threshold, but the two equivalences use different depth or size promises. No proof in the main text or Appendix~\ref{app:basic} uses this appendix.

\begin{theorem}[Dense-matrix 3-SAT verifier]\label{thm:matrixsat}
Consider a dense matrix on $n\ge1$ columns with input bit length $L$, over $\Q$, a fixed finite field, or an input finite field of $b$-bit order specified by a binary prime $\pi$ and a dense coefficient list of an irreducible polynomial of degree $D$. Use binary numerator-denominator or polynomial-basis encodings as appropriate. Valid field descriptions are promised. Put $b=1$ in the first two cases. In the third, even with variable-length residues, $D,\log_2\pi=O(L)$, so $b=1+\lfloor D\log_2\pi\rfloor=O(L^2)$.
At any threshold $0\le t\le n$, one can deterministically construct in bit time $(n+1)^{O(t+1)}L^{O(1)}$ an equivalent \textnormal{\textsc{3-Sat}} formula with at most
\[
 n\bigl((t+1)(\log_2(n+2)+\log_2(L+2)+b)\bigr)^{O(1)}
\]
clauses.
Every satisfying assignment encodes a valid depth-decomposition of height at most $t$ for the original matrix, every valid tree of height at most $t$ occurs up to vertex numbering, and one can recover a tree by fixing certificate bits.
\end{theorem}

Preprocessing can pad residues to $\lceil\log_2\pi\rceil$ bits, using $O(b)$ bits per field element and for the defining polynomial, in polynomial time in $L$. The preprocessing time can exceed the formula size. In particular, we will keep the original dense matrix out of the verification trace.

\subsection{Balanced splits and shallow preconditioning}

\begin{lemma}[Prescribed-size splits]\label{lem:balance}
With an independence oracle on $m\ge 2$ elements, for an integer $k\ge0$ one can find a split of any prescribed nontrivial side size and cost exactly $k$, or report that none exists, in time $(m+1)^{O(k+1)}$.
In particular, one can require both sides to have size at most $2m/3$.
\end{lemma}
\begin{proof}
At cost $k=0$, find the components via the fundamental graph. A side is a union of components, so subset-sum dynamic programming on their sizes through $m$ takes $O(m^2)$ Boolean updates.
For $k>0$, fix a basis $D$ of $M$ and enumerate all $k$-subsets of $E\setm D$ (empty if $|E\setm D|<k$); as in the first paragraph of Lemma~\ref{lem:seed} (which uses no size bound and no connectedness assumption), every cost-$k$ split arises from some $k$-subset whose fundamental-circuit union $S$ has nullity $k$ and splits into independent parts spanning $R=(M\res S)^*$.
Put $N=M^*$ and $T=E\setm S$. Guess disjoint bases $B_1,B_2$ of $R$ and run the two greedy passes and implication propagation of Lemma~\ref{lem:free}. The proof of~\eqref{eq:forces} and the argument in $N/(T\setm C)$ for agreement on unmarked labels use only component bases and rank preservation on the closures of $B_i$. They do not need connectedness or the conclusion of Lemma~\ref{lem:free}(ii). A loop of $N\res T$ or coloop of $N$ in $T$ has empty requirements. A coloop of $N\res T$ alone can have requirements and receives the usual tests. For instance with $N=U_{2,4}$ and a three-element circuit seed in the self-dual matroid, the unique element of $T$ is such a coloop and $U_{Ti}=S\setm B_i$.

Keep \emph{every} unfixed component $C$ of $N\res T$ with empty unmarked requirement set $U_C=\varnothing$ as its own independent choice. Its side can affect the prescribed size even though it leaves the residual matroid unchanged.
Then \emph{every} cost-$k$ completion in the case is represented as a choice of sides for the joined groups and empty-requirement components.
Scan these independent group sizes once by dynamic programming to find all achievable subset sums added to $|L_1|$, storing witnesses.
Enumerating the $k$-subset and four bases takes $(m+1)^{O(k)}$ guesses with polynomial work per guess.
(Since $\lceil m/3\rceil\le \lfloor 2m/3\rfloor$ for all $m\ge 2$, checking sizes in $[m/3,2m/3]$ finds a balanced split iff one exists.)
\end{proof}

\pagebreak[3]
\begin{lemma}[Shallow preconditioning]\label{lem:precondition}
At threshold $t\ge 0$ on $n\ge 1$ elements, one can deterministically in $(n+1)^{O(t+1)}$ independence-oracle time either certify $\delta(M)>t$ or output a depth-decomposition of height at most
\[
 H=1+t\lceil\log_{3/2}(n+1)\rceil.
\]
\end{lemma}
\begin{proof}
At a current minor $M'$ on $m\ge 2$ elements, search for a split of cost at most $t$ with both sides of size at most $2m/3$ using Lemma~\ref{lem:balance}.
If $\delta(M')\le t$, such a split exists: take an optimal binary split hierarchy (Lemma~\ref{lem:binary}) down to singletons, where every node has connectivity at most $t$ to its complement by~\eqref{eq:boundary-cost}, and descend to the larger child until first reaching size at most $2m/3$ (which then exceeds $m/3$, including at $m=2$).
Recurse on the two contracted children $M'/B$ and $M'/A$ with the same threshold $t$ (stopping at singletons, of height at most~$1$).
Any failure certifies $\delta(M)>t$ by minor monotonicity. Success provides a preconditioner and need not certify $\delta(M)\le t$.
On success, any root-to-leaf path making $r\ge 1$ divisions satisfies $2\le (2/3)^{r-1}n$, hence $r<\log_{3/2}(n+1)\le\lceil\log_{3/2}(n+1)\rceil$.
Recombining by Lemma~\ref{lem:binary} costs at most $t$ per level plus at most~$1$ at singletons, giving height at most $H$ across fewer than $2n$ recursion nodes.
\end{proof}

\begin{remark}[Balanced edges in bounded branch-width]\label{rem:balanced-bw}
A subcubic branch-decomposition of raw width at most $w$ implies $\delta(M)\le1+w\lceil\log_{3/2}(n+1)\rceil=O_w(\log_2(n+2))$. Indeed, for a minor on $m\ge2$ labels weight just its leaves by one, giving all others weight zero. Orient an edge toward a side of weight $>2m/3$ if there is one. If all edges were oriented there would be a sink. At a leaf its weight is at most one, and at an internal sink the at most three opposite sides would each have weight $<m/3$, both impossible. Thus there is a balanced edge. Restrict its cut to the minor, of cost at most $w$ by minor monotonicity of cut values. The recursion of Lemma~\ref{lem:precondition} at $t=w$ therefore always succeeds, even without a supplied cut tree. Compare the logarithmic bound for vertex ranking on graphs of bounded treewidth~\cite{BDJKKMT1998}.
\end{remark}

\subsection{Short-prime reduction and dynamic path-subspace ranks}

\begin{lemma}[Short-prime reduction]\label{lem:shortprime}
Given a rational matrix of bit length $L$ on $n\ge1$ columns and $0\le t\le n$, one can deterministically construct in $(n+1)^{O(t+1)}L^{O(1)}$ bit time a matrix over a prime field with exactly the same labelled depth-decompositions of height at most $t$. The prime has $O\bigl((t+1)\log_2(n+2)+\log_2(L+2)\bigr)$ bits.
\end{lemma}
\begin{proof}
Select a row basis and put a column basis $D_0$ into identity form $[\,I_r\mid A'\,]$ by fraction-free Gaussian elimination~\cite{Bareiss1968} (determinant-ratio Schur complements). Clearing denominators row by row shows every entry of $A'$ and every square minor of $A'$ of order at most $t$ has polynomial bit length in $n+L$.
List the reduced denominators of all entries of $A'$ and the nonzero reduced numerators of all its square minors of orders $1\le j\le t$. Minor denominators have no additional prime factors, since each determinant is an integer polynomial in the entries.
Their total bit length satisfies $B\le (n+1)^{O(t+1)}L^{O(1)}$, so at most $B$ primes divide their product.
For every integer $k\ge1$, $\binom{2k}{k}\ge2^k$. In its prime factorization, the exponent of $p$ is a sum of terms $\lfloor 2k/p^j\rfloor-2\lfloor k/p^j\rfloor\in\{0,1\}$ over $1\le j\le\lfloor\log_p(2k)\rfloor$ by Legendre's formula. Thus each prime power contributes at most $2k$, giving at least $k/\log_2(2k)$ primes through $2k$.
With $k=16(B+2)^2$, we have $\log_2(2k)=5+2\log_2(B+2)\le B+8$ (as $2\log_2 x\le x+1$ for all $x\ge 2$), so $B\log_2(2k)<16(B+2)^2=k$ for all $B\ge 0$.
Enumerating integers up to $2k$ with trial division finds a valid prime $p\le 32(B+2)^2$ in $(B+2)^{O(1)}$ bit time, with $\log_2 p=O\bigl((t+1)\log_2(n+2)+\log_2(L+2)\bigr)$.

Reducing $[\,I_r\mid A'\,]$ modulo $p$ preserves $D_0$ as a basis and preserves the nonvanishing of every order-$\le t$ minor of $A'$, hence preserves the exact radius-$t$ exchange table at $D_0$ (expanding determinants along the unchanged identity columns).
By Lemma~\ref{lem:table}, the two matrices have the exact same valid depth-decompositions of height at most $t$ (larger minors need not be preserved).
\end{proof}

\begin{example}[A rank that need not survive]\label{ex:lost-rank}
Over $\Q$, take $[\,I_4\mid e_1+e_2,\,e_2+e_3,\,e_3+e_4,\,e_4-e_1\,]$.
The four extra columns have determinant $2$ (dropping from rank~$4$ over $\Q$ to rank~$3$ over $\F_2$), whereas their bipartite support graph is an $8$-cycle, so every proper square submatrix has at most one nonzero Leibniz term ($\in\{-1,0,1\}$).
Thus all height-$3$ trees agree over $\Q$ and $\F_2$ (a height-$3$ tree exists with two common edges and leaves $\{2,5,6\}$ and $\{1,3,4,7,8\}$, each of rank~$3$; the $5$-circuit $\{1,4,5,6,7\}$ rules out height~$2$).
\end{example}

\begin{lemma}[Dynamic active-column rank]\label{lem:activerank}
Given a matrix over $\F$ with a row forest of height at most $H$ on at most $n$ rows (each column stored in its path coordinates), one can maintain the rank of an active subset of its $n$ columns (initially empty) in $(H+1)^{O(1)}\log_2(n+2)$ field operations and logarithmic-word index operations per insertion or removal, after $n(H+1)^{O(1)}\log_2(n+2)$ initialization operations.
\end{lemma}
\begin{proof}
Add a root $\rho$ with empty coordinate space $P_\rho=\{0\}$, assign each nonzero column to its deepest supporting row (zero columns to $\rho$), and for each vertex $v$ let $P_v$ be the span of the coordinates on the root-to-$v$ path ($\dim P_v\le H$), and $V_v$ the span of active columns assigned at or below $v$.
At each nonroot $v$ with parent $u$, store $L_v=V_v\cap P_u$ and $b_v=\dim V_v-\dim L_v$ (at $\rho$, $b_\rho=\dim V_\rho$ is the desired rank).

At $v$, let $A\subseteq P_v$ be the span of the local active columns together with the spaces $L_w$ from children $w$ of $v$.
Because descendant coordinates outside $P_v$ are pairwise disjoint across distinct children $w$, any cancellation of descendant coordinates must occur separately inside each child, yielding
\[
 V_v\cap P_v=A,\qquad \dim V_v=\dim A+\sum_{w\text{ child of }v} b_w.
\]
Eliminating coordinate $v$ from $A$ computes $L_v=A\cap P_u$ and $b_v=(\dim A-\dim L_v)+\sum_w b_w$.
At each vertex $v$, store the local columns and child spaces $L_w$ at the leaves of a static balanced binary tree of subspace sums (total $\le 2n$ leaves across all vertices; inactive columns contribute $\{0\}$).
Each merge uses Gaussian elimination on bases of dimension at most $H$. Also maintain $\sum_w b_w$ at $v$ by adding the difference when a child changes. At the root the child sum gives $b_\rho$ since $P_\rho=0$. Thus even at high degree one toggle updates only $O(\log_2(n+2))$ nodes of a balanced tree and one scalar sum at each of at most $H+1$ vertices. Each update uses $(H+1)^{O(1)}$ operations. Building the trees once and initializing the empty state gives the stated preprocessing bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matrixsat}]
If $r=0$, emit the empty conjunction with the unique zero-edge tree understood. If $r>0$ and $t=0$, emit a fixed contradiction.
Over $\Q$, apply Lemma~\ref{lem:shortprime}; work henceforth over the resulting finite field $\F$ whose element bit length is $b'=O\bigl((t+1)\log_2(n+2)+\log_2(L+2)+b\bigr)$, where each field operation takes $(b'+1)^{O(1)}$ bit operations (using ordinary division and the Euclidean algorithm in prime fields, and polynomial-basis reduction and polynomial Euclidean inversion in extensions of degree $\le b$).
Run Lemma~\ref{lem:precondition} over $\F$ in $(n+1)^{O(t+1)}L^{O(1)}$ bit time: on failure, emit a fixed contradictory formula; on success, apply Proposition~\ref{prop:matrix} to obtain a row basis with a row forest of height at most $H=O((t+1)\log_2(n+2))$ on $r\le n$ rows, storing the matrix in $O(n(H+1))$ path-coordinate entries (noting the height-$H$ tree need not be valid over $\Q$).

Give the verifier only the compact path coordinates, row forest, finite-field description, dimensions and threshold as fixed input. Guess the parent and endpoint indices as in Proposition~\ref{prop:graphSH}. Validate ranges before indirect access, and compute depths and branch sizes by forward and reverse scans of the numbered vertices. Check the height bound \emph{before} listing branch sets $X_v$. Walking up from each endpoint to the root now lists at most $nt$ incidences in total.
Activate all $n$ columns in Lemma~\ref{lem:activerank}; for each $v=1,\ldots,r$, remove $X_v$, read $r(E\setm X_v)$, check~\eqref{eq:local}, and restore $X_v$.
There are at most $n+2nt$ toggles. Including initialization and input and certificate writes, take a worst-case bound
\[
 T=n\bigl((t+1)(\log_2(n+2)+\log_2(L+2)+b)\bigr)^{O(1)}
\]
on operations on $O(\log_2(T+2))$-bit words, splitting long field elements across words and allowing polynomial bit cost per field operation. This covers malformed guesses too by early rejection. The trace construction of Proposition~\ref{prop:graphSH} costs $T\log_2^{O(1)}(T+2)$ clauses, absorbed in the stated bound. Its gates and indices can be written within the preprocessing allowance. All trees of height at most $t$ transfer both ways by Lemma~\ref{lem:shortprime} in the rational case. Only the guessed parent and endpoint bits need to be fixed to recover a witness.
\end{proof}

\subsection{Full SH equivalences on dense matrices}
For the two corollaries take $n\ge1$ and use the following formats, with fixed bounds on the indicated bit lengths. Allow any fixed finite field, rationals with polynomial or even $2^{\log^{O(1)}(n+2)}$ bits per entry, or input finite fields as in Theorem~\ref{thm:matrixsat} with $b=\log^{O(1)}(n+2)$. Use bounds large enough to encode the signed hard inputs (a fixed small prime field suffices in the input-field format).
First select at most $n$ independent \emph{original} rows spanning the row space, in $L^{O(1)}$ bit time. Re-encode this submatrix and its field data compactly. Then $\log_2(L'+2)$ and $b$ are polylogarithmic in $n$ for the new length $L'$, even with arbitrarily many redundant input rows. All final polynomial factors use the original length $L$.

For both corollaries, the following $(q+1)$-connected hard families are available at fixed $q\ge2$. List caps in the order row support, column support, raw width. Corollary~\ref{cor:roundhard} and Remark~\ref{rem:smallcaps} give $(19680q,42q,41q)$ and $(7128q,34q,33q)$ in all three formats. At $q=2$ we also have $(6,4,4)$ and the standard TU family of Theorem~\ref{thm:cone} with exact row support three, no column cap and raw width at most three. Proposition~\ref{prop:interpolation} adds $(3q,2q,2q)$ over $\Q$ with room for its fixed integers, over fixed finite fields of order at least $2q-1$, or in the input-field format allowing a fixed prime of at least that size.

\begin{corollary}[Dense-matrix SH equivalence in $n$]\label{cor:shn}
In each format, SH is equivalent to the nonexistence of a deterministic algorithm with bit cost $2^{O(n^{1-\varepsilon})}L^{O(1)}$ for some fixed $0<\varepsilon<1$, for each problem separately.
\begin{enumerate}
\item threshold decision on arbitrary matrices for $t\le \lceil\log_2(n+2)\rceil$;
\item computing the value or one optimal tree on matrices promised $d\le \lceil\log_2(n+2)\rceil+1$.
\end{enumerate}
The same holds for any larger fixed polylogarithmic upper bound on the respective parameter. It also holds for all three problems with just a fixed raw width bound at least two, even without a cut tree. More generally the width-bounded assertion holds on any such subclass containing a hard family above in its indicated format, including the stated connectivity and support restrictions. If additionally imposing logarithmic threshold or depth bounds there, take constants large enough to contain the hard family.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:fulltime} supplies the lower direction in all three formats, since its threshold satisfies $2^t<n$ and $d\le t+1$. Use the respective hard families for the indicated subclasses, forgetting side information if necessary.
Conversely fix one solver witnessing failure of SH with $0<\alpha<1$. For $t=n^{o(1)}$, Theorem~\ref{thm:matrixsat} after row selection gives $n^{1+o(1)}$ clauses in time $2^{n^{o(1)}}L^{O(1)}$. Thus the total bit time is $2^{O(n^{1-\alpha/2})}L^{O(1)}$, also for consecutive trials up to the first success at a promised polylogarithmic depth and polynomially many bit-fixing calls. On bounded-width classes Remark~\ref{rem:balanced-bw} bounds the optimum, so optimization answers even unrestricted threshold queries. This algorithmic direction needs no hard family.
\end{proof}

\newpage
\begin{corollary}[Dense-matrix SH equivalence in $2^{d/q}$]\label{cor:shd}
Fix an integer $q\ge 1$.
In each of the three formats above, on matrices satisfying
\[
 n\le 2^{d/q}\log_2^2(n+2),
\]
SH is equivalent, separately for computing the value and constructing an optimal tree, to the nonexistence of a deterministic algorithm with bit cost $2^{O(2^{(1-\varepsilon)d/q})}L^{O(1)}$ for some fixed $0<\varepsilon<1$.
With the same size promise one may also require connectedness and caps $(3,2,2)$ for $q=1$, or $(q+1)$-connectivity and any of the restrictions listed above for this $q\ge2$ and format.
The converse holds with any fixed polylogarithmic factor in the size condition.
\end{corollary}
\begin{proof}
At $q=1$ use the reduced incidence matrix of Theorem~\ref{thm:fulltime}. For $q\ge2$ use the corresponding family above (in Corollary~\ref{cor:roundhard} take $a=q,c=0$). In each case $n=\Theta_q(2^{d/q})$, so the displayed size condition holds for all sufficiently large outputs, with either optimum. Bounded initial SAT sizes can be handled directly.

Conversely assume SH fails with deterministic saving $0<\alpha<1$ and make the initial row selection.
Test consecutive thresholds $t=0,1,\ldots,\min\bigl(r,\,\lceil 2q\log_2(n+2)\rceil\bigr)$ via Theorem~\ref{thm:matrixsat} and the hypothetical SAT solver.
If a threshold succeeds, recover an optimal tree by bit-fixing in time $2^{O(n^{1-\alpha/2})}L^{O(1)}$.
Under $n\le 2^{d/q}(\log_2(n+2))^c$ for fixed $c$, we have $n^{1-\alpha/4}=O(2^{d/q})$. Since $(1-\alpha/4)^2\ge1-\alpha/2$, this implies $n^{1-\alpha/2}=O(2^{(1-\alpha/4)d/q})$, giving bit time $2^{O(2^{(1-\alpha/4)d/q})}L^{O(1)}$.

If all tests fail, then since $\delta(M)\le r$ we must have $d>\lceil 2q\log_2(n+2)\rceil$, whence $n<2^{d/(2q)}$.
In this tiny-size regime, solve the instance exactly by elementary subset dynamic programming from Lemma~\ref{lem:binary}: compute $r_M(Z)$ for all $2^n$ subsets $Z\subseteq E$ in $2^n(n+1)^{O(1)}L^{O(1)}$ bit time (giving $\nu_M(X)=r_M(E)-r_M(E\setm X)$), tabulate for $M_X=M/(E\setm X)$ by increasing $|X|$
\begin{align*}
 \delta(M_{\{e\}})&=\nu_M(\{e\}),\\
 \delta(M_X)&=\min_{\varnothing\ne A\subsetneq X}\Bigl(\bigl(\nu_M(X)-\nu_M(A)-\nu_M(X\setm A)\bigr)+\max\bigl\{\delta(M_A),\delta(M_{X\setm A})\bigr\}\Bigr)
\end{align*}
for nonempty $X$ (second line for $|X|\ge2$), storing a minimizing split. Reconstruct one optimal tree top-down in $(n+1)^{O(1)}$ time. Each label is outside $X$, in $A$ or in $X\setm A$, so this costs $3^n(n+1)^{O(1)}L^{O(1)}=2^{O(2^{d/(2q)})}L^{O(1)}$, within the same bound for $\varepsilon=\alpha/4$.
\end{proof}

At $q=1$, a circuit of length at least $n/\log_2^2(n+2)$ implies the size condition by Lemma~\ref{lem:circuit}. Theorem~\ref{thm:fulltime} supplies such circuits, so the equivalence holds on this class too.

\step{Why the size hypothesis matters}
For $q\ge2$, even fixed row, column and raw width bounds together with $(q+1)$-connectivity do not imply the size promise. Fix $F\ge2q+2$ and use the $F$-ary link tree of Lemma~\ref{lem:inflate} of height $l$. At the root and each leaf put one block from Lemma~\ref{lem:roundexists} on the local $q$ coordinates and $40q$ fresh private coordinates. Use no other blocks. The connectivity proof of Lemma~\ref{lem:inflate} applies directly. Oppositely assigned terminals yield $q$ common vectors along their path. If one side spans every terminal and the other has $m$ links, the former loses rank at most $2m/(F+1)$, the latter has rank at least $m$, and all sets of at most $q$ columns are independent by private projection and forest independence. This gives the required cut inequality for $m>q$ and for $m\le q$.

Rows have support at most $6560q+F+1$ and columns at most $41q$. For a cut tree merge child subtrees with their incoming links, then merge those bundles and any local block by binary joins at the parent. Only the parent's $q$ coordinates are shared there, and cuts within a block or link bundle cost at most $41q$. Expanding each vertex to its $q$ rows and attaching private paths gives $d\le q(l+1)+40q$, yet $n=\Theta_q(F^l)$. Thus $n/(2^{d/q}\log_2^c(n+2))$ tends to infinity for every fixed $c$.

\clearpage
\head{References}
{\raggedright
}
\end{document}